\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,booktabs,array}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage{fancyhdr}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newcommand{\one}{\mathbf{1}}
\newcommand{\Tr}{\operatorname{Tr}}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\op}{\mathrm{op}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\mbox{arXiv:#1}}}
\allowdisplaybreaks[2]
\hypersetup{pdfauthor={Yangcheng Li},pdftitle={Distance Laws for Predicting Quantum Dynamics from Stationary States},pdfsubject={Local Hamiltonian learning and statistical prediction},pdfdisplaydoctitle=true}
\title{\vspace{-1.6em}\bfseries Distance Laws for Predicting Quantum\\[.12em] Dynamics from Stationary States}
\author{Yangcheng Li\\[.3em]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou, China\\[.15em]
\small\href{mailto:liyc@m.scnu.edu.cn}{\texttt{liyc@m.scnu.edu.cn}}}
\date{}
\begin{document}
\maketitle
\thispagestyle{plain}
\vspace{-1.1em}
\begin{abstract}
A known field added at one end of a transverse-field Ising chain
sets a time scale. How accurately can stationary data transmit this
calibration to a spin $r$ bonds away? We observe independent copies
before and after the change. In each setting the fermionic modes
are independent with a common unknown polarization. For unknown
fields and weak bonds of order $\lambda$, we determine the local
minimax copy count at every interior profile. For sufficiently small $\lambda$ and probability tolerance
$\gamma$, the cost at failure probability $0<\alpha\le1/3$ is of
order $\log(1/\alpha)\sum_I |I|^3/(\lambda^4\gamma^2)$. Two measurable
coefficients of the stationarity equations determine the intervals
$I$. One fitted Hamiltonian predicts all single-site outcomes through
site $r$, for arbitrary new inputs and bounded times.
One fixed request already gives the lower bound under collective
measurements and adaptive stopping.

Exact nearest-neighbor data suffice for identification. For optimal
precision, three product bases and pairs through separation four
suffice. Near constant fields with alternating bonds, the copy cost
crosses from cubic to linear growth at distance $\lambda^{-4}$.
If only empirical marginals of diameter three are retained in a
sufficiently large fixed number of batches at fixed confidence, the crossover moves
to $\lambda^{-6}$. A finite-sample bound on copies and reports
explains when this loss, as large as a factor of order $\lambda^{-4}$,
can be avoided.
\end{abstract}
\noindent\textbf{Keywords}\enspace Hamiltonian learning, stationary states,
local prediction, sample complexity, transverse-field Ising chains,
discrete torsional rigidity.

\section{Introduction}

A stationary state of a Hamiltonian is also stationary if all its
energies are multiplied by the same positive number. The two
Hamiltonians usually predict different probabilities at a given
time. Suppose we can add a field of known strength to the first
spin of a chain and obtain stationary samples in both settings.
This fixes an energy scale at the first spin. How many samples
are needed to predict the motion of a spin $r$ bonds away?

We answer this question for an open transverse-field Ising chain
with $L$ bonds, unknown fields and unknown weak couplings. The physical sites and
the added field are known. In each setting the source prepares a
full-rank Gaussian state with independent mode occupations and one
unknown polarization shared by all modes. A mode's occupation
therefore gives no direct reading of its frequency. The source
provides no time series. After seeing the data we may specify any
new input state, evolve it for a bounded time under the original
Hamiltonian and ask for the probability of a single-site outcome.

\paragraph{How calibration errors accumulate.}
The two stationary states determine the Hamiltonian exactly from
one-site $X$ and adjacent $ZZ$ means
(Proposition~\ref{prop:adjacent}). At finite precision a slowly
varying change of the energy scale can be almost invisible to
both states while changing the last spin's dynamics appreciably.
The first two sets of stationarity equations give a second-order recurrence
for the fields. The next two sets constrain the relative slope of a
possible rescaling. Where both constraints are weak, errors
accumulate first in the slope and then in the field.

Theorem~\ref{thm:four} measures this effect for arbitrary field and
bond profiles. Starting at the target, accumulate the squared
coefficients of the two slope constraints until their sum times the
interval length reaches one, or until the control is reached.
Repeat on the remaining prefix. At an interior reference the local
minimax cost of prediction, in copies of the whole chain, is
\[
 n_{\le r}(\gamma,\alpha)\asymp
 \frac{\log(1/\alpha)}{\lambda^4\gamma^2}\sum_I |I|^3 .
\]
Here $\lambda$ is the coupling scale, $\gamma$ the probability
tolerance and $\alpha$ the allowed failure probability. Locality of
the minimax comparison refers to a neighborhood of the two static
data matrices, specified in \eqref{eq:ball}. A single fit covers
all sites through $r$ on the same success event, with no extra
$\log r$ factor. The matching lower bound uses one fixed request
at site $r$ and permits collective measurements.

For example, let strong field contrasts occur every $p$ sites up to
constant factors. At fixed confidence in Theorem~\ref{thm:main}, the copy scale is
\[
 \frac{r}{\lambda^4\gamma^2}
       \min\{r^2,\,p^2+p/\lambda^2\}.
\]
At fixed $\lambda$ and fixed spacing the large-distance behavior is
linear. Moving the same contrasts into a short part of the chain can
leave a final interval of length comparable to $r$ and produce a cubic
cost. Section~\ref{sec:geometry} gives two such profiles with identical
histograms of the local contrast.

\paragraph{Why two slope constraints suffice.}
The cost is at most cubic in $r$, and this order is attained over
the full parameter box (Corollary~\ref{cor:box}).

Two obstacles arise on very long intervals. Small multiplicative
errors in the transfer of a slope can accumulate. Also, information
in many weak correlations could in principle improve on a local
estimator. We show that the third and fourth offsets together
control both effects. Odd nested commutators first eliminate
lower-order spatial variations from the more distant equations.
At constant field, the leading term left after the third equation
has been removed from the fourth is a fifth difference of the
squared bond ratios. Two finite-interval difference estimates give a
bound that also works for varying fields. A separate tridiagonal
commutator controls the slope products. Theorem~\ref{thm:periodic}
illustrates how the two offsets can supply different information.

\paragraph{What the experiment retains.}
The direct equations use a fermionic correlation matrix through
offset five. Theorem~\ref{thm:short} recovers the missing information
from a trial ratio of adjacent fields. Three uniform product bases
suffice, retaining one-site $X$ means and $YY,ZZ$ pairs at
separations up to four. This achieves the unrestricted rate.

Does separation three suffice? The answer depends on the record
available after measurement. A batch uses one product basis on
fresh copies and returns empirical marginals on all intervals
of diameter at most $d$. At $d=3$ this includes every joint outcome
frequency on four consecutive spins. Aggregation can lose the link
between distant outcomes on the same copy. Singleton batches
preserve that link because they give the entire outcome string.

\begin{figure}[htbp]
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(397,151)(-25,-18)
\small
\put(0,0){\vector(1,0){339}}
\put(0,0){\vector(0,1){129}}
\put(-6,125){\makebox(0,0)[r]{$y$}}
\put(344,0){\makebox(0,0)[l]{$x$}}
\color{black!38}
\multiput(160,0)(0,4){18}{\line(0,1){2}}
\multiput(240,0)(0,4){27}{\line(0,1){2}}
\multiput(0,72)(4,0){40}{\line(1,0){2}}
\multiput(0,108)(4,0){60}{\line(1,0){2}}
\color{black}
\put(-6,72){\makebox(0,0)[r]{$12$}}
\put(-6,108){\makebox(0,0)[r]{$18$}}
\put(160,-10){\makebox(0,0){$4$}}
\put(240,-10){\makebox(0,0){$6$}}
\put(320,-10){\makebox(0,0){$8$}}
\put(14,48){\makebox(0,0)[l]{\footnotesize cubic growth}}
\put(247,58){\makebox(0,0)[l]{\footnotesize linear growth}}
\linethickness{1.3pt}
\qbezier(0,0)(80,36)(160,72)
\color{blue!55!black}
\qbezier(160,72)(240,84)(320,96)
\put(325,96){\makebox(0,0)[l]{$d=4$}}
\put(160,72){\circle*{4}}
\color{red!63!black}
\qbezier(160,72)(200,90)(240,108)
\qbezier(240,108)(280,114)(320,120)
\put(325,120){\makebox(0,0)[l]{$d=3$}}
\put(240,108){\circle*{4}}
\end{picture}
\caption{Copy costs near a constant-field reference with alternating
bonds, for the report budgets of Theorem~\ref{thm:threshold}.
With $x=\log_{1/\lambda}L$, the curves plot the exponents
$y=\min(3x,x+8)$ for diameter four and $y=\min(3x,x+12)$ for
diameter three. The copy count is of order
$\lambda^{-4-y}\gamma^{-2}\log(1/\alpha)$. The curves represent
rates up to constants.}
\label{fig:rates}
\end{figure}

For the last spin near a constant-field reference with alternating
bonds, Figure~\ref{fig:rates} shows the effect of retaining only
a few reports. At $L\asymp\lambda^{-5}$, diameter three already
costs a factor of order $\lambda^{-2}$. At $L\ge\lambda^{-6}$ the
factor reaches order $\lambda^{-4}$. Theorem~\ref{thm:threshold}
gives a joint lower bound on copies and reports, allowing
adaptive choices of settings, batch sizes and product axes.
The proof controls how much information survives aggregation,
even when two models have nearly identical local means.

\paragraph{Related work.}
Qi and Ranard \cite{QiR} study the correlation spectrum for
Hamiltonian reconstruction from an eigenstate, including sensitivity
to errors and access to a subregion.
Bairey, Arad and Lindner \cite{BAL} derive local linear constraints from
stationarity and analyze the reconstruction error from noisy expectations.
Evans, Harper and Flammia \cite{EHF} use known controls and multiple
states in Bayesian Hamiltonian learning. Johnson and Dumitrescu
\cite{JD} analyze reconstruction errors and simulate learning
on spin chains using approximately stationary inputs. We ask
for the minimax cost of predicting a new input at a given
distance from a control.

For Gibbs inputs, Haah, Kothari and Tang \cite{HKT} give
sample-efficient recovery at high temperature. Kim and
Garc\'ia-Pintos \cite[Theorem~1]{KGP} obtain optimal learning
bounds for finite-range chains at any fixed temperature.
Our sites are known too, but the mode occupations are flat
within each setting. In a Gibbs state of the physical generator
the polarization of mode $j$ would be $-\tanh(\beta\omega_j)$.
For distinct frequencies a common nonzero polarization cannot
have this form. The control supplies scale information at one end,
and the cost of transferring it depends on the intervening profile.

The calculation of two-spin correlations by a fermionic
representation goes back to Lieb, Schultz and Mattis \cite{LSM}.
We use the fermionic Gaussian formalism \cite{Bravyi} and invert
the resulting finite determinants in order of increasing separation.
Partial tomography and Gaussian state estimation are studied in
\cite{ZRM,BMEL,GaussOpt,GaussSingle}. Their objectives concern
the state or its marginals. Our loss concerns new states evolving
under a calibrated generator. The quadratic quantity that measures
the conditioning of this inverse problem is
the torsional rigidity of a path with a potential, a special case of
graph Schr\"odinger torsion \cite{BM}. We use a direct interval estimate
for that quantity and a finite-time commutator argument in the spirit of
Lieb--Robinson bounds \cite{NS}. Our testing argument uses relative
entropy under measurements \cite{Wilde}. Sequential discrimination of
quantum states and its expected copy cost have been studied by
Mart\'inez-Vargas et al.\ \cite{MV}. Here the key step is to exhibit
a pair of nearby generators whose predictions differ at the specified
site while both stationary inputs carry little distinguishing information.

Lawless and McLeish \cite{Lawless} compare aggregate and individual
records for Markov chain estimation. Collective graphical models
\cite{Sheldon} also treat counts of local configurations.
Here the product measurements produce correlated strings whose law
can have memory beyond the reported intervals. On a path the
prescribed local marginals admit
two-record exchanges of the kind used by Dobra \cite{Dobra}.
In Lemma~\ref{lem:batch} we weight these exchanges using the actual
outcome law. Decay of conditional dependence gives a uniform norm
bound for the exchange kernels, which in turn controls the
likelihood ratio for a batch of any size.
\paragraph{Relation to the Relational Dynamics project.}
The project \cite{RD,QR} asks how relations between experimental
preparations constrain the choice of physical subsystems and generators.
Companion manuscripts address recovery of subsystem algebras
\cite{Hidden}, exact identification from stationary marginals
\cite{Stationary}, and prediction with hidden coordinates and thermal
samples \cite{Prediction}. The present question concerns finite-sample
prediction with known sites, one localized control and nonthermal
stationary samples. All model-specific arguments are given here.

\section{The experiment and the main results}\label{sec:model}

\subsection{Hamiltonians and input states}
There are $L+1$ qubits at sites $0,\ldots,L$, with $L\ge2$. We use
$X_i,Y_i,Z_i$ for the Pauli matrices at site $i$. Put
\begin{equation}\label{eq:model}
 H=\sum_{i=0}^L h_iX_i+\lambda\sum_{i=0}^{L-1}p_iZ_i Z_{i+1},
 \qquad K_s=H+sX_0,\quad s\in\{0,1\}.
\end{equation}
The fields $h_i$ and normalized bonds $p_i$ belong to $[1,2]$.
The known $\lambda>0$ is sufficiently small. The labels of the settings
are known. Set $a_i=h_i+s\one_{\{i=0\}}$ and let $T_s$ be lower
bidiagonal with diagonal $a_i$ and subdiagonal $(T_s)_{i+1,i}=-\lambda p_i$.

For $c_{2i}=(\prod_{j<i}X_j)Z_i$ and
$c_{2i+1}=(\prod_{j<i}X_j)Y_i$ we have
$\{c_k,c_\ell\}=2\delta_{k\ell}I$ and
$K_s=\sum_{ij}(T_s)_{ij}\,\mathrm i c_{2i}c_{2j+1}$.
Write $T_s=U\operatorname{diag}(\omega) V^{\mathsf T}$ with
$U,V$ orthogonal and $\omega_j>0$. The operators
\[
 D_j=\mathrm i\left(\sum_i U_{ij}c_{2i}\right)
                 \left(\sum_\ell V_{\ell j}c_{2\ell+1}\right)
\]
are commuting involutions and $K_s=\sum_j\omega_j D_j$.
For each setting the source supplies independent copies of
\begin{equation}\label{eq:state}
 \rho_s=\prod_{j=0}^L\frac{I+q_sD_j}{2},
 \qquad q_s\in[0.4,0.6].
\end{equation}
The unknown polarizations may differ between settings. The joint
spectral projections of the $D_j$ have trace one, as every nonempty
product of distinct $D_j$ has trace zero. Thus \eqref{eq:state}
is normalized, has independent mode signs and commutes with $K_s$.
Define
\begin{equation}\label{eq:readings}
 (M_s)_{ij}=\Tr(\rho_s\,\mathrm i c_{2i}c_{2j+1})
        =q_s(Q_s)_{ij},\qquad
 Q_s=UV^{\mathsf T}=T_s(T_s^{\mathsf T}T_s)^{-1/2}.
\end{equation}
The identity follows by taking the two-point expectations in the
rotated basis. An entry of offset $j$ is the expectation of a signed
Pauli word supported on $|j|+1$ consecutive sites.

\subsection{Prediction and copy counts}

Fix $1\le r\le L$ and $T>0$. After training, the output is a function
of an arbitrary laboratory density matrix $\sigma$, an effect $0\le E\le I$
supported at $r$ and a time $v\in[0,T]$. With probability at least $2/3$
it must satisfy
\begin{equation}\label{eq:loss}
 \sup_{\sigma,E,v}
 \left|\widehat P(\sigma,E,v)-\Tr(\sigma e^{\mathrm i vH} E
                                     e^{-\mathrm i vH})\right|\le\gamma .
\end{equation}
A copy is one copy of the entire chain in one of the two settings.
The lower bounds for unrestricted prediction allow collective
measurements, adaptive choices of setting and stopping. The separate
bounds for local reports in Sections~\ref{sec:batch}
and~\ref{sec:threshold} use the measurement and reporting rules
specified there. We do not charge for classical computation.
For a class of models the minimax copy count is the smallest fixed
budget for which one procedure succeeds at each model. For a sequential
procedure we use the supremum of its expected cost on the class.

For $0<\alpha\le1/3$ we also consider success probability
$1-\alpha$. We call the task \emph{simultaneous prediction on the
prefix} when the same output must satisfy \eqref{eq:loss} for every
target $t\in\{0,\ldots,r\}$ on one event. The effect acts on just
one site at a time. Throughout, rates displayed without $\alpha$
use the default success probability $2/3$.

All estimates below are for sufficiently small positive $\lambda$ and
$\gamma$. Constants can depend on the fixed horizon and the fixed margins
or bounds in the statement in question. They are independent of
$L,r,\lambda,\gamma$. We write $A\lesssim B$ for $A\le CB$ and
$A\asymp B$ for two such bounds. A model is interior with margin $\eta$
if all its fields and normalized bonds are in $[1+\eta,2-\eta]$.

\subsection{An energy for relative slopes}

For a scalar or vector profile $v_i$ on the first $r$ edges let
\begin{align}
 \mathcal E_v(d)&=d_0^2+d_{r-1}^2+
       \sum_{i=0}^{r-2}(d_{i+1}-d_i)^2+\sum_{i=0}^{r-1}|v_i|^2 d_i^2,
       \nonumber\\
 S(v)&=\sup_{d\ne0}\frac{(\sum_{i=0}^{r-1}d_i)^2}{\mathcal E_v(d)}
       =\one^{\mathsf T}G_v^{-1}\one .
 \label{eq:energy}
\end{align}
Here $G_v$ is the positive definite matrix of the quadratic form and
$\one$ in the last expression is the all-ones vector. If $r=1$ both
endpoint terms are included. We extend $d$ by zero so that both endpoint
jumps are included in $\|\nabla d\|_2$, where
$\nabla d_i=d_{i+1}-d_i$. The extra right boundary term is a
convenience in the proof and has no effect on orders of magnitude.

Define the field contrast and bond ratio at setting zero by
\begin{equation}\label{eq:local}
 u_i=\frac{p_i}{h_i+h_{i+1}},\quad
 \beta_i=\frac{h_{i+1}}{h_i+h_{i+2}},\quad
 \nu_i=\beta_i-\beta_{i+1},\qquad S=S(\lambda\nu).
\end{equation}
Differences $\nabla u_i$ and $\nu_i$ are formed on their natural
domains and then set to zero elsewhere. For a fixed $K\ge1$ we use the
following sufficient condition on the whole chain, with the target $r$
understood. Write $(Jx)_i=\sum_j2^{-|i-j|}x_j$ and require
\begin{equation}\label{eq:assumption}
 \lambda|\nabla u_i|\le K(J|\nu|)_i+e_i,\qquad e_i\ge0,\qquad
 \|e\|_2\le K S^{-1/6}.
\end{equation}
Constant $u$ works for every field profile. The condition also permits
changes in $u$ close to field contrasts and a small unrestricted
remainder. No bound on the total variation of the fields is imposed.

\begin{theorem}[Prediction from field contrasts]\label{thm:main}
For models satisfying \eqref{eq:assumption} a single procedure achieves
\eqref{eq:loss} whenever $n\ge C S/(\lambda^4\gamma^2)$.
It does not require $S$, $q_s$ or the unknown coefficients as inputs.
There is also a sequential procedure with expected cost at most
$C S/(\lambda^4\gamma^2)$. Both use a constant number of patterns of
Pauli words on at most five consecutive sites.

For each such interior model and each sufficiently small $\gamma$
there is a second model, with the same $q_s$, satisfying
\eqref{eq:assumption} with a fixed enlargement of $K$ and having
$S'\asymp S$. Success on both models requires at least
$c S/(\lambda^4\gamma^2)$ copies, even for one specified request.
The expected cost has this lower bound under each model separately.
\end{theorem}

For example, take an interior representative of scale $S_0$.
The class with a sufficiently large fixed enlargement of $K$ and
$S_0/C\le S\le C S_0$ has minimax cost of order
$S_0/(\lambda^4\gamma^2)$. A prior that forces exactly constant values
on prescribed intervals can exclude the second model. The lower bound
does not assert the same cost under that prior.

\paragraph{A second criterion using measured coefficients.}
Section~\ref{sec:elimination} obtains a two-step field recurrence from
$M_s$. Eliminating the bonds and applying this recurrence to offsets
three and four gives two scalar coefficients $k_i^{(3)},k_i^{(4)}$
defined by \eqref{eq:statbands}. Let
\[
 v_i=\big((k_i^{(3)})^2+(k_i^{(4)})^2\big)^{1/2}.
\]
Read the edges from $r-1$ down to zero. Close an interval when its length
times the accumulated squared coefficients first reaches one, or on
reaching zero. For an interior reference model write $S_v=S(v)$
and denote its two data matrices by $M_s^\circ$.

\begin{theorem}[Third and fourth offsets at all distances]\label{thm:four}
Fix an interior reference model with margin $\eta>0$. For every
$1\le r\le L$ and fixed sufficiently small $c_0>0$,
the class of all models of \eqref{eq:model}--\eqref{eq:state} satisfying
\begin{equation}\label{eq:ball}
 \left(\sum_s\|M_s-M_s^\circ\|_F^2\right)^{1/2}
       \le c_0\lambda^2/\sqrt{S_v}
\end{equation}
has minimax cost
\[
 n_r(\gamma)\asymp\frac{S_v}{\lambda^4\gamma^2}
 \asymp\frac{\sum_I |I|^3}{\lambda^4\gamma^2}.
\]
The upper bound, also attainable in expectation with a stopping rule,
can use pairs at separation at most four by Theorem~\ref{thm:short}.
Its estimator need not know the reference model. The lower bound
holds for one specified request and arbitrary collective measurements.

For $0<\alpha\le1/3$, both fixed and expected minimax costs at
confidence $1-\alpha$ satisfy
\begin{equation}\label{eq:confidence}
 n_{\le r}(\gamma,\alpha)\asymp n_r(\gamma,\alpha)
 \asymp\frac{S_v\log(1/\alpha)}{\lambda^4\gamma^2}.
\end{equation}
Here $n_{\le r}$ denotes simultaneous prediction on the prefix.
The procedure fits one Hamiltonian and need not know $S_v$.
The lower bound applies to the expected cost at the reference
itself for any procedure valid throughout the neighborhood.
\end{theorem}

The pointwise upper guarantee holds throughout the parameter box,
including its boundary. The lower bound is local in the static data,
and the reference point must have the stated margin. The radius in
\eqref{eq:ball} is independent of $\gamma$. No relation between $L$,
$r$ and $\lambda$ is required beyond the stated model assumptions.
The upper and two-model lower bounds of Theorem~\ref{thm:main}
also gain exactly the factor $\log(1/\alpha)$, with simultaneous
prediction in the upper bound and one request in the lower bound.
The smallness thresholds for $\lambda,\gamma$ are independent of
$\alpha$.

\paragraph{Plan of proof.}
Section~\ref{sec:geometry} compares the energy with the interval sum.
Sections~\ref{sec:elimination} and \ref{sec:freeze} give the
observable coefficients and compare them with field contrasts.
Sections~\ref{sec:statistics} and \ref{sec:lower} prove
Theorem~\ref{thm:main}. Sections~\ref{sec:four} and
\ref{sec:unlimited} prove Theorem~\ref{thm:four} by controlling
all higher offsets and the exact transfer products.
Section~\ref{sec:periodic} gives the periodic examples.
Section~\ref{sec:pairs} reduces the measurement protocol to
pair expectations. Section~\ref{sec:range} proves the sufficiency
of separation four and the cost of reducing the report diameter
to three near alternating bonds. Section~\ref{sec:discussion}
describes finite checks and limitations. Appendices~\ref{app:sharp}
and~\ref{app:batch} treat pilot stability and the information in a
single batch.

\section{Interval geometry of the slope energy}\label{sec:geometry}

\subsection{A partition from the target back to the root}

We allow each $v_i$ to be a scalar or a vector of fixed dimension,
using Euclidean length in \eqref{eq:energy}. Suppose $|v_i|\le C_0$.
Starting with $b=r-1$, choose the shortest interval $I=[a,b]$ for
which
\begin{equation}\label{eq:cut}
 m\sum_{i=a}^b \bigl(|v_i|^2+\one_{\{i=0\}}\bigr)\ge1,
 \qquad m=b-a+1 .
\end{equation}
Repeat with right endpoint $a-1$ until all edges have been included.
The unit weight at zero guarantees that each step terminates. Write
$\mathcal B(v)$ for the partition and $M_*(v)$ for its largest length.
Minimality gives
$(m-1)\sum_{i=a+1}^b |v_i|^2<1$ on every block.

\begin{lemma}[Interval estimate]\label{lem:blocks}
With constants depending only on $C_0$,
\begin{equation}\label{eq:cubes}
 \begin{aligned}
 S(v)&\asymp\sum_{I\in\mathcal B(v)} |I|^3,
 & cr&\le S(v)\le Cr^3,\\
 \|d\|_\infty^2&\le C S(v)^{1/3}\mathcal E_v(d),
 & \|d\|_2&\le C M_*(v)\sqrt{\mathcal E_v(d)} .
 \end{aligned}
\end{equation}
These conclusions hold also when the right endpoint penalty is omitted
from both the energy and the definition of $S(v)$. A nonnegative test
vector attaining the lower bound up to a constant can be chosen to
vanish at the left endpoint of every nonsingleton block. For $r\ge2$
it can also be required to vanish at the root.
\end{lemma}

\begin{proof}
Put $w_i=|v_i|^2+\one_{\{i=0\}}$ and, on $I=[a,b]$, let
\[
 \mathcal E_{v,I}(d)=\sum_{i=a}^{b-1}(d_{i+1}-d_i)^2
                         +\sum_{i=a}^b w_i d_i^2 .
\]
The weighted mean of $d$ with weights $w_i$ has absolute value at
most $\sqrt{m\mathcal E_{v,I}(d)}$, since $\sum_{i\in I}w_i\ge1/m$.
The oscillation on $I$ is at most the same quantity by
Cauchy--Schwarz. Hence
\begin{equation}\label{eq:geom-local}
 \max_{i\in I}|d_i|^2\le4m\mathcal E_{v,I}(d),\qquad
 \sum_{i\in I}|d_i|\le 2m^{3/2}\sqrt{\mathcal E_{v,I}(d)} .
\end{equation}
The block energies sum to at most the full energy even without the
right endpoint penalty. Applying Cauchy--Schwarz across the blocks
gives $S(v)\le4\sum_I |I|^3$. Also
$\sum_{i\in I}d_i^2\le4m^2\mathcal E_{v,I}(d)$, which proves the
claimed bound on $\|d\|_2$.

For the opposite inequality, use on each block of length $m\ge2$
the vector
\[
 \phi^I_i=\frac{\min\{i-a,b+1-i\}}m\quad(a\le i\le b),
 \qquad \phi^I_i=0\quad(i\notin I).
\]
It vanishes at $a$ and has sum at least $m/8$. The sum of squared
differences including the two exterior jumps is at most $1/m$.
By minimality in \eqref{eq:cut}, its potential energy is at most
$1/(4(m-1))$. On a singleton take the corresponding unit vector,
whose full energy is at most $2+C_0^2$. Thus, with
$b_I=\sum_i\phi_i^I$ and $e_I=\mathcal E_v(\phi^I)$,
we have $b_I^2/e_I\ge c|I|^3$ in every case.
Distinct test vectors are nonnegative with disjoint supports, so
their mixed energy inner products are nonpositive. The vector
$d=\sum_I (b_I/e_I)\phi^I$ therefore satisfies
\[
 \mathcal E_v(d)\le\sum_I b_I^2/e_I=\sum_i d_i .
\]
This proves the lower bound, also for the energy with the final
penalty removed. When $r\ge2$ and the root is a singleton, it may
be discarded since the sum of the remaining cubes is at least one.

Finally $r\le\sum_I |I|^3\le r^3$ and
$M_*(v)^3\le C S(v)$. The first inequality in \eqref{eq:geom-local}
now gives the maximum norm estimate.
\end{proof}

We will also need a length bound on intervals selected using perturbed
data. For any interval $[a,b]$ of length $m$, we have
\begin{equation}\label{eq:weaklength}
 (m-1)\sum_{i=a+1}^b |v_i|^2\le4
 \quad\Longrightarrow\quad m\le5 M_*(v).
\end{equation}
Indeed, if $m-1\ge2 M_*(v)$, then $[a+1,b]$ contains a complete
block disjoint from the root. One can take the block immediately
to the right of the block containing $a+1$. Its squared weights
sum to at least $1/M_*(v)$ by \eqref{eq:cut}.

\subsection{Two energy comparisons}

Let $P$ be a nonnegative kernel on $\mathbb Z$ with
$P_j\le C\rho^{|j|}$ for some $0<\rho<1$. For a bounded array $x$
on the chain, extend $x$ by zero and extend $d$ by zero outside the
first $r$ edges. Then
\begin{equation}\label{eq:convolution}
 \|(P*|x|)d\|_2
   \le C_\rho\bigl(\|x d\|_2+\|x\|_\infty\|\nabla d\|_2\bigr).
\end{equation}
Indeed, write $d_i=d_{i-j}+(d_i-d_{i-j})$ in the summand indexed by
$j$. The norm of the translated difference is at most
$|j|\|\nabla d\|_2$, and $\sum_j(1+|j|)P_j$ is bounded. For $x$
supported on the two physical boundary edges $0,L-1$, the first term
is also bounded by $\|x\|_\infty\|\nabla d\|_2$, since $d_{L-1}=0$
if $r<L$ and both endpoint jumps are included if $r=L$.

For a perturbation $z$ on the prefix, define
$\|z\|_4^4=\sum_i|z_i|^4$. With both endpoint penalties in
\eqref{eq:energy}, we have
\begin{align}
 \|zd\|_2^2
 &\le S(v)^{1/2}\|z\|_4^2\,\mathcal E_v(d),\label{eq:l4}\\
 \left|S(v+z)^{-1/4}-S(v)^{-1/4}\right|
 &\le \tfrac12\|z\|_4 .\label{eq:pilotlip}
\end{align}
Neither bound needs a restriction on the potentials. To prove them,
put $M=\|d\|_\infty$. Zero extension gives
\[
 2M^2\le\sum_i|d_{i+1}^2-d_i^2|
       \le2\|\nabla d\|_2\|d\|_2.
\]
Using $\|d\|_2^2\le M\|d\|_1$ yields
$\|d\|_4^4\le M^3\|d\|_1\le\|\nabla d\|_2^2\|d\|_1^2$.
Now $\mathcal E_v(|d|)\le\mathcal E_v(d)$, so
$\|d\|_1^2\le S(v)\mathcal E_v(d)$. H\"older's inequality proves
\eqref{eq:l4}. Also
\[
 S(v)^{-1/4}=\min_{d\ge0,\ \|d\|_1=1}\mathcal E_v(d)^{1/4}.
\]
For any such $d$ and $w=v+tz$ the absolute derivative in $t$ of
$\mathcal E_w(d)^{1/4}$ is at most
$\tfrac12\mathcal E_w(d)^{-3/4}\|wd\|_2\|z\|_4\|d\|_4
\le\tfrac12\|z\|_4$. Integrating and minimizing gives
\eqref{eq:pilotlip}. The same proof works for vector-valued potentials
with Euclidean lengths at each site.

The power four on the right of \eqref{eq:pilotlip} is the largest
possible $\ell^p$ exponent for a length-independent bound over all
potentials. Take $v=0$ and $z_i=8/r$. Then
$S(0)=r(r+1)(r+2)/12$ by solving the tridiagonal system, and
$S(z)\le r^3/64$ by Cauchy--Schwarz. The left side is at least
$c r^{-3/4}$, whereas $\|z\|_p=8r^{1/p-1}=o(r^{-3/4})$ for $p>4$.
Appendix~\ref{app:sharp} sharpens the constant in \eqref{eq:pilotlip}
to the optimal $6^{-3/4}$ for arbitrary arrays and proves that the
exponent four is necessary even for physical profiles.

Finally, the difference of the two square roots of the energies
is bounded in absolute value by $\|zd\|_2$. By \eqref{eq:l4},
if $S(v)^{1/2}\|z\|_4^2$ is sufficiently small, the two energies
are uniformly comparable, as are $S(v+z)$ and $S(v)$.

Under this condition the maximum block lengths are comparable as
well. Put $v'=v+z$. The profile $v'$ is bounded since $S(v)\ge cr$.
For a block of either partition, $m\le C S(v)^{1/3}$ and
$m\sum_{i\in I}|z_i|^2\le m^{3/2}\|z\|_4^2\le1$ after decreasing the
smallness constant. A block of $v'$ thus satisfies the hypothesis of
\eqref{eq:weaklength} for $v$, by minimality and the triangle
inequality. Interchanging the two profiles gives the other bound.

\subsection{Sparse field contrasts}

Let $p\ge1$ denote a spacing, distinct from the bond coefficients
$p_i$. Suppose that each nonzero $|\nu_i|$ on the prefix lies between
fixed positive constants. Write $N(I)$ for the number of such indices
in $I$. Assume that every interval of length $m$ in the prefix satisfies
\begin{equation}\label{eq:geom-count}
 c m/p-C\le N(I)\le C(1+m/p).
\end{equation}
These bounds hold, for example, for spacings comparable to $p$ with
initial and terminal gaps at most $Cp$. They allow groups of bounded
size as well.

\begin{proposition}\label{prop:geom-sparse}
Under \eqref{eq:geom-count} and the stated strength bounds, for
$0<\lambda\le1$,
\begin{equation}\label{eq:geom-sparse}
 S(\lambda\nu)\asymp r\min\{r^2,\,p^2+p/\lambda^2\}.
\end{equation}
\end{proposition}

\begin{proof}
Every interval of length at least $C'\max\{p,\sqrt p/\lambda\}$
contains at least $cm/(2p)$ nonzero entries and meets the threshold
in \eqref{eq:cut}, for $C'$ large enough. Hence the largest length
is at most a constant times $\min\{r,\max(p,\sqrt p/\lambda)\}$.
The upper bound follows from
$\sum_I |I|^3\le r M_*(\lambda\nu)^2$.

Let $g_j$ denote the lengths of the maximal zero intervals. On a zero
interval $[a,b]$ of length $g$ use the vector
$\min(i-a+1,b+1-i)/(g+1)$, extended by zero. Its sum is at least
$cg$ and its full energy is at most $C/g$. Combining these vectors
as in Lemma~\ref{lem:blocks} gives $S(\lambda\nu)\ge c\sum_j g_j^3$.
If the zero intervals cover at least half of the prefix, their number
is at most $C'(1+r/p)$, so convexity yields
\[
 \sum_j g_j^3\ge c r^3/(1+r/p)^2
                 \ge c' r\min\{r^2,p^2\}.
\]
Otherwise \eqref{eq:geom-count} forces either $r$ or $p$ to be bounded,
and $S(\lambda\nu)\ge cr$ suffices for this last order of magnitude.

Use the same triangular function on the entire prefix, now including
the potential. Its sum is at least $cr$, its difference energy is
at most $C/r$, and its potential energy is at most
$C\lambda^2(1+r/p)$. This gives
\[
 S(\lambda\nu)\ge\frac{cr^2}{r^{-1}+\lambda^2(1+r/p)} .
\]
For $r\ge p$ this is at least $c' r\min\{r^2,p/\lambda^2\}$.
Combining the two bounds proves \eqref{eq:geom-sparse}. For $r<p$
the first bound alone suffices.
\end{proof}

For an exact calibration of the quadratic form, take the idealized
profile $|v_i|^2=\lambda^2\one_{\{p\mid i\}}$ with $p$ a positive
integer. For fixed $p,\lambda>0$,
\begin{equation}\label{eq:geom-periodic}
 \lim_{r\to\infty}\frac{S(v)}r
       =\frac{p}{\lambda^2}+\frac{p^2-1}{12}.
\end{equation}
In fact, on the infinite path the periodic solution of
$2y_i-y_{i-1}-y_{i+1}+|v_i|^2 y_i=1$ is
$y_i=p/\lambda^2+j(p-j)/2$ with $j=i\bmod p$, as direct substitution
shows. Restrict $y$ to the prefix. The residual $\one-G_v y$ is
supported at the endpoints and bounded for fixed $p,\lambda$.
By symmetry,
\[
 S(v)-\sum_{i=0}^{r-1}y_i
     =\langle G_v^{-1}\one,\one-G_v y\rangle .
\]
The endpoint values of $G_v^{-1}\one$ are at most $\sqrt{S(v)}$
in absolute value since its energy is $S(v)$. The block estimate
gives $S(v)=O_{p,\lambda}(r)$, so division by $r$ leaves just the
period mean of $y$, proving \eqref{eq:geom-periodic}.

\subsection{The same contrast strengths in different locations}

Consider $r=L$ with $L$ a multiple of $32$, $L\ge128$. Set
$u_i=0.46$ throughout and take the background field to be $1.42$.
Raise it to $1.77$ at the $L/32$ sites
\[
 12+dj,\qquad 0\le j<L/32 .
\]
Use $d=32$ for the spread arrangement and $d=5$ for the clustered
one. Both profiles have $p_i=0.46(h_i+h_{i+1})$ strictly inside the
parameter box and satisfy \eqref{eq:assumption}. Raising the field at
site $t$ affects $\nu$ at $t-3,\ldots,t$ only. These four-index
windows are disjoint and have identical values in the two arrangements.
The multisets of fields and of squared contrasts $\lambda^2\nu_i^2$
therefore agree exactly.

\begin{table}[htbp]
 \centering
 \caption{The slope energy scale for two arrangements at $\lambda=0.08$.
 The last column is $S_{\mathrm{clustered}}/S_{\mathrm{spread}}$.}
 \label{tab:geom-contrast}
 \small
 \begin{tabular}{rrrrr}
 \toprule
 $L$ & Raised sites & $S_{\mathrm{spread}}$ & $S_{\mathrm{clustered}}$ & Ratio\\
 \midrule
 128  & 4   & $1.7483\times10^5$ & $1.7693\times10^5$  & 1.012\\
 512  & 16  & $8.2500\times10^6$ & $1.0413\times10^7$  & 1.262\\
 2048 & 64  & $1.0900\times10^8$ & $5.1670\times10^8$  & 4.740\\
 8192 & 256 & $5.5171\times10^8$ & $2.8758\times10^{10}$ & 52.125\\
 \bottomrule
 \end{tabular}
\end{table}

The supplementary code verifies the equality of the sorted weights
and computes Table~\ref{tab:geom-contrast} by solving the tridiagonal
systems in \eqref{eq:energy}. These finite-parameter calculations do
not require $0.08$ to lie in the small-$\lambda$ regime of the
statistical theorems. The ratios compare quadratic forms and do not
specify exact ratios of optimal copy counts.

At any fixed sufficiently small $\lambda$, the spread arrangement has
$S\asymp L$ as $L$ grows by Proposition~\ref{prop:geom-sparse}. The
clustered arrangement leaves a terminal zero interval of length
comparable to $L$, so $S\asymp L^3$. In the local classes of
Theorem~\ref{thm:main}, the histogram of the contrast strengths alone
therefore cannot determine the distance exponent.

\section{Exact elimination of the bonds}\label{sec:elimination}

We first give an algebraic inversion. All recurrences in the estimators
will use exact matrix entries or their empirical estimates. The power
series in this section justify conditioning bounds. Truncating those
series in the estimator could leave a bias even with unlimited copies.

\subsection{A backward sweep}

Work at a fixed setting, suppress $s$ and use $x_i$ for trial values of
$a_i$. In homogeneous equations we also use $p_i$ for the trial bonds.
The identity $T^{\mathsf T} M=M^{\mathsf T}T$ at the true parameters gives
\begin{equation}\label{eq:rows}
 \begin{split}
 F_{i,j}=\lambda^{-j}\big(&M_{i+j,i}x_{i+j}
           -\lambda M_{i+j+1,i}p_{i+j}\\
           &-M_{i,i+j}x_i+\lambda M_{i+1,i+j}p_i\big)=0 ,
 \qquad i+j\le L.
 \end{split}
\end{equation}
We omit terms containing a nonexistent bond. Use $j=1,2$ to obtain
\begin{equation}\label{eq:rec}
 p_i=A_i x_i+B_i x_{i+1},\qquad
 x_{i+2}=C_i x_i+D_i x_{i+1}.
\end{equation}
The letters $D_i$ from now on denote recurrence coefficients. The
second relation is used only when $i+2\le L$. On the last edge the
first equation gives $A_{L-1}=M_{L-1,L}/(\lambda M_{LL})$ and
$B_{L-1}=-M_{L,L-1}/(\lambda M_{LL})$.

Suppose the rows to the right are known. At edge $i$ let
$m=M_{i+1,i+1}$. Solving the first equation in \eqref{eq:rows}
gives $p_i=w_0x_i+w_1x_{i+1}+w_2x_{i+2}$, where
\[
 w_0=\frac{M_{i,i+1}}{\lambda m},\quad
 w_1=\frac{-M_{i+1,i}/\lambda+M_{i+2,i}A_{i+1}}{m},\quad
 w_2=\frac{M_{i+2,i} B_{i+1}}{m}.
\]
Set $e=M_{i+1,i+2}/\lambda$, $f=M_{i+3,i}/\lambda$. Substitution in
the second equation gives $t_0 x_i+t_1x_{i+1}+t_2x_{i+2}=0$, with
\begin{equation}\label{eq:pivots}
 \begin{aligned}
 t_0&=-M_{i,i+2}/\lambda^2+e w_0,\\
 t_1&=e w_1-f B_{i+2}C_{i+1},\\
 t_2&=M_{i+2,i}/\lambda^2+e w_2-f(A_{i+2}+B_{i+2}D_{i+1}).
 \end{aligned}
\end{equation}
Products with $f$ are omitted if $i+2=L$. Thus
$C_i=-t_0/t_2$, $D_i=-t_1/t_2$, $A_i=w_0+w_2 C_i$ and
$B_i=w_1+w_2 D_i$. Iteration from the right gives all the rows.
At setting zero, use them to eliminate future variables in
\begin{equation}\label{eq:k}
 \lambda F_{i,3}= R_i x_i+k_i x_{i+1}.
\end{equation}
We set $R_i=k_i=0$ on the last two edges. At the true values
$R_i h_i+k_i h_{i+1}=0$. Thus $k_i$ measures how strongly this
equation distinguishes an adjacent change of scale. The most distant
entry used in this step is $M_{i+4,i}$.

\subsection{Uniform pivots and exact identification}

In this subsection use $a$ in place of $h$ in \eqref{eq:local}
at either setting. For a real matrix $T$ write
$\mathcal D(T)=\left(\begin{smallmatrix}0&T\\T^{\mathsf T}&0\end{smallmatrix}\right)$.
The upper right block of $\operatorname{sgn}\mathcal D(T)$ is $Q$.
The positive and negative spectra at $\lambda=0$ are contained
in $[1,3]$ and $[-3,-1]$. Integrate the resolvent on fixed contours
about these intervals with opposite signs and expand in $\lambda$.
Each bond factor moves one site. A coefficient of order $m$ uses
only the radius-$(m+1)$ neighborhood and is bounded by $C^{m+1}$.
In offset $j$ only orders $m\ge |j|$ of the same parity occur.
The operator norm estimate $\|Q-I\|_{\op}\le C\lambda$ follows
from the same expansion. These arguments do not require any gaps
between the positive singular values.

For clarity, the first terms of the expansion are
\begin{equation}\label{eq:bands}
 \begin{aligned}
 Q_{ii}&=1-\lambda^2(u_{i-1}^2+u_i^2)/2+O(\lambda^4),\\
 Q_{i,i+1}&=\lambda u_i+O(\lambda^3),&
 Q_{i+1,i}&=-\lambda u_i+O(\lambda^3),\\
 Q_{i,i+2}&=\lambda^2 u_i u_{i+1}(1+\beta_i)+O(\lambda^4),&
 Q_{i+2,i}&=-\lambda^2 u_i u_{i+1}\beta_i+O(\lambda^4).
 \end{aligned}
\end{equation}
Absent $u$'s are zero in the diagonal formula. Indeed,
$Q^{\mathsf T}Q=I$ fixes the symmetric part at each order and
$Q^{\mathsf T}T=T^{\mathsf T}Q$ then fixes the skew part, with
denominators $a_i+a_j$. At first order the upper coefficient
satisfies $(a_i+a_{i+1})u_i=p_i$. At second order the upper and
lower coefficients divided by $u_i u_{i+1}$ satisfy
$x+y=1$ and $a_{i+2}y=a_ix-(a_i+a_{i+1})$, giving \eqref{eq:bands}.

In \eqref{eq:pivots}, the constant term of the resulting row is
$q_s u_i u_{i+1}\{x_{i+1}-\beta_i(x_i+x_{i+2})\}$.
Both $m$ and $|t_2|$ are uniformly bounded below.
In fact $M_{i+2,i}$ and $f$ are $O(\lambda^2)$, so for a fixed
large box about the leading coefficients, the backward step maps the
box into itself for sufficiently small $\lambda$. Induction yields
\begin{equation}\label{eq:leading}
 A_i=u_i+O(\lambda^2),\quad B_i=u_i+O(\lambda^2),\quad
 C_i=-1+O(\lambda^2),\quad D_i=1/\beta_i+O(\lambda^2).
\end{equation}

Let $P^s=\left(\begin{smallmatrix}A_0^s&B_0^s\\C_0^s&D_0^s\end{smallmatrix}\right)$.
The two settings have the same $p_0,h_2$. Consequently
\begin{equation}\label{eq:root}
 (P^0-P^1)\binom{h_0}{h_1}=P^1\binom{1}{0}.
\end{equation}
The leading rows on the left are $(u_0^0-u_0^1)(1,1)$ and
$(0,-1/h_1)$. Their determinant is bounded away from zero by the
parameter box. This proves the following fact.

\begin{proposition}\label{prop:exact}
Throughout the physical box, for sufficiently small $\lambda>0$,
the two sets of entries in \eqref{eq:rows} with $j=1,2$ determine
all fields and bonds. They use words on at most four sites. The two
polarizations are then determined by the diagonal entries of $M_s$.
\end{proposition}

For $L=1$ the polar factor of $T_s$ is a planar rotation determined
by $\lambda p_0/(h_0+h_1+s)$. Keeping the field sum and the bond
fixed gives identical states in both settings at distinct fields.
This explains the three-site minimum in the model.

\subsection{Locality of the series and the third offset}

We record two facts needed below. First, the bounds on power series
coefficients also apply to local parameter derivatives. Indeed, the
resolvent expansion persists in a uniform small complex neighborhood
of the real field and bond boxes, using transpose throughout. The
same holds in $(a,u)$ coordinates with $p_i=u_i(a_i+a_{i+1})$.
The divisions in \eqref{eq:pivots} are regular after removing the
known powers of $\lambda$. The box induction works in a fixed small
complex disc. Cauchy estimates bound the coefficients and their first
two partial derivatives by $C^{m+1}$. The recurrence coefficients
have even series. The constant terms are local and every dependence
on future rows in the backward sweep comes with at least two powers
of $\lambda$. Hence the order-$m$ coefficient after elimination uses
only a radius-$C(m+1)$ neighborhood. To see the radius bound, follow
a term of the iterated substitution. Each descent moves at most two
rows, and the total number of descents is at most $m/2$.
The remaining direct matrix entries have radius at most $m+4$.
The same estimates hold for \eqref{eq:k}, which has an odd series.

Second, at setting zero put $c=\beta_i$, $d=\beta_{i+1}$,
$z=h_{i+1}/h_i$, $w=h_{i+3}/h_i=(z/c-1)/d-z$.
Divide the upper and lower third-order coefficients of offset three
by $\Pi_{i,3}=u_i u_{i+1}u_{i+2}$ and call the results $X_i,Y_i$.
These letters in coefficient calculations are scalars. Orthogonality
and polar symmetry give
\[
 X_i+Y_i=1+c+d,\qquad wY_i=X_i-(1+z)(1+d),\qquad
 Y_i=\frac{c-z(1+d)}{1+w}.
\]
In the first identity the contributions from the interior sites
are $-(1+d)$ and $-c$. The leading recurrence gives
$x_{i+3}=-x_i/d+(1/(cd)-1)x_{i+1}$. Substituting in \eqref{eq:k}
and collecting the coefficient of $x_{i+1}$ yields
\begin{equation}\label{eq:kexp}
 \begin{aligned}
 k_i&=\lambda q_0\Pi_{i,3}\{Y_i(1/(cd)-1)+1+d\}+O(\lambda^3)\\
    &=\lambda\kappa_i\nu_i+O(\lambda^3),\qquad
 \kappa_i=-q_0\Pi_{i,3}/(1+w).
 \end{aligned}
\end{equation}
In particular $|\kappa_i|$ is bounded above and below by positive
constants. Put $\kappa_i=1$ where the offset does not exist.
An additive $O(\lambda^3)$ alone would not give a uniform comparison
on arbitrarily long intervals. The next section treats this issue.

\section{Cancellation on a constant recurrence}\label{sec:freeze}

We work at setting zero. The leading term of \eqref{eq:kexp} detects
the difference $\nu_i=\beta_i-\beta_{i+1}$. A uniform pointwise
$O(\lambda^3)$ bound on its remainder would allow a spurious
contribution throughout a long interval of constant $\beta$ and $u$.
We first show why each order cancels in the interior of such an
interval.

\subsection{An identity at each order}

\begin{lemma}\label{lem:freeze}
Fix an order in the expansion in $\lambda$ and an interior entry of
the polar factor. Suppose $u_i=u$ and $\beta_i=c$ throughout a
neighborhood containing the full dependence of that coefficient.
Then the coefficient depends only on the offset, $u$ and $c$.
The same local polar coefficients satisfy the symmetry equations at
that order for every field direction and associated bond direction
of the form
\[
 x_{j+2}=c^{-1}x_{j+1}-x_j,\qquad p_j^{\,x}=u(x_j+x_{j+1}).
\]
In particular the corresponding interior coefficients of $C_i+1$
and $k_i$ vanish, with the neighborhood enlarged to contain all
entries used in the elimination.
\end{lemma}

\begin{proof}
We use formal series whose coefficients at each order have finite
bandwidth. Every product below involves only finite sums at the order
under consideration. No polar decomposition of an unbounded operator
on an infinite chain is needed.

Start with the doubly infinite sequence $h_j=t^j$, $t>1$, and
$p_j=u(h_j+h_{j+1})$. Here $c^{-1}=t+t^{-1}$. The formal polar
series with constant term $I$ is determined uniquely by
\[
 Q^{\mathsf T}Q=I,\qquad Q^{\mathsf T}T=T^{\mathsf T}Q.
\]
Indeed, at each positive order the first equation determines the
symmetric part of the new coefficient. For an off-diagonal pair
$i,j$ the second equation then determines the skew part by division
by $h_i+h_j$. This construction is local and agrees on interior
entries with the finite-chain expansion. Translation by one site
multiplies $T$ by a common positive scalar, so uniqueness implies
that every coefficient of $Q$ is Toeplitz.

Let $F$ denote index reflection $j\mapsto-j$. Replacing $T$ by
$FT^{\mathsf T}F$ replaces the field by $t^{-j}$, with the same
ratio $u$. The transformed polar series is $FQ^{\mathsf T}F$.
To verify the symmetry equation, use
$QT^{\mathsf T}=TQ^{\mathsf T}$, which follows from the two formal
identities above since $Q$ has an inverse as a series. The Toeplitz
property gives $FQ^{\mathsf T}F=Q$. By linearity of the symmetry
equation in $T$, the same series therefore works for every linear
combination of $t^j$ and $t^{-j}$. These two sequences span the
solutions of the stated recurrence.

For the extension to other $c$, fix a finite neighborhood large
enough for the coefficient in question. Generate all its fields
from two adjacent initial values by the recurrence in both directions.
The polar coefficient is a rational function of these initial values,
$c$ and $u$, with denominators nonzero whenever $c>0$ and the
fields in the neighborhood are positive. For $0<c<1/2$ the argument
above gives independence of the initial values on an open set of
positive data. Compare two pairs of initial values at fixed $c,u$
and clear denominators. The resulting polynomial identity holds on
a nonempty open set in all the variables and hence identically.
It applies also at $c=1/2$ and $c>1/2$ whenever the local fields are
positive. Only positivity on the finite neighborhood is used.

The initial values of a strictly positive local solution can be
varied in an open set while keeping positivity there. The same
coefficients thus satisfy the symmetry equation for two linearly
independent local solutions, and by linearity for all directions,
including signed ones. Applying this argument through the fixed order
to all entries needed by \eqref{eq:rec} and \eqref{eq:k}, including
the extra orders required by the divisions in \eqref{eq:rows},
shows that both independent solutions satisfy the eliminated rows.
The two initial values determine the linear map in each row uniquely.
Consequently the field recurrence has coefficients $-1,c^{-1}$
and the third residual vanishes through the specified order.
\end{proof}

\subsection{Local bounds away from a constant recurrence}

Extend the difference arrays by zero as in \eqref{eq:local}.
Let $b^\partial$ be the sum of the indicators of the two edge
indices $0,L-1$, and put
\[
 V=|\nu|+|\nabla u|+b^\partial,\qquad
 \kappa_i=-\frac{q_0 u_i u_{i+1}u_{i+2}}{1+h_{i+3}/h_i}
 \quad (0\le i\le L-3).
\]
Set $\kappa_i=1$ on the last two edges. There are constants
$0<c_*<C_*$ with $c_*\le|\kappa_i|\le C_*$.
In what follows $P$ denotes a nonnegative convolution kernel bounded
by $C\rho^{|j|}$ at index $j$, for some fixed $\rho\in(0,1)$.
Its constants and decay rate may change from line to line. We claim
\begin{equation}\label{eq:freeze}
 \begin{aligned}
 |\log(-C_i)|&\le C\lambda^2(P*V)_i,\\
 |k_i-\lambda\kappa_i\nu_i|&\le C\lambda^3(P*V)_i .
 \end{aligned}
\end{equation}
The first bound is used only where $C_i$ is defined.

Consider a coefficient of degree $m$ in $C_i+1$ or in the remainder
after \eqref{eq:kexp}. Its dependence is confined to an interval
of radius $C(m+1)$ and its size and first derivatives are bounded
by $C^{m+1}$ on an enlarged positive parameter box. If the interval
meets a physical endpoint, its sum of $V_j$ covers the crude bound.
Otherwise freeze $u$ and $\beta$ at the central values, keep the
two adjacent fields $h_i,h_{i+1}$ fixed and generate the other fields
by the constant recurrence in Lemma~\ref{lem:freeze}. The actual
two-step matrices and their inverses are uniformly bounded. Subtract
the two recurrences, using the bounded actual fields to multiply the
differences of the reciprocal $\beta$'s. Iterating in both directions
bounds the maximum change in the local fields by
\[
 C_1^{m+1}\sum_{|j-i|\le C(m+1)}|\nu_j| .
\]
The radius here and below may be increased by a fixed factor to
include all differences used in the comparison. If the displayed
bound is small enough, the frozen fields remain in the enlarged
positive box. The derivative bound and Lemma~\ref{lem:freeze} then
control the coefficient by $C_2^{m+1}$ times the local sum of $V$,
since the variation in $u$ is bounded by the local sum of $|\nabla u|$.
If the displayed bound is larger than that fixed threshold, the same
estimate follows from the crude coefficient bound by increasing
$C_2$. This step avoids evaluating a frozen profile that might leave
the positive box.

The series start at degrees two and three, respectively, by parity
and \eqref{eq:kexp}. After extracting the corresponding powers of
$\lambda$, the contribution of a site at distance $d$ is bounded
by a geometric tail starting at $m\ge d/C-1$. This gives an
exponentially decaying kernel uniformly for sufficiently small
$\lambda$. Finally $-C_i$ is uniformly close to one, so
$|\log(-C_i)|\le C|C_i+1|$. This proves \eqref{eq:freeze}.

\subsection{Comparison of the observable and field-based energies}

For any test vector $d$ in \eqref{eq:energy}, extended by zero, set
$E=\mathcal E_{\lambda\nu}(d)$. Under \eqref{eq:assumption},
\begin{equation}\label{eq:weighted}
 \|ed\|_2\le C_K\sqrt E,\qquad
 \lambda^2\|(P*V)d\|_2\le C_K\sqrt E .
\end{equation}
Indeed, $\|ed\|_2\le K S^{-1/6}\|d\|_\infty$ and
\eqref{eq:cubes} bounds the last factor by $CS^{1/6}\sqrt E$.
The same reasoning works with $P*e$ in place of $e$.
By \eqref{eq:convolution},
$\lambda\|(P*|\nu|)d\|_2\le C\sqrt E$ and
$\|(P*b^\partial)d\|_2\le C\sqrt E$. For the latter bound, each
endpoint value of $d$ is controlled by the zero-extension jumps,
including when the right physical endpoint lies beyond the prefix.
Finally,
\[
 \lambda^2 P*|\nabla u|
 \le K\lambda P*(J|\nu|)+\lambda P*e .
\]
Composition with $J$ preserves exponential decay after increasing
the decay parameter, so multiplication by $d$ and the previous
bounds give \eqref{eq:weighted}.

In particular it is the second estimate in \eqref{eq:freeze} that
gives the small error
\[
 \|(k-\lambda\kappa\nu)d\|_2\le C_K\lambda\sqrt E .
\]
The energy with potential $\lambda\kappa\nu$ is comparable to $E$
by the two bounds on $|\kappa_i|$. The difference of the square roots
of the energies with potentials $k$ and $\lambda\kappa\nu$ is bounded
by the last display. Taking $\lambda$ small enough gives
\begin{equation}\label{eq:compare}
 \mathcal E_k(d)\asymp_K\mathcal E_{\lambda\nu}(d),\qquad
 S(k)\asymp_K S .
\end{equation}

\subsection{Products of recurrence coefficients}

We also need an interval bound on the change in the slope under
\eqref{eq:rec}. Put $x=\lambda|\nu|$ on the whole chain. From the
second line of \eqref{eq:freeze} and \eqref{eq:assumption} we get
the pointwise inequality
\[
 x\le C|k|+C_K\lambda P*x+C_K\lambda^2 P*(e+b^\partial).
\]
Indeed $\lambda^3|\nabla u|\le K\lambda Jx+\lambda^2 e$.
We may extend the arrays by zero outside their domains because the
right side is nonnegative. Choose $\alpha>0$ small enough that
$\sum_j e^{\alpha|j|}P_j<\infty$. This weighted $\ell^1$ norm is
submultiplicative under convolution. For sufficiently small $\lambda$
the kernel $C_K\lambda P$ has norm below $1/2$, so the sum of its
convolution powers, starting with the unit point mass, is again
exponentially decaying. Iterating the inequality is justified since
$x$ is bounded and the remaining term tends to zero in supremum norm.
Inserting the resulting bound on $x$ into the first line of
\eqref{eq:freeze}, again using \eqref{eq:assumption}, yields
\begin{equation}\label{eq:drift}
 |\log(-C_i)|\le C_K\big[P*(|k|+\lambda e+\lambda b^\partial)\big]_i .
\end{equation}

Fix $A\ge1$. For an interval $I$ in the prefix with
$m=|I|\le A S^{1/3}$ and $\sum_{i\in I}|k_i|\le A$, sum
\eqref{eq:drift} over the indices in $I$ where the recurrence
is defined. The terms from $k$ outside $I$ have bounded total
contribution by the uniform pointwise bound on $k$ and exponential
decay across each endpoint of $I$. The terms from $e$ contribute
at most $C_K\lambda\sqrt m\,\|e\|_2\le C_{K,A}$, and the two
boundary masses contribute at most $C_K\lambda$. Hence the sum
of the absolute logarithms is bounded by $C_{K,A}$. Every subinterval
product of the factors $-C_i$ and its reciprocal are therefore
uniformly bounded.

\section{Adaptive estimation from stationary copies}\label{sec:statistics}

The backward elimination supplies an exact recurrence. Propagating this
recurrence from the root over the entire chain can amplify measurement
errors. We use an independent pilot sample to select intervals, estimate
one field ratio across each interval and add the logarithms of the ratios.
The leading errors on different intervals can be correlated. A joint
moment estimate will allow us to add their squared coefficient norms.

We state the statistical result for any fixed number of bands. For a fixed
integer $J\ge3$, substitute \eqref{eq:rec} into \eqref{eq:rows} at setting
zero and write
\begin{equation}\label{eq:statbands}
 \lambda^{j-2} F_{i,j}=R_i^{(j)}x_i+k_i^{(j)}x_{i+1},
 \qquad 3\le j\le J.
\end{equation}
Set both coefficients to zero if $i+j>L$. Let $R_i,k_i$ be the resulting
vectors, write $|k_i|$ for Euclidean length and set $S_k=S(|k|)$
using \eqref{eq:energy} on the first $r$ edges. In particular,
$R_i h_i+k_i h_{i+1}=0$. The choice $J=3$ recovers \eqref{eq:k}.

\begin{proposition}[Adaptive upper bound]\label{prop:adaptive}
Consider the flat-polarization model with the field and bond bounds
above. Suppose that for each fixed $A\ge1$ there is a constant
$B_A\ge1$, uniform over the model class, with the following property.
For every interval $I=[a,b]\subseteq[0,r-1]$ of edges satisfying
\[
 m=|I|\le A S_k^{1/3},\qquad
 (m-1)\sum_{i=a+1}^b |k_i|^2\le4,
\]
we have
\begin{equation}\label{eq:statprod}
 B_A^{-1}\le\prod_{i=u}^{v-1}(-C_i)\le B_A
 \qquad (a\le u\le v\le b).
\end{equation}
For sufficiently small $\lambda,\gamma>0$ and $0<\alpha\le1/3$,
a single estimator, independent of $S_k$ and the unknown model
parameters, achieves simultaneous prediction on the prefix with
probability at least $1-\alpha$ whenever the total budget is at least
$C S_k\log(1/\alpha)/(\lambda^4\gamma^2)$. A sequential procedure
attains the same bound in expectation. Both use a constant number
of Pauli measurement patterns with words on at most $J+2$ consecutive
sites. Constants may depend on $J,T$ and the uniform bounds in the
hypothesis.
\end{proposition}

Each such interval satisfies $\sum_{i\in I}|k_i|\le |k_a|+2$
by Cauchy--Schwarz.
For $J=3$, \eqref{eq:compare} and \eqref{eq:drift} give the product
condition and $S_k\asymp S$ under the hypotheses of the main result.
We prove the proposition in the remainder of this section.

\subsection{Moment bounds for the raw data}

For each setting and signed offset, group the Pauli words representing
entries of $M_s$ according to the left end of their support modulo $J+2$.
The words within each group have disjoint supports. Use $n$ independent
copies per group. Let $Y$ be the vector of errors of the empirical
matrix entries, before any rescaling. For each deterministic real
coefficient vector $a$,
\begin{equation}\label{eq:statraw}
 \mathbb E\langle a,Y\rangle=0,\qquad
 \|\langle a,Y\rangle\|_{L^4}\le C n^{-1/2}\|a\|_2.
\end{equation}
To see this, first consider one group on a single copy. Its weighted
sum is measured as a Majorana quadratic form with coefficient matrix
of Frobenius norm at most $C\|a\|_2$. The independent normal-mode
occupations give Wick's rule. Indeed, in the normal-mode basis one
can cancel repeated Majoranas using anticommutation. The expectation
of the remaining product vanishes unless it consists of complete mode
pairs, in which case it factors with the sign of the reordering. This
is the pairing formula in that basis, and multilinearity gives it in
the original basis. In the fourth moment of the centered quadratic
form, the pairings internal to any one quadratic factor cancel.
The surviving graphs consist of two cycles of length two or one
cycle of length four. Each cycle contracts to a trace of alternating
coefficient and two-point matrices, possibly transposed. The two-point
matrix has operator norm at most two, as is seen in the normal-mode
basis. In each trace bound two coefficient factors in Frobenius norm
and the remaining factors in operator norm. This bounds the centered
fourth moment by $C\|a\|_2^4$. Expansion of the fourth moment of the
independent sample average and summation over the fixed number of
groups prove \eqref{eq:statraw}.

\subsection{Uniform extension of the elimination map}

Put $\tau=1/(\lambda^2\sqrt n)$. We use $f_i$ to denote any scalar
component of the recurrence coefficients $A_i,B_i,C_i,D_i$ or of
the vectors $R_i,k_i$. At the root we include the two fields in
\eqref{eq:root}, their logarithms and their ratio. We use smooth,
bounded extensions that agree with the formulas near the full set of
admissible data. This lets us control the errors without requiring
every measured entry on the chain to be accurate simultaneously.

Leave the diagonal unchanged. Divide first off-diagonal entries by
$\lambda$ and all other entries by $\lambda^2$. The resulting true
inputs lie in fixed compact intervals. Apply a smooth bounded cutoff
to each rescaled input which is the identity on a neighborhood of
its true range. Replace reciprocals in the elimination by bounded
smooth functions agreeing with the reciprocal near the admissible
denominators, which are uniformly separated from zero. Apply similar
cutoffs to the row outputs, keeping $-C_i,D_i$ positive and bounded
away from zero wherever they are defined. At the root use the adjugate
formula with the extended reciprocal of the determinant. Smoothly
truncate the two recovered root fields to $[1/2,3]$, keeping the map
unchanged near $[1,2]$, before taking logarithms or ratios.
All ranges can be chosen using just the prescribed parameter bounds
and the upper bound on $\lambda$.

The local operations have uniformly bounded first and second
derivatives in the rescaled inputs. In particular, in
\eqref{eq:statbands} the coefficients of the field variables use raw
entries divided by $\lambda^2$, and those of the bonds use entries
divided by $\lambda$. Only a bounded number of substitutions is needed
since $J$ is fixed. In the recursion for $(A_i,B_i,C_i,D_i)$ the
dependence on the next two rows carries factors $M_{i+2,i}$ and
$M_{i+3,i}/\lambda$ of orders at most $\lambda^2$ and $\lambda$,
respectively, even after the cutoffs. Thus the sum of the norms of
the two derivatives with respect to future rows is less than $1/4$
for sufficiently small $\lambda$. The vectors $R_i,k_i$ are read
out after this recursion and do not feed back into it.

For a direction $H$ in the rescaled input variables, group entries
by their left endpoint $j$ and denote the corresponding vector by
$H_j$. Uniformly on the extended domain there is a $\rho\in(0,1)$
such that
\begin{equation}\label{eq:statlocal}
 \begin{aligned}
 |D f_i[H]|&\le C\sum_j\rho^{|j-i|}|H_j|,\\
 |D^2 f_i[H,H]|&\le C\sum_j\rho^{|j-i|}|H_j|^2 .
 \end{aligned}
\end{equation}
Indeed, along the first derivative recursion each step advances by
at most two rows, and the sum of the norms of products at depth $d$
is at most $4^{-d}$. The second derivative satisfies the same
linear recursion with a forcing bounded by a constant times the sum
of squares of the local input directions and the two future first
derivatives. Apply weighted Cauchy--Schwarz to the first bound and
sum the resulting geometric kernels, increasing $\rho$ if necessary.
The fixed number of extra substitutions in \eqref{eq:statbands} and
the root formula preserve both estimates.

In the next display $D_{\rm raw}$ denotes the derivative at the true
data with respect to the original entries. We have
\begin{equation}\label{eq:statcoeff}
 \begin{aligned}
 \widehat f_i-f_i&=\xi_i^f+\epsilon_i^f,\qquad
 \xi_i^f=D_{\rm raw}f_i[Y],\\
 \|\epsilon_i^f\|_{L^2}&\le C\tau^2,\qquad
 \|\widehat f_i-f_i\|_{L^4}\le C\tau .
 \end{aligned}
\end{equation}
Each rescaling costs at most $\lambda^{-2}$, so these statements
follow from \eqref{eq:statlocal}, Taylor's integral remainder and
\eqref{eq:statraw}. In addition, for deterministic coefficients $b_i^f$,
\begin{equation}\label{eq:statjoint}
 \left\|\sum_{i,f} b_i^f \xi_i^f\right\|_{L^4}
 \le C\tau\left(\sum_{i,f}|b_i^f|^2\right)^{1/2}.
\end{equation}
Indeed, the transpose of the derivative in rescaled coordinates is
bounded on $\ell^2$ by summability of the kernel in \eqref{eq:statlocal}.
Apply \eqref{eq:statraw} to the resulting raw coefficients.

We also need a maximal form of \eqref{eq:statjoint}. For any interval
$I$,
\begin{equation}\label{eq:statprefix}
 \left\|\max_{j\in I}\left|
 \sum_{\substack{i\in I\\i\le j}}\sum_f b_i^f\xi_i^f
 \right|\right\|_{L^4}
 \le C\tau\left(\sum_{i\in I,f}|b_i^f|^2\right)^{1/2}.
\end{equation}
Give index $i$ weight $\sum_f|b_i^f|^2$, with total weight $W$.
Ignore zero weights. Split each interval at a weighted median,
recursing on the two intervals strictly to its left and right.
Each child has at most half the weight of its parent. At depth $d$
consider the left part including the median in each surviving
interval. These parts are disjoint, have weights at most $2^{-d}W$
each and have total weight at most $W$. By \eqref{eq:statjoint},
the fourth moment of the maximum absolute sum over the parts is
at most $C\tau^4 2^{-d}W^2$. Every prefix is a disjoint union of
at most one such part per depth. Summing the fourth roots proves
\eqref{eq:statprefix}.

\subsection{Choosing intervals with an independent pilot sample}

Use the preceding procedure with fresh pilot copies to estimate the
vectors $\widetilde k_i$. Apply \eqref{eq:cut} to $|\widetilde k|$
on the first $r$ edges. Let $z_i=|\widetilde k_i-k_i|$. For a fixed
small $\delta>0$, \eqref{eq:statcoeff} implies
\begin{equation}\label{eq:statpilot}
 \mathbb E\|z\|_4^4\le Cr\tau^4,\qquad
 \Pr\{\sqrt{S_k}\|z\|_4^2>\delta\}\le C_\delta S_k r\tau^4 .
\end{equation}
On the complementary event, \eqref{eq:l4} and
$\big||\widetilde k_i|-|k_i|\big|\le z_i$ show that
$S(|\widetilde k|)\asymp S_k$. All pilot weights are uniformly
bounded by construction. Thus \eqref{eq:cubes} gives, for the pilot
partition $\mathcal B$ and every block $I=[a,b]$ of length $m$,
\begin{equation}\label{eq:statblock}
 \sum_{I'\in\mathcal B}|I'|^3\asymp S_k,\qquad
 m\le C S_k^{1/3},\qquad
 m\sum_{i\in I}z_i^2\le m^{3/2}\|z\|_4^2\le C\delta .
\end{equation}
If $a>0$, then $\sqrt m\,\|\widetilde k\|_{2,I}\ge1$, where the
squared norm sums squared Euclidean lengths. Taking $\delta$ small
enough gives $m\sum_{i\in I}|k_i|^2\ge1/4$. On every block, including
the root block, minimality of the cut gives
$(m-1)\sum_{i=a+1}^b|\widetilde k_i|^2<1$. The triangle inequality
and \eqref{eq:statblock} imply
$(m-1)\sum_{i=a+1}^b|k_i|^2\le(1+\sqrt{C\delta})^2\le4$.
Consequently \eqref{eq:statprod} holds
on each pilot block with a fixed constant.

\subsection{Estimating the ratios on one block}

Condition on a pilot sample satisfying these bounds. Use an independent
set of copies to obtain the hatted coefficients, with the same number
$n$ per group. All moment estimates below are conditional on this
pilot sample. On a block $I=[a,b]$ of $m$ edges, set $x_a=1$ and use
\begin{equation}\label{eq:statfit}
 x_{i+2}=\widehat C_i x_i+\widehat D_i x_{i+1},
 \qquad a\le i<b .
\end{equation}
On the root block take $x_1=\widehat h_1/\widehat h_0$ using the root
estimates from \eqref{eq:root}. On each other block choose $x_{a+1}$
by imposing
\begin{equation}\label{eq:statagg}
 \sum_{i=a}^b
 \langle\widehat k_i,\widehat R_i x_i+\widehat k_i x_{i+1}\rangle=0 .
\end{equation}
This is a scalar linear equation after propagation of two initial
basis vectors. The noiseless solution is $x_i=h_i/h_a$. If a block
system is singular or a fitted ratio is nonpositive, return a fixed
admissible field and bond vector. The preceding smooth extensions
are used throughout, including at all sites past the target.

For the analysis write $x_i=(h_i/h_a)y_i$, with $y_a=1$. Define
\[
 g_a=1,\quad
 g_{i+1}=(-C_i)\frac{h_i}{h_{i+2}}g_i\quad(a\le i<b),\qquad
 y_{i+1}-y_i=g_i d_i\quad(i\in I).
\]
The field factors telescope, so $c\le g_i\le C$ by
\eqref{eq:statprod}. Write $\Delta C_i=\widehat C_i-C_i$ and use
the same convention for other coefficients. Subtracting the true
recurrence from \eqref{eq:statfit} gives the exact relations
\begin{equation}\label{eq:statdifference}
 \begin{aligned}
 d_{i+1}-d_i&=f_i y_i+l_i d_i,\qquad a\le i<b,\\
 f_i&=\frac{\Delta C_i h_i+\Delta D_i h_{i+1}}{g_{i+1}h_{i+2}},
 & l_i&=\frac{\Delta D_i h_{i+1}g_i}{g_{i+1}h_{i+2}} .
 \end{aligned}
\end{equation}
On a nonroot block put $W=\sum_{i\in I}|k_i|^2\ge 1/(4m)$.
By the exact relation $R_i h_i+k_i h_{i+1}=0$,
\eqref{eq:statagg} becomes
\begin{equation}\label{eq:statweights}
 \begin{aligned}
 0&=\sum_{i\in I}\big\{(w_i+\Delta w_i)d_i+v_i y_i\big\},\\
 w_i&=|k_i|^2h_{i+1}g_i/W,\qquad
 \Delta w_i=(|\widehat k_i|^2-|k_i|^2)h_{i+1}g_i/W,\\
 v_i&=\langle\widehat k_i,h_i\Delta R_i+h_{i+1}\Delta k_i\rangle/W .
 \end{aligned}
\end{equation}
Here $v_i$ is a block error used only in this calculation, distinct from the potential in Theorem~\ref{thm:four}. In particular $w_i\ge0$ and $c\le\sum_{i\in I}w_i\le C$.
On the root block the initial condition becomes
$d_0=(\widehat h_1/\widehat h_0)(h_0/h_1)-1$.

\subsection{Remainder control and aggregation}

Let $f^0,v^0,d_0^0$ be the terms linear in the raw errors in
\eqref{eq:statdifference}, \eqref{eq:statweights} and the root
condition, respectively. In particular
$v_i^0=\langle k_i,h_i\xi_i^R+h_{i+1}\xi_i^k\rangle/W$.
Write $\operatorname{pref}(z)$ for the maximum absolute prefix sum
on the relevant index interval, with value zero on an empty interval.
Define
\[
 \begin{aligned}
 U&=m\{\operatorname{pref}(f^0)+\operatorname{pref}(v^0)+|d_0^0|\},\\
 V&=m\{\|f-f^0\|_1+\|v-v^0\|_1+|d_0-d_0^0|\},\\
 B&=\|l\|_1+\|\Delta w\|_1,\qquad a_m=\tau m^{3/2}.
 \end{aligned}
\]
Omit the terms from \eqref{eq:statweights} on the root block and
the root terms on every other block. We have $B\le B_1+B_2$, where
\[
 B_1=\|l\|_1+\frac{C}{W}\sum_{i\in I}|k_i||\Delta k_i|,\qquad
 B_2=\frac{C}{W}\sum_{i\in I}|\Delta k_i|^2
\]
with the same omissions and a sufficiently large fixed $C$.
We estimate the linear and quadratic errors separately.
\begin{equation}\label{eq:statmom}
 \|U\|_{L^4}+\|B_1\|_{L^4}\le C a_m,\qquad
 \|V\|_{L^2}+\|B_2\|_{L^2}\le C a_m^2 .
\end{equation}
For $U$ use \eqref{eq:statprefix} and
$\|k/W\|_{2,I}=W^{-1/2}\le2\sqrt m$. For $B_1$ use
\eqref{eq:statcoeff} and $\sum_I|k_i|\le\sqrt{mW}$, giving
$C\tau(m+\sqrt{m/W})$. For $B_2$ the bound is $Cm\tau^2/W$.
The $f$ and root remainders cost at most $Cm^2\tau^2$ in
$\|V\|_{L^2}$. In $v-v^0$ the true $k_i$ multiplies a second-order
remainder, and $\Delta k_i$ multiplies errors of order $\tau$ in
$L^4$. By H\"older and the triangle inequality, their contribution
to $\|V\|_{L^2}$ is at most
\[
 Cm\tau^2\left(\sum_{i\in I}|k_i|+m\right)/W\le Cm^3\tau^2 .
\]
No independence between the coefficients of a row is used.

For any solution put $D=m\|d\|_\infty$. Then
$\max_i|y_i-1|+\sum_{i\in I}|y_{i+1}-y_i|\le CD$.
Summation by parts bounds each prefix of $f^0 y$ by
$C\operatorname{pref}(f^0)(1+D)$. Hence \eqref{eq:statdifference}
gives
\[
 m\max_{i\in I}|d_i-d_a|
 \le C\{(U+V)(1+D)+BD\}.
\]
For a nonroot block apply the same summation by parts to $v^0 y$
in \eqref{eq:statweights}. The positive lower bound on $\sum w_i$
then controls $m|d_a|$ by the same right hand side. The root
condition gives this bound directly. Thus, on
$\mathcal G_I=\{U+V+B\le c_0\}$ with $c_0$ sufficiently small,
$D\le C(U+V)$. The corresponding homogeneous system has $y_a=0$
and the bound for $D$ has no constant term, so it has only the zero
solution. The system is square and therefore has a unique solution.
Decreasing $c_0$ if necessary ensures $1/2\le y_i\le3/2$.
By \eqref{eq:statmom}, $\Pr(\mathcal G_I^c)\le C a_m^4$, using
fourth moments for $U,B_1$ and second moments for $V,B_2$.

Define the linearized solution by
$d_{i+1}^{(1)}-d_i^{(1)}=f_i^0$ and either
$\sum_{i\in I} w_i d_i^{(1)}=-\sum_{i\in I}v_i^0$ or
$d_0^{(1)}=d_0^0$ at the root. Subtract these equations from
\eqref{eq:statdifference} and \eqref{eq:statweights}. Applying
summation by parts to the products of the linear terms with $y-1$
on $\mathcal G_I$ gives
\[
 m\|d-d^{(1)}\|_\infty\le C\{V+(U+B)D\}.
\]
It follows that for $a\le j\le b+1$ on $\mathcal G_I$,
\begin{equation}\label{eq:statlog}
 \log y_j=\sum_{i=a}^{j-1}g_i d_i^{(1)}+\mathcal R_j,\qquad
 \left\|\mathbf1_{\mathcal G_I}\max_j|\mathcal R_j|\right\|_{L^2}
         \le C a_m^2 .
\end{equation}
Indeed on $\mathcal G_I$, $V^4\le c_0^2 V^2$ gives
$\|\mathbf1_{\mathcal G_I}D\|_{L^4}\le C a_m$.
The logarithm costs an additional $O(D^2)$ beyond its linear term.
Use H\"older for $(U+B_1)D$ and the boundedness of $D$ on the event
for $B_2D$. These estimates and \eqref{eq:statmom} give
\eqref{eq:statlog}.

The coefficient vector of the linear term in \eqref{eq:statlog},
viewed as a linear combination of the $\xi_i^f$, has Euclidean norm
at most $Cm^{3/2}$. To verify this, the solution for $d^{(1)}$ uses
prefix sums of $f^0$ with a common weighted mean subtracted on a
nonroot block. The coefficient of each $f_i^0$ in each slope is
bounded, and summing the slopes costs at most $Cm$ per coefficient.
The term $\sum v_i^0$ has coefficient norm at most $C/\sqrt W$
before summation of the slopes. The root term has bounded initial
coefficient norm.

To estimate $\log h_j$ for $j\le r$, start with the estimated root
logarithm and add the estimated log ratios on the complete blocks
preceding $j$ and the last partial block. Project the result onto
$[0,\log 2]$ and exponentiate. Estimate $p_i$ for $i<r$ by
\eqref{eq:rec} using these fields and the hatted coefficients, with
projection onto $[1,2]$.

\paragraph{All sites of the prefix on one event.}
Let $a=\tau\sqrt{S_k}$ and first take $a$ sufficiently small.
By \eqref{eq:statblock}, $\sum_I a_{|I|}^2\le Ca^2$.
For each block use the linear term of \eqref{eq:statlog} at its
\emph{right endpoint} $b+1$. Concatenate its coefficients with those
for the other blocks, in increasing edge order. Conditional on the
pilot, this is one deterministic coefficient array with squared
norm at most $C\sum_I |I|^3\le C S_k$. Indeed the row indices are
disjoint, even though their raw inputs overlap. At the block boundaries,
the sums of these endpoint terms are prefixes of that array applied
to the $\xi_i^f$. Thus \eqref{eq:statprefix} bounds the $L^4$ norm of
their maximum absolute value by $Ca$. The initial root log error
has linear part of norm at most $C\tau$ separately.

For a last, possibly incomplete block, the defining equations of
$d^{(1)}$ give $m\|d^{(1)}\|_\infty\le C U$. Consequently the maximum
of \emph{all} partial-block linear terms has $L^4$ norm at most
$C(\sum_I a_{|I|}^4)^{1/4}\le Ca$. Together these bounds control
the maximum absolute linear error over $0\le j\le r$ before any
restriction on the fitting data.

The probability that any block fails is at most
$C\sum_I a_{|I|}^4\le Ca^4$. On the intersection of the good events,
the sum of the maximal absolute remainders, including the initial
root log remainder, has $L^2$ norm at most $Ca^2$ with the event
indicator, by \eqref{eq:statlog} and \eqref{eq:statcoeff}.
If this sum is $R$, compare the projection with and without the
remainders. Nonexpansiveness and the diameter of the log interval
bound the additional error by $\min\{R,\log 2\}$. Its fourth power is at
most $(\log 2)^2 R^2$. Exponentiation on this interval is Lipschitz.
All estimates on failure are bounded by projection or the fallback.
The maximum row error in $A,B$ on the prefix has $L^4$ norm at most
$C\tau r^{1/4}\le Ca$ by \eqref{eq:statcoeff}. This proves
\begin{equation}\label{eq:statparameters}
 \left\|\max_{0\le j\le r}|\widehat h_j-h_j|
       +\max_{0\le i<r}|\widehat p_i-p_i|\right\|_{L^4}
 \le C\tau\sqrt{S_k}.
\end{equation}
The bound holds conditional on every pilot satisfying
\eqref{eq:statblock} and the mass and product bounds that follow it.
It holds unconditionally as well, since the pilot failure probability
in \eqref{eq:statpilot} is at most $Ca^4$ by $r\le C S_k$.

\subsection{Propagation to the prediction task}

Continue the field recurrence from $\widehat h_{r-1},\widehat h_r$
to the right, projecting at every step onto $[1,2]$. Compute the
remaining bonds by \eqref{eq:rec} with the same projection.
For $B_0>1$ set $w_i=B_0^{(i-r)_+}$ and define
\[
 D_r=\max\left\{\max_{0\le i\le L}\frac{|\widehat h_i-h_i|}{w_i},
                 \max_{0\le i<L}\frac{|\widehat p_i-p_i|}{w_i}\right\}.
\]
We can choose a fixed $B_0$ such that
\begin{equation}\label{eq:statglobal}
 \|D_r\|_{L^4}\le C\tau\sqrt{S_k}.
\end{equation}
In fact the next field error is at most $C$ times the preceding two
errors plus $C(|\Delta C_i|+|\Delta D_i|)$ by boundedness and projection.
By \eqref{eq:statcoeff} and \eqref{eq:statparameters}, iteration gives
$L^4$ errors at most $C a B_*^{(j-r)_+}$ for the field and any bond
starting at $j$, for some fixed $B_*>1$. Use $B_0>B_*$, sum fourth
powers of the weighted errors strictly to the right of $r$, include
the bond at $r$ separately when present and use the prefix maximum
on the left. If the fallback has been triggered, its contribution
to each error norm is at most $Ca$ by the failure bounds. This proves
\eqref{eq:statglobal} with the same conditional and unconditional
interpretations.

For a single-site effect $E$ at any $0\le t\le r$, write
\[
 E_H(v)=e^{\mathrm i vH}Ee^{-\mathrm i vH},\qquad
 c_i(v)=\max_{P=X,Y,Z}\|[P_i,E_H(v)]\|_{\rm op}.
\]
Differentiate
the commutator and integrate its homogeneous unitary evolution.
The on-site term contributes at most $4c_i$ and a bond $ij$
contributes at most $4(c_i+c_j)$ by the product rule for a
commutator. Hence $c(v)\le2e^{Gv}\mathbf e_t$ componentwise, with
$G$ tridiagonal of diagonal $12$ and neighboring entries $4$.
Duhamel's formula bounds the absolute probability error by
\[
 \int_0^T\left(
 \sum_i|\Delta h_i|c_i(v)+
 \lambda\sum_i|\Delta p_i|\{c_i(v)+c_{i+1}(v)\}
 \right)\,dv .
\]
Since $w$ is nondecreasing, $\lambda\le1$, $G$ is symmetric and
$Gw\le C_{B_0}w$, this is at most
\[
 6D_r\int_0^T(e^{Gv}w)_t\,dv\le C_T D_r ,
\]
where $w_t=1$ for all $t\le r$. The upper bound is simultaneous
over the prefix, the new input, the local effect and time.
In particular \eqref{eq:statglobal} and Markov's inequality give
\begin{equation}\label{eq:fixedtail}
 \Pr\{D_r>\gamma/C_T\}\le
 C_T'\left(\frac{S_k}{n\lambda^4\gamma^2}\right)^2 .
\end{equation}
This holds on fresh fitting data conditional on any admissible pilot
as above, or unconditionally with the independent pilot of size $n$
per group. If $\tau\sqrt{S_k}$ is outside the small range, increase the constant so the right side is at least one. We may take $n\ge C S_k/(\lambda^4\gamma^2)$ to make the
failure probability at most $1/6$. The number of groups is bounded
in terms of $J$ alone.

\subsection{Choosing the budget sequentially}

Let $H_j=2^j r$, $j\ge0$. At stage $j$ take an independent pilot
with $n_j=\lceil A H_j/(\lambda^4\gamma^2)\rceil$ copies per group.
Stop at the first stage $J_*$ with
$S(|\widetilde k^{\,j}|)\le H_j$. This occurs no later than the
first stage with $H_j\ge S(0)$, by monotonicity in the squared
potential. Use the partition of the stopping pilot and fit with
$n_{J_*}$ \emph{fresh} copies per group.

For the proof generate all pilots independently in advance. Write
$z_i^j=|\widetilde k_i^{\,j}-k_i|$ and call stage $j$ good if
$\|z^j\|_4\le\epsilon H_j^{-1/4}$, with a small fixed $\epsilon>0$.
By \eqref{eq:statpilot} the probability of a bad stage is at most
\[
 C\epsilon^{-4}\gamma^4 r/(A^2 H_j)=\zeta\,2^{-j}.
\]
At any good stage that stops, \eqref{eq:pilotlip} gives
\[
 H_j^{-1/4}\le S(|\widetilde k^{\,j}|)^{-1/4}
 \le S_k^{-1/4}+\tfrac12\epsilon H_j^{-1/4}.
\]
Thus $H_j\ge(1-\epsilon/2)^4 S_k$ and
$S_k^{1/4}\|z^j\|_4\le\epsilon/(1-\epsilon/2)$.
Take $\epsilon$ small enough for the pilot conditions following
\eqref{eq:statpilot}. On every such stopping history the conditional
bound \eqref{eq:fixedtail} applies to the fresh fit. Choosing $A$
sufficiently large makes its failure probability at most $1/6$ and
the probability of any bad pilot at most $2\zeta\le1/6$.
This proves success probability at least $2/3$ and justifies reuse
of the selected pilot for the partition.

Conversely, with $\epsilon\le1/8$, a good stage with $H_j\ge2S_k$
must stop, by the other direction of \eqref{eq:pilotlip} and
$2^{1/4}-\epsilon/2>1$. Define the deterministic index $j_0=\min\{j:H_j\ge 2S_k\}$,
so $H_{j_0}\le C S_k$ since $r\le C S_k$. Independence gives
\[
 \Pr\{J_*\ge j_0+t\}\le
 \prod_{\ell=0}^{t-1}\big(\zeta\,2^{-(j_0+\ell)}\big)
 \le\zeta^t 2^{-t(t-1)/2}\qquad(t\ge1).
\]
The cost through stage $j$, including a final fit if selected,
is at most $C A H_j/(\lambda^4\gamma^2)$. Summing with this tail
gives expected total cost at most $C S_k/(\lambda^4\gamma^2)$.

\paragraph{Arbitrary confidence with one output Hamiltonian.}
Repeat the entire procedure independently an odd number $b$ of
times, with $b$ of order $\log(1/\alpha)$, and take coordinatewise
medians of the estimated fields and normalized bonds. For either
budget rule the probability of at least half the fits missing
$D_r\le\gamma/C_T$ is at most $(2\sqrt{2}/3)^b$, by applying Markov's
inequality to $2$ raised to the number of failures. Otherwise the
median is in the same weighted coordinate box around the truth,
and in the physical box. Its Hamiltonian therefore works for all
the requests at once. Both fixed and expected costs increase by
the factor $b$. This proves Proposition~\ref{prop:adaptive}.

\section{A lower bound from the full stationary states}\label{sec:lower}

We construct two Hamiltonians whose predictions differ at the target
while both stationary inputs remain close. The same bond formula
works for both lower bounds. The two constructions differ in their
choice of the slope of the field perturbation.

\subsection{A testing criterion}

For two models on the same chain, write primes for the parameters of the
second model. In both models the applied field at the root is the same.
Define
\begin{equation}\label{eq:low-residual}
 \mathcal R_s(T'_s)=(T'_s)^{\mathsf T}Q_s-Q_s^{\mathsf T}T'_s,
 \qquad s=0,1 .
\end{equation}
The matrix $Q_s$ here is always the polar factor of the first model.
In particular, $\mathcal R_s(T_s)=0$, and the residual is linear in
$T'_s-T_s$.

\begin{lemma}[Testing two stationary models]\label{lem:testing}
Suppose both models are in the parameter box and have the same flat
polarizations $q_s$ in each setting. For sufficiently small $\lambda$,
\begin{equation}\label{eq:low-polar}
 \|M'_s-M_s\|_F=q_s\|Q'_s-Q_s\|_F
       \le C\|\mathcal R_s(T'_s)\|_F .
\end{equation}
Their quantum relative entropy, with natural logarithms, satisfies
\begin{equation}\label{eq:low-entropy}
 D(\rho_s\Vert\rho'_s)
   =\frac{q_s\operatorname{arctanh}(q_s)}{2}\|Q'_s-Q_s\|_F^2
   \le C\|\mathcal R_s(T'_s)\|_F^2 .
\end{equation}
Suppose, in addition, that for some $\delta>0$ and a fixed $B_0$,
\begin{equation}\label{eq:low-separation}
 |h'_r-h_r|\ge\delta,\qquad
 \|h'-h\|_\infty+\|p'-p\|_\infty\le B_0\delta .
\end{equation}
There is a single prediction request, depending only on $r,T,B_0$
and the chain size, whose probabilities differ by at least
$c_{T,B_0}\delta$. If the separation exceeds $2\gamma$ and a
procedure succeeds on both models with probability at least $1-\alpha$,
$0<\alpha\le1/3$, then under \emph{each} model $\theta$ its copy count
$N$ satisfies
\begin{equation}\label{eq:low-testing}
 \mathbb E_\theta N\sum_{s=0}^1\|\mathcal R_s(T'_s)\|_F^2
 \ge c\log(1/\alpha).
\end{equation}
This allows adaptive choices of setting, stopping and collective
measurements.
\end{lemma}

\begin{proof}
Fix $s$ and put $P'=Q_s^{\mathsf T}T'_s$,
$B=(P'+(P')^{\mathsf T})/2$. The estimate
$\|Q_s-I\|_{\mathrm{op}}\le C\lambda$ follows from the uniformly
convergent expansion of the polar factor. Since $T'_s$ differs from its
positive diagonal by at most $2\lambda$ in operator norm, $B\ge cI$.
Write $P'=UA$ with $U=Q_s^{\mathsf T}Q'_s$ orthogonal and
$A=(Q'_s)^{\mathsf T}T'_s\ge cI$. Set $F=P'-B$. Then
\[
 B(U-I)+(U-I)A=F-F^{\mathsf T}U .
\]
Taking the Frobenius inner product with $U-I$ gives
$2c\|U-I\|_F^2\le 2\|F\|_F\|U-I\|_F$. Since
$2F=-\mathcal R_s(T'_s)$, this proves \eqref{eq:low-polar}.

For $\alpha_s=\operatorname{arctanh}(q_s)$, independence of the
normal-mode occupations gives
\[
 \log\rho_s=\alpha_s\sum_{i,j}(Q_s)_{ij}\,\mathrm i c_{2i}c_{2j+1}
       -(L+1)\log(2\cosh\alpha_s) I .
\]
The scalar term is unchanged in the second model. Taking the expectation
of $\log\rho_s-\log\rho'_s$ in $\rho_s$ yields
$q_s\alpha_s\langle Q_s,Q_s-Q'_s\rangle_F$.
Both squared Frobenius norms equal $L+1$, which proves
\eqref{eq:low-entropy}.

Prepare the $+1$ eigenstate of $Y_r$ at the target and the $+1$
eigenstate of $Z$ elsewhere. Use the effect $(I+Z_r)/2$. At time zero
the derivative of its probability under the uncontrolled Hamiltonian is
$h_r$, since every bond commutes with this effect. To bound the remaining
terms uniformly in $L$, interpolate linearly between the two Hamiltonians.
In a nested commutator of order $j$ starting at the target, the support
grows by at most one site per step. At step $k$ at most $Ck$ local terms
can contribute. There are thus at most $C^j j!$ nonzero sequences.
The derivative of each coefficient product along the interpolation is at
most $j C^j B_0\delta$. Including the commutator norms and the Taylor
factor $1/j!$, the difference of all terms of order at least two at
time $v$ is bounded by
\[
 B_0\delta\sum_{j\ge2}j(Cv)^j\le C' B_0\delta v^2
\]
for sufficiently small $v$. Choose a fixed $0<v\le T$ such that this
bound is at most $\delta v/2$. The absolute probability difference is
at least $\delta v/2$.

Use the prediction to choose the closer of the two probabilities.
Fix either model $\theta$ and write $\theta'$ for the other.
If $\mathbb E_\theta N<\infty$, truncate at
$n=\lfloor12\mathbb E_\theta N\rfloor$ copies and declare $\theta'$
on timeout. Let $A_*$ be the event of declaring $\theta$.
By Markov's inequality, including the case $n=0$,
\[
 p=\Pr_\theta(A_*)\ge1-\alpha-1/12\ge7/12,\qquad
 q=\Pr_{\theta'}(A_*)\le\alpha .
\]
The second bound needs no estimate of $\mathbb E_{\theta'}N$.

Giving $n$ copies of \emph{each} setting allows the truncated
strategy to be simulated by one binary measurement, by supplying
the next unused copy of the chosen setting at each request. By
data processing and additivity of quantum relative entropy
\cite{Wilde}, with $\operatorname{kl}$ the binary relative entropy,
\[
 n\sum_{s=0}^1D(\rho_{s,\theta}\Vert\rho_{s,\theta'})
 \ge\operatorname{kl}(p,q)\ge\operatorname{kl}(7/12,\alpha)
 \ge c\log(1/\alpha).
\]
The second inequality follows by monotonicity for $p>q$. For the
last, the ratio to $\log(1/\alpha)$ is positive and continuous on
$(0,1/3]$ with limit $7/12$ at zero. In particular a zero budget is
impossible. By \eqref{eq:low-entropy} the divergences here are the
same in both directions, since the polarizations match across the
models. This proves \eqref{eq:low-testing} separately for each choice
of $\theta$. An infinite expectation already satisfies the bound,
as separation precludes two identical inputs under the success premise.
\end{proof}

\subsection{One perturbation for both lower bounds}\label{sec:common}

We use the exact elimination coefficients at setting zero. For
$i<L$, extend \eqref{eq:statbands} to every existing offset and put
\[
 b_i^{\rm all}=\sum_{j=3}^{L-i}|k_i^{(j)}|,\qquad
 \mathfrak d_i=d_{i+1}+C_i d_i\quad(0\le i\le L-2),\qquad
 \mathcal A(d)=\|\mathfrak d\|_2+\|b^{\rm all}d\|_2 .
\]
An empty sum is zero. Let $r\ge2$. Take any $d\ge0$ on the first
$r$ edges, extended by zero, with
\begin{equation}\label{eq:low-slope}
 d_0=0,\qquad \sum_{i<r}\frac{d_i}{h_i h_{i+1}}=1 .
\end{equation}
Set $f_0=0$, $f_{i+1}-f_i=d_i/(h_i h_{i+1})$ on the whole chain.
At an interior reference define
\begin{equation}\label{eq:fourtrial}
 x_i=h'_i=h_i(1+\delta f_i),\qquad
 p'_i=A_i x_i+B_i x_{i+1},\qquad q'_s=q_s .
\end{equation}
The same physical bonds are used in both settings. We have
$f_0=f_1=0$, $0\le f_i\le1$, and $f_i=1$ for $i\ge r$.
Thus $h'_r-h_r\ge\delta$ and all parameter changes are $O(\delta)$,
since the row coefficients are bounded. A fixed interior margin
keeps the new parameters in the box for sufficiently small $\delta$.

\paragraph{Residual estimate.}
For these alternatives we claim
\begin{equation}\label{eq:common}
 \max_{s=0,1}\|\mathcal R_s(T'_s)\|_F
 \le C\delta\lambda^2\mathcal A(d).
\end{equation}
Subtracting the true recurrence multiplied by $1+\delta f_{i+1}$
gives the defect
\begin{equation}\label{eq:fourdef}
 \xi_i=x_{i+2}-C_i x_i-D_i x_{i+1}
    =\delta\,\mathfrak d_i/h_{i+1}.
\end{equation}
For each row $i$ compare the trial fields with the exact continuation
from $x_i,x_{i+1}$ by \eqref{eq:rec}. Through site $i+j+1$ the
field discrepancies and those of the required bonds are bounded by
$C^{j+1}\sum_{\ell=i}^{i+j}|\xi_\ell|$, omitting nonexistent terms.
This follows by iterating the inhomogeneous recurrence. For $j=1$
only the next bond can differ. The error in the upper entry of
$\mathcal R_0$ is exactly $\lambda(Q_0)_{i+2,i}B_{i+1}\xi_i$ when
the bond exists, hence $O(\lambda^3|\xi_i|)$. At $j\ge2$ the norm
along the band is at most $(j+1)(C\lambda)^j\|\xi\|_2$ by
\eqref{eq:rows} and the geometric polar bounds. Their sum, including
the first band, is $O(\lambda^2\|\xi\|_2)$.

The continuation has zero residual on the first two bands. At each
$j\ge3$ its upper entry at $(i,i+j)$ equals
\[
 -\frac{\lambda^2}{q_0}k_i^{(j)}
       \left(x_{i+1}-\frac{h_{i+1}}{h_i}x_i\right)
 =-\frac{\delta\lambda^2}{q_0h_i} k_i^{(j)}d_i .
\]
Taking the Euclidean norm within a row costs at most its absolute
sum. Including the transposed entries and the continuation error
gives \eqref{eq:common} at setting zero.

For the other setting put $\Delta T=T'_s-T_s$ and $\Delta Q=Q_1-Q_0$.
The former is independent of $s$. Hence
\[
 \mathcal R_1(T'_1)-\mathcal R_0(T'_0)
 =\Delta T^{\mathsf T}\Delta Q-\Delta Q^{\mathsf T}\Delta T .
\]
The first two rows of $\Delta T$ vanish. The constant term of
$\Delta Q$ is zero, and its coefficient at degree $m$ at $(i,j)$
vanishes unless $i+j\le m$, since a contributing path must visit the
root. In particular the degree-one term drops out. Starting from
$d_0=0$ and iterating $d_{i+1}=-C_i d_i+\mathfrak d_i$ gives
$|d_i|+|f_i|\le C^{i+1}\|\mathfrak d\|_2$. Thus on the first
$m+2$ rows the entries of $\Delta T$ are bounded by
$C^{m+1}\delta\|\mathfrak d\|_2$. We expand only $\Delta Q$ here,
holding the actual increment fixed. The polar coefficients are
bounded by $C^{m+1}$ and the number of contributing pairs by
$(m+1)^2$. Summing from degree two proves \eqref{eq:common}.

\paragraph{The first target.}
For $r=1$ take $h'_0=h_0-\delta$, $h'_1=h_1+\delta$ and leave all
other fields unchanged. Keep $q'_s=q_s$ and set
$p'_i=u_i(h'_i+h'_{i+1})$ on \emph{every} edge. In particular the
second bond changes while the first stays fixed. Since the sum of
fields on the root edge is unchanged, this preserves the bond ratios
in both settings. The first-order residual vanishes by \eqref{eq:bands}.
The increments involve a bounded number of rows. At degree $m$ the
residual has $O((m+1)^2)$ possible entries, each bounded by
$C^{m+1}\delta$. Thus
\begin{equation}\label{eq:low-first}
 \max_{s=0,1}\|\mathcal R_s(T'_s)\|_F\le C\delta\lambda^2 .
\end{equation}

\subsection{A lower bound in terms of field contrasts}

We now impose \eqref{eq:assumption}. The estimate needed here for
the distant offsets follows directly from freezing. In the notation
of Section~\ref{sec:freeze},
\begin{equation}\label{eq:low-frozen}
 |B_i-u_i|+|C_i+1|+\sum_{j=4}^{L-i}|k_i^{(j)}|
 \le C\lambda^2(P*V)_i ,
\end{equation}
omitting $C_i$ where undefined. To verify the uniformity in $j$,
the coefficient of degree $m$ in $k_i^{(j)}$ vanishes for $m<j-2$.
At $m\ge j-2$ it uses a radius $C(m+1)$ and is bounded, together
with its first parameter derivatives, by $C^{m+1}$. Indeed, propagate
the pair $(0,1)$ for at most $j+1$ steps on the uniform complex
neighborhood of Section~\ref{sec:elimination}. This costs $C^{j+1}$,
absorbed in $C^{m+1}$ since $j\le m+2$. The raw row in
\eqref{eq:statbands} costs at most two powers of $\lambda$ and
uses the polar coefficient bounds there. In the product at total
degree $m$ the windows are contained in the union of the local
windows of degree at most $m+2$ along these $j+1$ steps.

On constant $\beta,u$ windows Lemma~\ref{lem:freeze} gives $B_i=u_i$
and vanishing residuals at every offset, coefficient by coefficient.
The argument for \eqref{eq:freeze} therefore bounds each coefficient
above by $C^{m+1}\sum_{|t-i|\le C(m+1)}V_t$, including at a boundary.
The same reasoning applies to $B_i-u_i,C_i+1$, whose series start
at degree two. There are at most $m+2$ offsets at degree $m$.
Summing from $m=2$ as in \eqref{eq:freeze} proves \eqref{eq:low-frozen}.

For $r\ge2$ take the nonnegative test vector of Lemma~\ref{lem:blocks}
for $\lambda\nu$, omitting a root singleton and normalizing by
\eqref{eq:low-slope}. Since the weights in that normalization are
between $1/4$ and $1$, we obtain
\[
 \|\nabla d\|_2+\lambda\|\nu d\|_2\le C/\sqrt S.
\]
Use \eqref{eq:weighted} and \eqref{eq:low-frozen} on $d$.
The defect is $\mathfrak d_i=d_{i+1}-d_i+(1+C_i)d_i$, and
\eqref{eq:compare} controls the third-offset term
$\|k^{(3)}d\|_2$. Thus $\mathcal A(d)\le C_K/\sqrt S$ and
\eqref{eq:common} gives
\begin{equation}\label{eq:low-final}
 \max_{s=0,1}\|\mathcal R_s(T'_s)\|_F
       \le C_K\delta\lambda^2/\sqrt S .
\end{equation}

\paragraph{Admissibility of the neighboring model.}
The bond adjustment is already contained in \eqref{eq:fourtrial}.
Indeed, subtracting a multiple of the true pair gives
\[
 p'_i-u_i(x_i+x_{i+1})=\delta(B_i-u_i)d_i/h_i,\qquad
 \beta'_i-\beta_i=
 \frac{\delta(d_i-d_{i+1})}{(h'_i+h'_{i+2})(h_i+h_{i+2})}.
\]
Consequently $\|u'-u\|_2\le C_K\delta/\sqrt S$ by
\eqref{eq:low-frozen} and \eqref{eq:weighted}, and
$\|\nu'-\nu\|_2\le C\delta/\sqrt S$ on the entire chain.
For any prefix test vector $z$, \eqref{eq:cubes} gives
\[
 \|\lambda(\nu'-\nu)z\|_2
 \le C\delta\lambda S^{-1/3}\sqrt{\mathcal E_{\lambda\nu}(z)} .
\]
The triangle inequality for square roots of energies gives
$S'=S(\lambda\nu')\asymp S$. In \eqref{eq:assumption} we may use
\[
 e'=e+KJ|\nu'-\nu|+\lambda|\nabla(u'-u)|.
\]
The convolution $J$ and the first difference are bounded on $\ell^2$.
Hence $\|e'\|_2\le C_K(S')^{-1/6}$, which gives a fixed enlargement
of $K$. For $r=1$ the preceding two-field construction has $u'=u$,
$\|\nu'-\nu\|_2\le C\delta$ and $S\asymp S'\asymp1$, so it gives
the same conclusions by \eqref{eq:low-first}.

In either case take $\delta$ to be a sufficiently large fixed
multiple of $\gamma$ for the request in Lemma~\ref{lem:testing},
then restrict $\gamma$ for the interior margin. This alternative
is independent of $\alpha$. By \eqref{eq:low-final} and
\eqref{eq:low-testing}, each expected cost is at least
$c_{T,K}S\log(1/\alpha)/(\lambda^4\gamma^2)$. This proves the lower
bound of Theorem~\ref{thm:main}.

\begin{remark}
For a prediction at the root, the same two-field perturbation used for
$r=1$ gives the lower bound $c\log(1/\alpha)/(\lambda^4\gamma^2)$.
The prefix guarantee with $r=1$ gives the matching upper bound
since $S_v\asymp1$.
\end{remark}

\section{Control of all higher offsets}\label{sec:four}

We drop \eqref{eq:assumption}. In this section the measured
coefficients $k_i^{(3)},k_i^{(4)}$ are kept on the entire chain,
including the part beyond the target. Only $S_v$ and its partition
use the prefix. Our objective is Proposition~\ref{prop:allbands},
which bounds the effects of the omitted offsets in two norms.
The proof uses identities for the model at setting zero. The
auxiliary quantities introduced here enter only in the proof.

\subsection{Cancellation of low-order spatial variations}

Write $\Delta y_i=y_{i+1}-y_i$ and $U_i=u_i^2$. At setting zero put
\begin{equation}\label{eq:jet-G}
 \Pi_{i,j}=\prod_{a=i}^{i+j-1}u_a,\qquad
 (\mathcal G_j)_i=\frac{k_i^{(j)}}{q_0\lambda^{j-2}\Pi_{i,j}},
 \qquad G=\mathcal G_3 .
\end{equation}
We write $G_{j,i}=(\mathcal G_j)_i$ for a specified offset and $G_i$ for
the $i$th entry of $G$. Only existing rows enter the formulas.
We use the substitution in \eqref{eq:statbands} at every $j\ge3$.

A translation-covariant local expression uses the same smooth function
of a fixed finite window of relative indices at each interior row.
A local expression has \emph{difference order at least $p$} if all
powers below $p$ vanish in its expansion under the formal substitution
\[
 h_{i+t}=\sum_{a\ge0}H_a(\epsilon t)^a,\qquad
 U_{i+t}=\sum_{a\ge0}V_a(\epsilon t)^a.
\]
The constant values are positive and the other coefficients arbitrary.
For series in $\lambda$ we impose this condition coefficient by
coefficient on the doubly infinite chain. Each coefficient uses the
same local rule on a finite chain whenever its window misses both
ends. These Taylor identities impose no regularity on the data.

\begin{lemma}[Spatial cancellation]\label{lem:jets}
The expression $G$ has difference order at least three. For every $j\ge4$
there is a linear operator $L_j$, depending on the model, such that
\begin{equation}\label{eq:jet-H}
 H_j=\mathcal G_j-L_jG,\qquad
 (L_jG)_i=\sum_{\ell}(L_j)_{i\ell}G_\ell
\end{equation}
has difference order at least five. At $\lambda=0$, only
$i\le\ell\le i+j-3$ occur in this sum. On a finite chain the same
construction gives $\mathcal G_j,H_j,L_j$ up to the physical boundaries.
All three have convergent even series in $\lambda$. For each of them
the coefficient of $\lambda^{2d}$ in row $i$ involves only indices in
a radius $C(j+d+1)$ about $i$. Its absolute value, summed over $\ell$
for $L_j$, is at most $C^{j+d+1}$. The same estimate holds for
partial derivatives in $h,U$ up to any fixed order, with a constant
depending on that order.
\end{lemma}

\begin{proof}
Let $T=T_0$, $Q=Q_0$ and $P=Q^{\mathsf T}T$. Take a trial solution
of \eqref{eq:rec} with $p_i^x=A_i x_i+B_i x_{i+1}$. The slopes
$s_i=h_i x_{i+1}-h_{i+1}x_i$ satisfy $s_{i+1}=-C_i s_i$. Choose $s_0=1$, $x_0=0$ and continue
by the recurrence, also backwards when working formally on
$\mathbb Z$. This is possible since $-C_i$ is bounded away from zero.
Let $X$ have diagonal $x_i$ and subdiagonal $-\lambda p_i^x$. Define
\[
 R=X^{\mathsf T}Q-Q^{\mathsf T}X,\quad
 A=Q^{\mathsf T}X+X^{\mathsf T}Q,\quad
 D=\mathcal D(T),\quad E=\mathcal D(X).
\]
The first two offsets of $R$ vanish, and at every larger offset
\begin{equation}\label{eq:jet-residual}
 R_{i,i+j}=-\lambda^j\Pi_{i,j}(s_i/h_i)(\mathcal G_j)_i .
\end{equation}
Indeed, subtract the true solution times $x_i/h_i$ from the two
initial fields in \eqref{eq:statbands}.

\paragraph{A block identity.}
Write $\operatorname{ad}_P Y=PY-YP$, $\mathcal S_P Y=PY+YP$ and
$\operatorname{Ad}_Q Y=QYQ^{\mathsf T}$. For $m=2,3$ put $n=2m-1$
and $B=\operatorname{ad}_D^n E$. Its diagonal blocks satisfy
\begin{equation}\label{eq:jet-block}
 2(B_{11}-B_{22})=
 \underbrace{(\operatorname{Ad}_Q+I)\mathcal S_P^n}_{\mathcal B}R
 +\underbrace{(\operatorname{Ad}_Q-I)\operatorname{ad}_P^n A}_{Y}.
\end{equation}
To verify this, conjugate $D,E$ by $\operatorname{diag}(Q,I)$,
with the transpose on the left. The new off-diagonal blocks of $D$
are both $P$, and those of $E$ are $(A-R)/2,(A+R)/2$.
Commuting with the transformed $D$ sends equal off-diagonal blocks
to equal diagonal blocks by $\operatorname{ad}_P$, and sends
opposite off-diagonal blocks to opposite diagonal blocks by
$\mathcal S_P$ with the initial lower block contributing to the
upper one. The next commutation returns to off-diagonal blocks.
After an odd number the two diagonal blocks are
$(\operatorname{ad}_P^n A\pm\mathcal S_P^n R)/2$ in that order.
Conjugating back gives \eqref{eq:jet-block}.
Each monomial in either diagonal block is an alternating product of
$m$ lower and $m$ upper bidiagonal factors. Consequently $B_{11}$
and $B_{22}$ have bandwidth at most $m$.

\paragraph{Solving for the more distant entries.}
Let $\mathcal H$ retain the ordered pairs $(a,b)$ with $|a-b|>m$
and $\mathcal N=I-\mathcal H$. On the range of $\mathcal H$ set
$\mathcal B_>=\mathcal H\mathcal B\mathcal H$. Equation
\eqref{eq:jet-block} implies
\begin{equation}\label{eq:jet-high}
 \mathcal H R=\mathcal K\mathcal N R-\mathcal B_>^{-1}\mathcal H Y,
 \qquad \mathcal K=-\mathcal B_>^{-1}\mathcal H\mathcal B\mathcal N .
\end{equation}
Here and below the inverse acts only on the retained entries.
At $\lambda=0$ the operator $\mathcal B$ is diagonal in matrix
entries, with multiplier $2(h_a+h_b)^n$ at $(a,b)$. Its restriction
is uniformly invertible. The expansion of the polar factor in
Section~\ref{sec:elimination} gives $Q-I=O(\lambda)$ and
$P-\operatorname{diag}(h)=O(\lambda)$ in both maximum absolute row
sum and maximum absolute column sum. Thus $\mathcal B_>$ differs
from its constant term by $O(\lambda)$ in the operator norm on
entrywise bounded matrices. The inverse follows from the Neumann
series, uniformly in the dimension. We may take $h,U$ in independent
compact positive intervals containing the physical ranges, using
$p_i=(h_i+h_{i+1})\sqrt{U_i}$. The estimates persist in a fixed
complex neighborhood on the square-root branch positive on the real
interval. Indeed the leading pivots stay away from zero on these
enlarged boxes, and the expansion in Section~\ref{sec:elimination}
applies after decreasing the radius in $\lambda$.

More precisely, a coefficient of degree $b$ in $\mathcal B$ connecting
$(a,b')$ to $(c,e)$ can occur only if
\[
 |a-c|+|b'-e|\le b,\qquad
 |a-c|+|b'-e|\equiv b\pmod 2 .
\]
This follows by counting bond steps in the two factors of each
left and right multiplication. Its parameter dependence is confined
to a radius $C(b+1)$ about the two output indices. The same properties
hold for the inverse and $\mathcal K$. Indeed the diagonal inverse
at degree zero makes no move and each other factor of the Neumann
series costs at least one degree. Step lengths add along a path,
and its endpoint distance is no larger and has the same parity.
Cauchy estimates give absolute row sums of the degree-$b$
coefficients at most $C^{b+1}$. On the infinite chain we use
\eqref{eq:jet-high} only as a formal identity. In each output entry
only finitely many inputs occur at a given degree. No global bound on
the trial solution or on its slopes is required.

For $m=2$, $\mathcal N R=0$. For $m=3$ the only possible nonzero
entries of $\mathcal N R$ are on the two third offsets. Write
\[
 K_{i,j;\ell}=\mathcal K_{(i,i+j),(\ell,\ell+3)}
                -\mathcal K_{(i,i+j),(\ell+3,\ell)} .
\]
Using \eqref{eq:jet-residual}, the first term of
\eqref{eq:jet-high} divided by $-\lambda^j\Pi_{i,j}s_i/h_i$
gives precisely $L_jG$ with
\begin{equation}\label{eq:jet-L}
 (L_j)_{i\ell}=\lambda^{3-j}K_{i,j;\ell}
   \frac{\Pi_{\ell,3}h_i}{\Pi_{i,j}h_\ell}\frac{s_\ell}{s_i}.
\end{equation}
The forward orientation costs at least $j-3$ steps, with equality
only for $i\le\ell\le i+j-3$. The reverse costs at least $j+3$.
Parity gives an even series after division. The slope ratio is a
product of $-C_t$ or their reciprocals between the two edges and
has an even series as well. At degree $2d$ in \eqref{eq:jet-L},
$|\ell-i|\le j-3+2d$, so these products and the ratios of the
$\Pi$'s cost at most $C^{j+d+1}$ on a fixed smaller complex domain.
Only a radius $C(j+d+1)$ is used by the local expansions.
The same bounds for $\mathcal G_j$ follow directly by propagating the pair
$(0,1)$ in \eqref{eq:rec} for at most $j$ steps. The polar band
bounds remove the factor $\lambda^j$ in the raw row and the product
$\Pi_{i,j}$ costs at most $C^j$ upon inversion. The series is even
by the same parity rule. Products and sums give the bounds for
$H_j$, and Cauchy estimates in the parameters give the asserted
derivative bounds. All these arguments apply to finite chains, with
paths required to stay inside the chain. When the entire dependence
neighborhood lies in the interior the formulas are identical to the
doubly infinite ones.

\paragraph{Counting spatial orders.}
Work now on the doubly infinite chain, coefficient by coefficient
in $\lambda$, with the spatial substitution centered at zero.
For a scalar matrix with finite bandwidth at each degree in $\lambda$,
assign an integer bound $a$ when the coefficient of $\epsilon^b$
on every fixed offset is a polynomial in the row index of degree
at most $b+a$. A negative degree means zero. All products are finite
at each order. The bounds add under multiplication. Under a commutator
of two such scalar matrices they add with a further subtraction of
one. In fact for individual shifts of lengths $u,v$ the row
polynomial is
\[
 p(i)q(i+u)-q(i)p(i+v),
\]
whose highest possible coefficient cancels.
This argument applies to each pair of powers of $\epsilon$ and
$\lambda$ separately.

The matrices $T,Q,Q^{\mathsf T},P$ have bound zero by translation
invariance of their local formulas. The recurrence coefficients have
the same bound. At spatial order zero the constant profile satisfies
$-C_i=1$ identically as a series in $\lambda$, by
Lemma~\ref{lem:freeze}. It follows that the diagonal sequence $s_i$
has bound zero. Indeed
$\Delta s_i=(-C_i-1)s_i$, and the coefficient at spatial order $b$
on the right has degree at most $b$ by induction. To get the
necessary improvement by one, observe that every spatial coefficient
of order $a\ge1$ in $-C_i-1$ has degree at most $a-1$. Its potential
degree-$a$ term is obtained by replacing each shifted index $i+t$
by $i$ in the spatial substitution, and hence vanishes by the same
constant-profile identity. Discrete summation therefore gives
degree at most $b$ for the coefficient of $s_i$.

Finally,
$\Delta(x_i/h_i)=s_i/(h_i h_{i+1})$, so $x_i$, $p_i^x$, $X$ and
$A$ have bound one. Since
\[
 Y=[Q,\operatorname{ad}_P^n A]Q^{\mathsf T},
\]
the $n+1$ commutators give bound $-n$. Thus $Y$ vanishes below
spatial order $n$. The inverse in \eqref{eq:jet-high} preserves
this vanishing because its coefficients are regular in $\epsilon$.
Dividing by $-\lambda^j\Pi_{i,j}s_i/h_i$ preserves it too, since
the $\lambda$ division only shifts the series and the other factors
are spatial units. Taking $m=2$ at offset three and $m=3$ at each
offset $j\ge4$ proves the two difference-order assertions.
\end{proof}

\subsection{A fifth difference detected by the fourth offset}
\label{sec:fifth}

In the small-coupling expansions, $[0]$ denotes the coefficient at $\lambda=0$,
after the indicated normalizations. We use $\Delta x_i=x_{i+1}-x_i$
and $U_i=u_i^2$. A superscript $[0]$ does not refer to the setting.
In particular, $G^{[0]}_i=-\nu_i/(1+h_{i+3}/h_i)$ by
\eqref{eq:kexp}. We will use the third offset twice. First it removes
a field term that is present even in the shortest paths at larger
offsets. Then the higher commutator in Lemma~\ref{lem:jets} removes
lower derivatives to every order in $\lambda$.

\begin{lemma}\label{lem:correct}
For $j=4,5,6$ there is a bounded smooth row $T_j$ depending only on
$h_i,\ldots,h_{i+j}$, acting on $G_i,\ldots,G_{i+j-3}$, such that
\begin{equation}\label{eq:correct}
 \mathcal G_j^{[0]}=T_jG^{[0]},\qquad
 \mathcal F_j=\frac{H_j-(T_j-L_j^{[0]})G}{\lambda^2}
\end{equation}
is regular at zero. Its interior coefficients have difference order
at least five. For $F=\mathcal F_4$, the leading interior coefficient at
constant field, for \emph{any} positive bond ratios, is
\begin{equation}\label{eq:fifth}
 F_i^{[0]}=\frac1{16}\Delta^5 U_{i-1}.
\end{equation}
\end{lemma}

\begin{proof}
At order $j$ the polar entries at offset $j$ use the unique shortest
path and contain one factor $u_\ell$ from each edge on it. In
\eqref{eq:rows} the term with $p_i$ has the same product at leading
order, and the term with $p_{i+j}$ first contributes two orders
later. The leading field recurrence depends only on $h$. Hence
$\mathcal G_j^{[0]}$ is a smooth function of just the fields in the window.
For constant $\beta$ it vanishes. Indeed we may then take constant
$u$ and apply the two independent solutions in
Lemma~\ref{lem:freeze}. This argument uses only the window, even at
a physical end. Equivalently the shortest-path identities for geometric
fields extend by clearing denominators in the two initial fields and
the recurrence parameter.

Use $h_i,h_{i+1},\beta_i$ and the differences
$\nu_i,\ldots,\nu_{i+j-3}$ as coordinates. They give a smooth
inverse by the field recurrence. In a fixed small neighborhood of
zero differences the straight segment to zero stays in an enlarged
positive field box by compactness. Integrating partial derivatives
along this segment expresses $\mathcal G_j^{[0]}$ as a smooth row times
$G^{[0]}$. Away from zero use the row proportional to the transpose
of this vector, dividing by its squared norm. Join the formulas
by a smooth cutoff. This constructs $T_j$ and proves regularity in
\eqref{eq:correct}.

Write $B=T_j-L_j^{[0]}$ with coefficients $B_t$ at shifts $t$.
Then $BG^{[0]}=H_j^{[0]}$ has difference order at least five.
We show that $BZ$ has this order whenever $Z$ is a
\emph{translation-covariant} local scalar expression of order at
least three. Write the formal profiles as $h(x),U(x)$ with $x=0$
at the row in question. Since $\beta_i=1/(2+\Delta^2h_i/h_{i+1})$,
the coefficient of $\epsilon^3$ in $G_i^{[0]}$ is
$a=-\tfrac18(h''/h)'$. The expansion at shift $t$ is
\[
 G_{i+t}^{[0]}=\epsilon^3a+\epsilon^4(b+t a')+O(\epsilon^5)
\]
with the same $a,b$ for all shifts. This follows by evaluating the
local rule at the translated base point $x=\epsilon t$.

Write $B_t=B_{t,0}+\epsilon B_{t,1}+O(\epsilon^2)$.
At order three, varying $h'''$ gives $\sum_t B_{t,0}=0$.
At order four the coefficient of $h^{(4)}$ gives
$\sum_t tB_{t,0}=0$, since $B_{t,1}$ uses only first derivatives
and $a'$ contains $-h^{(4)}/(8h)$. The remaining identity
$a\sum_t B_{t,1}=0$ gives $\sum_t B_{t,1}=0$ by varying $h'''$ again.
For $Z$ the same translation argument gives the expansion above with
its own $a,b$. The three moment identities therefore kill both its
third and fourth orders in $BZ$. This argument requires a common
local rule across rows. An independently varying prefactor could
destroy the cancellation. Every coefficient of $G$ has this common
rule by Lemma~\ref{lem:jets} and its construction. Thus $H_j-BG$
has difference order at least five, and division by $\lambda^2$
only shifts its series index.

For completeness we compute $T_4$ at constant field. Divide the
upper and lower leading polar entries at distance $j$ by the bond
product and call them $a_{i,j},b_{i,j}$. Put $a_{i,0}=1$.
Orthogonality and polar symmetry give
\[
 a_{i,j}+b_{i,j}=-\sum_{t=1}^{j-1}b_{i,t}a_{i+t,j-t},
 \quad h_{i+j}b_{i,j}=h_i a_{i,j}-(h_i+h_{i+1})a_{i+1,j-1}.
\]
Take the leading trial $x_i=0,x_{i+1}=1$ and propagate by
$x_{\ell+2}=x_{\ell+1}/\beta_\ell-x_\ell$.
Then $G_{j,i}^{[0]}=b_{i,j} x_{i+j}+a_{i+1,j-1}$.
Differentiating these scalar identities at constant field with
respect to $(\beta_i,\beta_{i+1},\beta_{i+2})$ at fixed first
two fields gives the rows
\[
 D G_i^{[0]}=(-1/2,1/2,0),\qquad
 D G_{4,i}^{[0]}=(-3/2,1/2,1).
\]
Thus $T_4=(3,2)$ there. Write $\mathsf E$ for the forward shift.
The constant-field calculation \eqref{eq:per-signal} below, which
uses only the polar series and \eqref{eq:rec}, gives the coefficients
of $\lambda^2$ in $\mathcal G_3,\mathcal G_4$ as $-P_3 U,-P_4 U$, respectively.
The terms differentiating $L_4$ multiply $G^{[0]}=0$. Starting
at index $i-1$, the polynomial identity
\[
 (3+2\mathsf E)P_3-P_4=(\mathsf E-1)^5/16
\]
proves \eqref{eq:fifth}. The coefficient calculation applies to
arbitrary $U$, before any periodicity assumption is used.
\end{proof}

\subsection{From formal cancellations to local inequalities}
\label{sec:localineq}

Extend $h,U$ by their end values and set undefined measured rows
to zero. Put $b^\partial=\one_{\{0\}}+\one_{\{L-1\}}$ on the edge
line. In this part $P$ in a convolution denotes a nonnegative
exponentially decreasing kernel, allowed to change from line to line.
Use
\begin{align}
 \phi_i&=\max_{\substack{1\le k\le4\\ f=h,U}}
                            |\Delta^k f_i|^{1/k},\qquad
 W_i=\phi_i^5+|\Delta^5 h_i|+|\Delta^5 U_i|+b^\partial_i ,
 \nonumber\\
 g_i&=|G_i|+|F_i|,\qquad
 v_i=\big(|k_i^{(3)}|^2+|k_i^{(4)}|^2\big)^{1/2}.
 \label{eq:localscales}
\end{align}
Only valid rows enter $g_i$. Constants are independent of length.
The following bounds are used both for products and for testing.
\begin{lemma}\label{lem:jetestimates}
For small $\lambda>0$,
\begin{align}
 g&\le C\lambda^{-4}P*v,\qquad
 W\le C P*(g+\phi^5+b^\partial),                              \label{eq:Wphi}\\
 |\Delta^2(G-G^{[0]})|+|F-F^{[0]}|
   &\le C\lambda^2 P*W+C P*b^\partial .                      \label{eq:remainderW}
\end{align}
For a sufficiently large fixed radius $R$, put
\[
 \Phi_i=\max_{|t-i|\le R}\phi_t,\qquad
 \eta_i=\max_{|t-i|\le R,\ 1\le k\le4}|\Delta^kh_t|^{1/k}.
\]
In the interior we have the sharper estimate
\begin{equation}\label{eq:mixed}
 \left|F_i^{[0]}-\tfrac1{16}\Delta^5U_{i-1}\right|
 \le C\left(\sum_{|t-i|\le R}|\Delta^5 h_t|+\eta_i\Phi_i^4\right).
\end{equation}
For each fixed $D>1$ and sufficiently small $\lambda$ depending on $D$,
\begin{equation}\label{eq:highW}
 \sum_{j=5}^{L-i} D^j|k_i^{(j)}|
 \le C_D\big[P*(v+\lambda^5 W+b^\partial)\big]_i .
\end{equation}
\end{lemma}

\begin{proof}
We detail how a cancellation for smooth profiles applies to arbitrary
arrays. A coefficient depending on a window of radius $N$ with
derivative bounds $C^{N+1}$ and interior difference order at least
five is bounded, away from the ends, by
\begin{equation}\label{eq:jetTaylor}
 C_1^{N+1}\sum_{|t-i|\le N+5}W_t .
\end{equation}
In fact, write the entries as the central value plus increments
and Taylor expand the coefficient through degree four in the
increments. The remainder has a bound by a polynomial in $N+1$
times $C^{N+1}$ times the maximum first difference to power five.
In the polynomial use the discrete Taylor formula
\[
 f_{i+t}=\sum_{k=0}^4\binom{t}{k}\Delta^k f_i+
       O\left((1+|t|)^5\max_{\ell}|\Delta^5 f_\ell|\right)
\]
on the enlarged window, also for negative $t$ by backward summation.
The coefficients of all monomials of total weight below five vanish
when $\Delta^k f_i$ has weight $k$. To see this use as test profile
$\sum_{k=0}^4 \binom{t}{k}\epsilon^k z_k$ with independent $z_k$.
It has the required slowly varying expansion since the coefficient
of $\epsilon^k$ is a polynomial of degree at most $k$. Equivalently
one can use smooth profiles polynomial in $\epsilon t$ with their
Taylor coefficients depending smoothly on $\epsilon$. The conclusion
follows by polynomial identity. All remaining monomials are bounded
by \eqref{eq:jetTaylor}, absorbing polynomial factors in $C_1$.
At the ends insert a boundary mass for any coefficient whose
dependence can reach the end. The same argument works if the bounds
are $C^{j+d+1}$ with radius at most $C(j+d+1)$, with the same
dependence on $j+d+1$ in the conclusion.

For \eqref{eq:mixed} subtract the value of $F_i^{[0]}$ with the
field frozen at $h_i$ and the bond ratios unchanged. By
\eqref{eq:fifth} the difference, as a function $A(x,z)$ of the
field and squared-ratio increments, satisfies $A(0,z)=0$. Write
\[
 A(x,z)=\sum_a x_a\int_0^1\partial_{x_a}A(sx,z)\,ds .
\]
Expand the integral factors through ordinary degree three.
The remainder, including the outer increment, is at most
$C\eta_i\Phi_i^4$. In the polynomial, replacing field increments
by their discrete Taylor polynomials costs at most
$C\sum_{|t-i|\le R}|\Delta^5 h_t|$. Every replacement of a
squared-ratio increment still carries a field factor of size
$O(\eta_i)$. Its error costs at most $C\eta_i\Phi_i^4$, since
$|\Delta^5 U_t|\le|\Delta^4 U_t|+|\Delta^4 U_{t+1}|$.
The remaining polynomial has no terms of weight below five by
the preceding test, and every monomial contains a field difference.
Bound one unit of its weight by $\eta_i$ and four more by $\Phi_i$,
using the uniform bounds for any excess. This proves \eqref{eq:mixed}.

Taking two forward differences raises the order of $G$ from three
to at least five by translation covariance. To sum the coefficient
bounds, fix $0<\rho<1$ and take $\lambda$ small enough that
$C\lambda^2\rho^{-C_0}<1/2$. Then
\[
 \sum_{d\ge0} C^{j+d+1}\lambda^{2d}
      \one_{\{|t|\le C_0(j+d+1)\}}\le C_1^{j+1}\rho^{|t|}.
\]
The sum starting at $d=1$ gains $\lambda^2$ after increasing $C_1$.
This proves \eqref{eq:remainderW} from \eqref{eq:jetTaylor}, with
boundary errors charged to $P*b^\partial$. The same summation
on $L_j$ gives $|L_j G|\le C_1^{j+1}P*|G|$. Since
$|G|\le C\lambda^{-1}|k^{(3)}|$ and
$|\mathcal G_4|\le C\lambda^{-2}|k^{(4)}|$, \eqref{eq:correct} gives
the first inequality of \eqref{eq:Wphi}.

To recover the fifth field difference, write
\[
 G_i^{[0]}=-\omega_i\Delta\tau_i,\qquad
 \tau_i=\Delta^2h_i/h_{i+1},\qquad
 \omega_i=\frac{\beta_i\beta_{i+1}}{1+h_{i+3}/h_i}.
\]
Here $\beta_i=1/(2+\tau_i)$. Applying the discrete product rule gives
\[
 -\Delta^2G_i^{[0]}=\omega_{i+2}\Delta^3\tau_i+
  2(\Delta\omega)_{i+1}\Delta^2\tau_i+
  (\Delta^2\omega)_i\Delta\tau_i.
\]
In the first term all three differences falling on $\Delta^2h_i$
give $(\omega_{i+2}/h_{i+4})\Delta^5h_i$, with a uniformly positive
coefficient. All other products have total weight at least five
and individual weights at most four, by
$\Delta(1/f)_i=-\Delta f_i/(f_if_{i+1})$ and the formula for
$\omega$ in terms of the fields. Their sum is bounded by $C\eta_i^5$.
Thus \eqref{eq:remainderW} bounds $|\Delta^5 h|$ by
$C P*(g+\phi^5+b^\partial+\lambda^2 W)$. Now \eqref{eq:mixed}
bounds $|\Delta^5 U|$ by the same expression, including fixed
shifts. The shifted fifth difference in \eqref{eq:fifth} covers
every interior fifth difference. Any missing boundary terms are
bounded by the boundary masses with a fixed enlargement of the window.
Absorb $C\lambda^2 P*W$ by the geometric series in the exponentially
weighted kernel norm as in Section~\ref{sec:freeze}. This proves
\eqref{eq:Wphi}.

Finally, for $j=5,6$ use
$\mathcal G_j=(L_j+T_j-L_j^{[0]})G+\lambda^2 \mathcal F_j$.
The Taylor estimate applies to these two $\mathcal F_j$ with bounded
boundary errors. For $j\ge7$ use $\mathcal G_j=L_jG+H_j$ and the
estimate for $H_j$, giving $C^j P*(|G|+W+b^\partial)$.
Multiplying by $q_0\Pi_{i,j}\lambda^{j-2}$ gives a factor at
least as small as $\lambda^5$ on the $W$ term in all cases.
For terms involving $G$ use $|G|\le C|k^{(3)}|/\lambda$ directly.
The geometric series gives \eqref{eq:highW}.
\end{proof}

\subsection{From five differences to a scale estimate}

We now use \eqref{eq:Wphi} and \eqref{eq:remainderW} to
control the lower differences without assuming any regularity.
The sequences $W,g$ are uniformly bounded by the parameter box
and the convergent fixed-offset expansions. The leading coefficients
are evaluated on the constant extensions whenever necessary.

\begin{lemma}[Scale estimate]\label{lem:scale}
For sufficiently small $\lambda$, every vector $y$ on the edges
extended by zero and every interval $I$ of edges satisfy
\begin{equation}\label{eq:scale}
 \|W y\|_2\le C\big(\|g y\|_2+\|\nabla y\|_2\big),\qquad
 \sum_{i\in I} W_i\le C\big(1+\sqrt{|I|}\,\|g\|_{2,I}\big).
\end{equation}
The same conclusions hold with $P*W$ in place of $W$.
\end{lemma}

\begin{proof}
We first prove the following assertion with absolute constants
$A,c>0$. At a site $i$ with $t=\phi_i>0$, if both boundary edges
are farther than $A/t$ from $i$, then
\begin{equation}\label{eq:scale-mass}
 \sum_{|j-i|\le A/t}g_j\ge c t^4 .
\end{equation}
\paragraph{A finite-interval difference bound.}
Let $J$ consist of $n\ge 4^4$ consecutive indices. For real
sequences $z_0,\ldots,z_5$ on $J$ suppose that
$z_{k+1,i}=a_{k,i}\Delta z_{k,i}$ for $0\le k<5$ whenever
$i,i+1\in J$, where $0<c_*\le a_{k,i}\le C_*$. For $1\le k\le4$,
\[
 \|z_k\|_{\infty,J}\le C\left(
 n^{-k}\|z_0\|_{\infty,J}+n^{4-k}\|z_5\|_{1,J}\right).
\]
Here $C$ depends only on $c_*,C_*$. Indeed, put
$M=\|z_k\|_{\infty,J}-\operatorname{osc}_J z_k$, where oscillation
is the maximum minus the minimum. If $M>0$, $z_k$ has one sign and
modulus at least $M$ on $J$. On any $4d$ consecutive such indices,
after changing sign if necessary, $z_{k-1}$ increases by at least
$M/C_*$ per step. On either the first or the last $d$ indices it
has one sign and modulus at least $dM/C_*$, according to its sign
at the $2d$th index. Repeating with integer quarters gives
$\|z_0\|_{\infty,J}\ge c' n^k M$. Thus in all cases
\[
 \|z_k\|_{\infty,J}\le C n^{-k}\|z_0\|_{\infty,J}
                     +\operatorname{osc}_J z_k .
\]
The oscillation is at most $c_*^{-1}\|z_{k+1}\|_{1,J}$.
Starting at $k=4$ and descending proves the bound.

\paragraph{Localization.}
Suppose \eqref{eq:scale-mass} fails at $i$, and denote its original
scale by $t_0=\phi_i$. Put $R_0=A/t_0$ and maximize
$(R_0-|j-i|)\phi_j$ on the window, at $\ell$ say. With $t=\phi_\ell$
we have $t\ge t_0$ and $R_0-|\ell-i|\ge A/t$. Translate $\ell$ to
zero. The physical ends are at distance greater than $A/t$, and
\[
 \sup_{|j|\le A/(2t)}\phi_j\le2t,\qquad
 \sum_{|j|\le A/(2t)} g_j<c t^4.
\]
Let $T_*$ be an absolute upper bound on $\phi$. We use two lengths
$m=\lceil B/t\rceil$, $N=\lceil K/t\rceil$ with $B\ge 4^4(1+T_*)$,
$K\ge10B$ and $A\ge 100K$. Constants denoted by $C$ below are
independent of these choices.

On $[-6N,6N]$ we claim that
\begin{equation}\label{eq:scale-local}
 \sum_{|j|\le6N}\left(|(\Delta^2G^{[0]})_j|+|F_{j}^{[0]}|\right)
 \le C\left(c t^4+\lambda^2 N t^5+N e^{-\alpha A/t}\right)
 \le N^{-4}
\end{equation}
for an absolute $\alpha>0$.
Indeed, \eqref{eq:remainderW} bounds the summands by a convolution
of $g+\lambda^2 W+b^\partial$, since $|\Delta^2 G|$ is bounded by
a fixed sum of shifts of $g$. Insert \eqref{eq:Wphi} to replace $W$.
Inside $[-A/(2t),A/(2t)]$ the total $g$ mass is at most $ct^4$
and $\phi^5\le(2t)^5$. Outside, all inputs are uniformly bounded
and the kernels have exponentially small tails. This proves the first
inequality. For fixed $B,K$, increase $A$ so that
$CN^5e^{-\alpha A/t}\le1/3$ uniformly for $0<t\le T_*$, then
decrease $c$ and the threshold on $\lambda$ so that
$C c(2K)^4$ and $C\lambda^2(2K)^5$ are each at most $1/3$.

\paragraph{Two lengths.}
On $[-6N,6N]$ apply the finite-interval bound to
\[
 (z_0,\ldots,z_5)=
 (h,\Delta h,\tau,-G^{[0]},-\Delta G^{[0]},-\Delta^2G^{[0]}).
\]
The five weights are $1,1/h_{i+1},\omega_i,1,1$, uniformly positive
and bounded. By \eqref{eq:scale-local}, $\|z_k\|_\infty\le CN^{-k}$
for $1\le k\le4$. Thus $\Delta(1/\omega)=O(N^{-1})$ on a slightly
smaller interval by its smooth finite-window formula in $h$.
Using $\Delta\tau=-G^{[0]}/\omega$ gives
$\Delta\tau=O(N^{-3})$ and $\Delta^2\tau=O(N^{-4})$.
Since $\Delta^2 h_i=h_{i+1}\tau_i$, the product rule yields
\[
 \sup_{|i|\le3N}|\Delta^k h_i|\le C N^{-k}\quad(1\le k\le4),
 \qquad \sum_{|i|\le2N}|\Delta^5 h_i|\le C N^{-4}.
\]
For the last inequality use the positive leading coefficient in
$-\Delta^2G^{[0]}$ from Lemma~\ref{lem:jetestimates}. All other
terms are $O(N^{-5})$ there. We take $B$ large enough throughout
to accommodate the fixed window radii.

On $[0,m]$ apply \eqref{eq:mixed} at the shifted rows $i+1$.
Here $\eta_{i+1}\le C/N$, $\Phi_{i+1}\le2t$. Hence
\[
 \sum_{i=0}^m|\Delta^5U_i|
 \le C\left(N^{-4}+m t^4/N\right)
 \le Ct^4(K^{-4}+B/K).
\]
Use the finite-interval bound on $[0,m]$ a second time, now with
$z_k=\Delta^k U$ and unit weights. At the origin, for $1\le k\le4$,
\[
 \frac{|\Delta^k U_0|}{t^k}
  \le C\big[B^{-k}+B^{4-k}(K^{-4}+B/K)\big],\qquad
 \frac{|\Delta^k h_0|}{t^k}\le CK^{-k}.
\]
Choose $B$ large, then $K$ sufficiently large compared with $B^5$,
and finally $A,c$ and the threshold on $\lambda$ as above.
All eight ratios are strictly less than one. This contradicts
$\phi_0=t$ and proves \eqref{eq:scale-mass}.

\paragraph{Weighted estimates.}
Let $\mathcal M$ be the centered discrete maximal operator over
intervals of integer radius. It is bounded on $\ell^2(\mathbb Z)$.
For completeness, the weak $(1,1)$ estimate follows on a finite
set of centers by selecting disjoint witnessing intervals in order
of decreasing length. Their threefold enlargements cover the centers,
so the level set at height $s$ has size at most $C\|f\|_1/s$.
Apply this to $|f|\mathbf1_{\{|f|>s/2\}}$ at height $s/2$ and
integrate against $2s\,ds$ to obtain the squared norm bound.

Increase $A$ if needed so $A/t\ge1$ whenever $t=\phi_i>0$.
If \eqref{eq:scale-mass} applies, the average of $g$ on its window
is at least $c' t^5$. For $j$ in this window,
$|y_j-y_i|\le C_A t^{-1}\mathcal M(|\nabla y|)_i$. Comparing
$|y_i|$ with the $g$-weighted mean of $|y_j|$ gives
\[
 \phi_i^5 |y_i|\le
 C\left(\mathcal M(g|y|)_i+\mathcal M(|\nabla y|)_i\right).
\]
The same inequality holds if an endpoint is within $A/t$, by summing
differences to the first exterior zero. The $\ell^2$ bound for
$\mathcal M$ proves the desired estimate for $\phi^5$. Apply
\eqref{eq:convolution} to \eqref{eq:Wphi}
and use the endpoint jumps to obtain the bound for $W$.

Finally let $d_i$ be the distance from $i\in I$ to the complement
of $I$. If $d_i>1+A/\phi_i$, the window lies inside $I$ and misses
the physical endpoints, so \eqref{eq:scale-mass} applies there.
Otherwise $\phi_i^5\le C d_i^{-5}$, using the uniform bound when
$d_i=1$. Including the trivial case $\phi_i=0$, we obtain
\[
 \phi_i^5\le C\left(d_i^{-5}+\mathcal M(g\mathbf1_I)_i\right).
\]
Sum over $I$ and use Cauchy--Schwarz and the maximal inequality.
Equation \eqref{eq:Wphi} gives the same interval
bound for $W$, since bounded terms outside $I$ contribute at most
a constant across each end under exponential convolution.
One more convolution preserves both conclusions by the same
arguments.
\end{proof}

\subsection{The entire residual beyond the fourth offset}

For this subsection let $D>1$ be a fixed constant. Define
\[
 B_i(D)=\sum_{j=3}^{L-i}D^j|k_i^{(j)}|.
\]
The letter $B$ here denotes the weighted sum, distinct from the
coefficients of \eqref{eq:rec}. Every term uses data at setting zero.
\begin{proposition}[Control by two measured coefficients]\label{prop:allbands}
For sufficiently small $\lambda>0$ depending on $D$, all edge
vectors $y$ extended by zero and all edge intervals $I$ satisfy
\begin{equation}\label{eq:allbands}
 \begin{split}
 \|B(D)y\|_2&\le C_D\big(\|vy\|_2+\|\nabla y\|_2\big),\\
 \sum_{i\in I} B_i(D)&\le C_D\left(1+\sum_{i\in I}v_i\right)
                      \le C_D\big(1+\sqrt{|I|}\,\|v\|_{2,I}\big).
 \end{split}
\end{equation}
\end{proposition}
\begin{proof}
For the first bound, put \eqref{eq:scale} into \eqref{eq:highW}
and use \eqref{eq:convolution} on $P*v$ and the endpoint indicators.
By \eqref{eq:Wphi},
$\lambda^5\|g y\|_2\le C\lambda(\|v y\|_2+\|\nabla y\|_2)$.
This proves the assertion, including the two measured terms.

We prove the stronger interval estimate by a disjoint selection
of the windows in \eqref{eq:scale-mass}. For $\phi_i>0$ take
$R_i=A/\phi_i$, enlarging $A$ so that $R_i\ge1$.
Sites within $R_i+1$ of the complement of $I$ contribute $O(1)$
in total to $\sum_I\phi_i^5$, by summing inverse fifth powers
of the distance to the complement. At each remaining site use the
witnessing window of radius $R_i$. Select a shortest radius,
discard every intersecting window and repeat. For a window at $j$
assigned to the selected window at $i$, including that window
itself, $R_j\ge R_i$ and $|i-j|\le 2R_j$. Hence
\[
 \sum_{j\ {\rm assigned\ to}\ i}\phi_j^5
 \le C\sum_{t\in\mathbb Z}(R_i+|t|)^{-5}
 \le C'R_i^{-4}\le C''\sum_{|k-i|\le R_i}g_k .
\]
Disjointness gives $\sum_I\phi_i^5\le C(1+\sum_I g_i)$.
An exponential convolution of a uniformly bounded array admits
at most a bounded contribution across either end in the interval
sum. Thus \eqref{eq:Wphi} gives
$\lambda^4\sum_I(g_i+W_i)\le C(1+\sum_I v_i)$, and
\eqref{eq:highW} gives the desired result. The last inequality
is Cauchy--Schwarz.
\end{proof}

\section{Prediction at arbitrary distances}\label{sec:unlimited}

It remains to pass from the preceding local inequalities to two
statistical bounds. For the upper bound, we control the products in
\eqref{eq:statprod} by a scalar quantity obtained from an
intertwining relation between two skew tridiagonal matrices.
For the lower bound, we use the weighted estimate in
\eqref{eq:allbands} to control the complete stationary states.
No coefficient of offset greater than four is needed by the estimator.

\subsection{A transfer bound at arbitrary distances}

The orthogonality of $Q$ gives a second way to control products of
$-C_i$. We use it for a bound involving all offsets. Throughout this
subsection $Q=Q_0$ and $T=T_0$. Extend \eqref{eq:statbands} to every
existing offset $j\ge3$ by the same substitution.

\begin{lemma}[Transfer from all offsets]\label{lem:alltransfer}
There is a fixed $D_0>1$ with the following property. For each fixed
$D\ge D_0$ and all sufficiently small $\lambda>0$, put
\begin{equation}\label{eq:allweight}
 K_i(D)=\sum_{j=3}^{L-i} D^j
    \lambda^{\mathbf 1_{\{j\ {\rm odd}\}}}|k_i^{(j)}|,
 \qquad 0\le i<L .
\end{equation}
An empty sum is zero. For all $0\le a\le b<L$ and all profiles in the
physical box,
\begin{equation}\label{eq:alltransfer}
 \left|\sum_{i=a}^{b-1}\log(-C_i)\right|
 \le C_D\left(\lambda^2+\sum_{i=a}^b K_i(D)\right).
\end{equation}
\end{lemma}

\begin{proof}
Uniformly in $j$, the propagation of two initial values in
\eqref{eq:rec} through $j+1$ steps has norm at most $C^{j+1}$. The
bounds on the polar entries and \eqref{eq:rows} therefore give
$|k_i^{(j)}|\le C^j\lambda^{j-2}$. In particular
$\sup_i K_i(D)\le C_D\lambda^2$. All constants in the proof are
independent of the chain length.

\paragraph{A commutator.}
Choose a trial solution of \eqref{eq:rec} on the entire chain, with
fields $x_i$, normalized bonds $p'_i=A_i x_i+B_i x_{i+1}$ and
associated lower bidiagonal matrix $X$. Put
\[
 s_i=h_i x_{i+1}-h_{i+1}x_i,\qquad
 R=X^{\mathsf T}Q-Q^{\mathsf T}X,\qquad P=Q^{\mathsf T}T .
\]
The recurrence is invertible since $-C_i$ is bounded away from zero,
so we may impose $s_a=1$ by taking $x_a=0$, $x_{a+1}=1/h_a$ and
propagating in both directions. The true and trial recurrences give
$s_{i+1}=-C_i s_i$. The first two offsets of $R$ vanish. For $j\ge3$,
\begin{equation}\label{eq:allR}
 R_{i,i+j}=-\frac{\lambda^2}{q_0 h_i}k_i^{(j)}s_i .
\end{equation}
Indeed the residual is linear in the two initial fields and annihilates
the true pair.

Define $U=T^{\mathsf T}X-X^{\mathsf T}T$ and
$V=TX^{\mathsf T}-XT^{\mathsf T}$. Both are skew tridiagonal, and
$J=-U/\lambda$ has upper entries $a_i=A_i s_i$. Direct multiplication
using $T=QP$ and $P=P^{\mathsf T}$ gives
\[
 E=VQ-QU=Q(PR+RP).
\]
Let $\Pi_{ii}=(-1)^i$ with other entries zero, $\bar Q=\Pi Q\Pi$,
$\bar E=\Pi E\Pi$, $W=\bar Q^{\mathsf T}Q$ and
$Z=(W-W^{\mathsf T})/2$. Since $\Pi U\Pi=-U$ and $\Pi V\Pi=-V$,
\[
 V\bar Q-\bar Q U=-\bar E,\qquad
 [W,U]=\bar E^{\mathsf T}Q-\bar Q^{\mathsf T}E .
\]
Here $[A,B]=AB-BA$. We have $\Pi W\Pi=W^{\mathsf T}$, so $Z$ has
only odd offsets and $[Z,J]$ only even offsets. The polar expansion
gives
\begin{equation}\label{eq:allZ}
 Z_{i,i+1}=2\lambda u_i+O(\lambda^3),\qquad
 |Z_{ij}|\le C(C\lambda)^{|i-j|}\quad(i\ne j).
\end{equation}
The commutator identity and its transpose imply
\begin{equation}\label{eq:allcomm}
 \lambda^{-1}|[Z,J]_{ij}|
 \le C\sum_{l,m}(C\lambda)^{|i-l|+|j-m|}
                         \lambda^{-2}|R_{lm}|.
\end{equation}
In this estimate $Q,\bar Q,P$ and their products of bounded length
have the same geometric entry bound after increasing $C$. This
follows by summing the geometric kernels, absorbing polynomial
factors in the distance into the exponential constant.

\paragraph{An interval with bounded slopes.}
Suppose first that $1/3\le s_i\le3$ on $I=[a,b]$. On this interval
the $a_i$ lie in a fixed compact subinterval of $(0,\infty)$ by
\eqref{eq:leading}. Outside it,
$s_l\le3\exp(C\lambda^2\operatorname{dist}(l,I))$ by the same estimate.
For each fixed $B>1$, $D\ge B$, put $I^+=[a,b+1]$. We claim
\begin{equation}\label{eq:allweighted}
 \sum_{i\in I,\ j\in I^+} B^{|j-i|}\frac{|[Z,J]_{ij}|}{\lambda}
 \le C_{B,D}\left(\lambda^2+\sum_{l\in I}K_l(D)\right).
\end{equation}
In \eqref{eq:allcomm} let $n=|i-l|+|j-m|$ and $d=|l-m|$.
Then $B^{|j-i|}\le B^{n+d}$. Since $i-j$ is even for a nonzero
entry on the left, $n$ is odd when $d$ is odd. Thus
$(CB\lambda)^n\le C_B\lambda^{\mathbf 1_{\{d\ {\rm odd}\}}}2^{-n}$
for small $\lambda$. Summing over $i,j$ costs at most
$C 2^{-\operatorname{dist}(\min(l,m),I^+)/2}$ after retaining half
the exponent for decay. By skew symmetry and \eqref{eq:allR}, the
bound is at most
\[
 C_B\sum_{l=0}^{L-1}
 2^{-\operatorname{dist}(l,I^+)/2}s_l K_l(D).
\]
The terms off $I$ are $O_{B,D}(\lambda^2)$ by the growth bound on
$s_l$ and the uniform bound on $K_l(D)$. This proves
\eqref{eq:allweighted}.

\paragraph{A positive real recurrence.}
Set $a_{-1}=a_L=0$ for missing edges. Take $t_a=1$, set $t_i=0$
off $I^+$, and propagate
\[
 a_i t_{i+1}=t_i+a_{i-1}t_{i-1},\qquad a\le i\le b .
\]
Thus $Jt=t$ on $I$ and $t$ is positive on $I^+$. With $\gamma_a=0$
and $\gamma_i=a_{i-1}t_{i-1}/t_i$ for $a<i\le b+1$,
\[
 \gamma_{i+1}=\frac{a_i^2}{1+\gamma_i},\qquad
 \frac{t_{i+1}}{t_i}=\frac{1+\gamma_i}{a_i}.
\]
If $0<c_*\le a_i\le M$ on $I$, then $0\le\gamma_i\le M^2$
and the successive ratios and their reciprocals are bounded by a
fixed $B>1$. Take $D_0=B$. Only ratios enter the estimates.

Set $f_i=(Zt)_i/(\lambda t_i)$ for $i\in I$. Equation
\eqref{eq:allZ} and the ratio bound show that offsets of magnitude
at least three cost $O(\lambda^2)$ in total at each row.
Using $a_i=A_i s_i$ and $A_i=u_i+O(\lambda^2)$ on the nearest
entries gives
\begin{equation}\label{eq:allscalar}
 f_i=\frac{2(1+\gamma_i)}{s_i}
       -\frac{2\gamma_i}{s_{i-1}}+O(\lambda^2)
     =\frac{2}{s_i}+O(\lambda^2).
\end{equation}
The backward term is omitted at $i=a$. The last equality uses
$s_i/s_{i-1}=-C_{i-1}=1+O(\lambda^2)$ at $i>a$.

Put $d=Jt-t$ and let $b_a^*=a_{a-1}(Zt)_{a-1}$ if $a>0$,
zero otherwise. For $a\le i<b$ put $\delta_i=f_i-f_{i+1}$.
Expanding $[Z,J]t=Zt+Zd-JZt$ on row $i$ gives
\begin{equation}\label{eq:alldifference}
 \delta_i=-\frac{\gamma_i}{1+\gamma_i}\delta_{i-1}
 +\frac{([Z,J]t)_i-(Zd)_i-\one_{\{i=a\}}b_a^*}
            {\lambda(1+\gamma_i)t_i},
\end{equation}
where the first term is omitted at $i=a$. The correction is needed
since $t_{a-1}=0$ need not imply $(Zt)_{a-1}=0$.

The commutator contribution has absolute sum at most
$C_D(\lambda^2+\sum_{i\in I}K_i(D))$ by \eqref{eq:allweighted}.
The defect $d$ is supported on at most three sites.
If $a>0$, then $d_{a-1}=a_{a-1}t_a$. On row $a$ its nearest term
in $(Zd)_a$ cancels $a_{a-1} Z_{a-1,a}t_a$ in $b_a^*$ by skew
symmetry. Every remaining nonzero term of $b_a^*$ has distance
at least three. For $i>a$, the distance to $a-1$ is at least two.
The right entries $d_{b+1},d_{b+2}$, when present, are bounded by
$C t_{b+1}$ and at distance at least two from the rows $i<b$.
Here adjacent exterior $a_i$ are bounded by \eqref{eq:leading}.
Since $Z$ has only odd offsets, all these nonzero boundary terms
have distance at least three. By \eqref{eq:allZ} their total after
division is bounded by $C\lambda^{-1}\sum_{k\ge3}(CB\lambda)^k
=O(\lambda^2)$.

The multiplier in \eqref{eq:alldifference} has modulus at most
$M^2/(1+M^2)<1$. Summing the resulting geometric series gives
\[
 |f_b-f_a|\le\sum_{i=a}^{b-1}|\delta_i|
 \le C_D\left(\lambda^2+\sum_{i=a}^{b}K_i(D)\right).
\]
We use \eqref{eq:allscalar} only at the two endpoints, so its errors
do not accumulate. As $s_a=1$ and $1/3\le s_b\le3$, the bound
on $|1/s_b-1|$ controls $|\log s_b|$, proving
\eqref{eq:alltransfer} on intervals with the stated slope bounds.

\paragraph{Removing the slope restriction.}
If $\sum_{i=a}^b K_i(D)\le\epsilon_D$ for a sufficiently small fixed
$\epsilon_D>0$, a first exit of $s_i$ from $[1/2,2]$ is impossible.
Indeed that step stays in $[1/3,3]$ by \eqref{eq:leading}, whereas
the bound just proved through the exit step gives
$|\log s_i|<\log 2$ for small $\lambda$. In general partition the
interval successively into disjoint maximal subintervals of mass
at most $\epsilon_D$. Each except possibly the last has mass at least
$\epsilon_D/2$ since $\sup K_i(D)\le C_D\lambda^2$.
Normalize the slopes afresh at each left endpoint, add the bounds,
and charge $O(\lambda^2)$ for each omitted step between intervals by
\eqref{eq:leading}. This gives \eqref{eq:alltransfer}.
\end{proof}

\subsection{Uniform upper bound in the data neighborhood}
\label{sec:upperall}

Apply Proposition~\ref{prop:adaptive} with $J=4$. For each
interval $I=[a,b]$ in its hypothesis, $I'=[a+1,b]$ satisfies
$\sqrt{|I'|}\|v\|_{2,I'}\le2$ when nonempty. Apply
Proposition~\ref{prop:allbands} to $I'$ with $D=D_0$ from
Lemma~\ref{lem:alltransfer}. The single omitted term $B_a(D_0)$ is
uniformly bounded by the geometric band estimates. Thus
$\sum_{i\in I}K_i(D_0)\le C$ since $K_i(D_0)\le B_i(D_0)$.
Lemma~\ref{lem:alltransfer} gives the product condition on every
subinterval. This proves the pointwise upper bound for every model,
without any condition on lengths or on the variation of the bonds.

For a second model in \eqref{eq:ball}, use primes for its coefficients.
The uniform smooth extensions in \eqref{eq:statlocal}, the rescaling
of the inputs by at most $\lambda^{-2}$ and the convolution bound give
\begin{equation}\label{eq:fourdata}
 \|v'-v\|_2+\|C'-C\|_2\le Cc_0/\sqrt{S_v}.
\end{equation}
Only defined recurrence indices enter the second norm.
The comparison following \eqref{eq:l4} gives $S(v')\asymp S_v$ since
$\|v'-v\|_4\le\|v'-v\|_2$ and $S_v\ge c$. Thus a single estimator
works throughout the ball.

\subsection{A perturbation following the exact recurrence}

For the lower bound, work at the interior reference in
Theorem~\ref{thm:four}. In both constructions keep $q'_s=q_s$ for
each $s$, allowing $q_0\ne q_1$. Take $r\ge2$ first.
For small $\lambda$, $v_i<1$, so the only possible singleton
in the greedy partition is at the root.
Choose nonnegative block tents as in Lemma~\ref{lem:blocks}, omitting
a root singleton. Denote their weighted sum by $y$, with $y_a=0$ at
each block start $a$. On a block $[a,b]$ reset $g_a=1$ and put
$g_{i+1}=-C_i g_i$ for $a\le i<b$. These weights and their reciprocals
are uniformly bounded by Section~\ref{sec:upperall} since the
minimality condition in \eqref{eq:cut} holds on the block. Set $s_i=g_i y_i$
and normalize $y$ so that $\sum_{i<r}s_i/(h_i h_{i+1})=1$.
The positive bounded weights change the normalization by at most a
constant factor, as in \eqref{eq:low-slope}. Extend both sequences
by zero. We have
\begin{equation}\label{eq:foury}
 \|\nabla y\|_2+\|v y\|_2\le C/\sqrt{S_v}.
\end{equation}
Apply Section~\ref{sec:common} with $d_i=s_i$. Within each block
$\mathfrak d_i=g_{i+1}(y_{i+1}-y_i)$. At a reset the next $y$ is
zero, so $|\mathfrak d_i|\le C|y_{i+1}-y_i|$ there as well,
including at the end of the prefix when the next edge exists.
This uses only $\nabla y$. For the other term of $\mathcal A$,
\[
 \|b^{\rm all}d\|_2\le C\|B(D_0)y\|_2
 \le C\big(\|vy\|_2+\|\nabla y\|_2\big)
\]
by Proposition~\ref{prop:allbands}. Thus \eqref{eq:foury} and
\eqref{eq:common} bound both residuals by
$C\delta\lambda^2/\sqrt{S_v}$. For $r=1$ use \eqref{eq:low-first}
with $S_v\asymp1$.

Choose $\delta=C_T\gamma$ to make the separation in
Lemma~\ref{lem:testing} strictly greater than $2\gamma$.
For sufficiently small $\gamma$ depending on the margin, $T$
and $c_0$, both alternatives are admissible and the second model
lies in \eqref{eq:ball} by \eqref{eq:low-polar}. By
\eqref{eq:low-testing}, success on this pair requires expected cost
at least $c S_v\log(1/\alpha)/(\lambda^4\gamma^2)$ at the reference
itself. This proves \eqref{eq:confidence} since the single request
is included in the simultaneous task, and completes the proof of
Theorem~\ref{thm:four}.

\subsection{Shorter words for the worst-case guarantee}

A second-order calculation saves one site in the measurement support
over a restricted distance range. This estimate also applies in
the periodic examples below. It does not enter the proof of
Theorem~\ref{thm:four}.

\begin{lemma}\label{lem:transfer}
For arbitrary profiles in the box, on any interval $I$ of defined
recurrence indices,
\begin{equation}\label{eq:transfer}
 \left|\sum_{i\in I}\log(-C_i)\right|
 \le C\left(\lambda^2+\lambda\sum_{i\in I}|k_i^{(3)}|
                         +\lambda^4 |I|\right).
\end{equation}
\end{lemma}

\begin{proof}
Write $U_i=u_i^2$ and use $X_i,Y_i$ from \eqref{eq:kexp} and the
preceding calculation. For $1\le i\le L-3$, the second-order
coefficient of $\log(-C_i)$ is
\begin{equation}\label{eq:transfer2}
 \begin{split}
 H_i={}&(U_{i-1}+U_i-U_{i+1}-U_{i+2})/2\\
   &-\frac{X_{i-1}-1-\beta_{i-1}}{\beta_i}U_{i-1}
     -\frac{Y_i}{\beta_i\beta_{i+1}}U_{i+2}.
 \end{split}
\end{equation}
Here the fourth-order terms of the second band can be eliminated
without calculating them individually. We give the calculation.
Divide the rows by $q_0$ and put
$(r_-,a,b,r_+)=(u_{i-1},u_i,u_{i+1},u_{i+2})$ and
$(l,c,d)=(\beta_{i-1},\beta_i,\beta_{i+1})$.
Let $\xi,\eta,\phi$ denote the cubic coefficients in
$Q_{i,i+1},Q_{i+1,i},Q_{i+1,i+2}$, respectively, and $\chi,\psi$
the quartic coefficients in $Q_{i,i+2},Q_{i+2,i}$.
In the normalized pivots $t_0,t_2$ of \eqref{eq:pivots}
the constant term is $-abc$. Their quadratic coefficients are
\[
 \begin{aligned}
 T_0&=-\chi+b[\xi+a(a^2+b^2)/2]+a\phi,\\
 T_2&=\psi-ab^3c-ab r_+^2Y_i(1+1/d).
 \end{aligned}
\]
In column pairs $(i,i+1)$ and $(i,i+2)$, the degree-three and
degree-four coefficients of $Q^{\mathsf T}Q$ give
\[
 \begin{aligned}
 0={}&\eta+\xi+a(b^2-r_-^2)/2+a(1+l)r_-^2+acb^2,\\
 0={}&\chi+\psi-ab(1+c)(r_-^2+a^2)/2
          +abc(b^2+r_+^2)/2\\
    &+b\eta-a\phi+ab r_-^2 X_{i-1}-ab r_+^2Y_i .
 \end{aligned}
\]
Substitution into $(T_0-T_2)/(-abc)$ gives \eqref{eq:transfer2}.

Define $\alpha(c)=(1+\bar c)/(2(1-\bar c))$ with
$\bar c=\min(c,0.85)$. We claim
\begin{equation}\label{eq:telescoping}
 H_i=\alpha(\beta_i)(U_{i+2}-U_{i-1})+(U_i-U_{i+1})/2
                 +O(|\nu_{i-1}|+|\nu_i|).
\end{equation}
For $c\le0.85$ the formula for $Y_i$ implies
\[
 Y_i=-c^2/(1-c)+O(|c-d|),\qquad
 Y_{i-1}=-c^2/(1-c)+O(|l-c|).
\]
For example, multiplying the first difference by $1+w$ gives
$(c-d)[z+c(z/c-1)/((1-c)d)]$. For the left window the corresponding
numerator is $(l-c)[1-z_{\rm left}/(l(1-c))]$, where
$z_{\rm left}=h_i/h_{i-1}$. All denominators are bounded away from
zero. Using $X_{i-1}-1-l=c-Y_{i-1}$ proves the claim in this case.
If $c>0.85$, the bound $cd\le4/9$ follows from the field box.
Then $|c-d|$ is bounded below and the bounded coefficients suffice.

The expansion $\log(-C_i)=\lambda^2 H_i+O(\lambda^4)$ is uniform by
Section~\ref{sec:elimination}. On summing \eqref{eq:telescoping},
the term $(U_i-U_{i+1})/2$ telescopes directly.
For the three-step displacement, shift the summation index and use
the Lipschitz bound on $\alpha$ to obtain a bound by
$C(1+\sum_{i\in I}|\nu_i|)$, including endpoint contributions.
The at most two omitted boundary rows cost $O(\lambda^2)$ by
\eqref{eq:leading}. Finally, \eqref{eq:kexp} implies
$\lambda|\nu_i|\le C(|k_i^{(3)}|+\lambda^3)$.
This proves \eqref{eq:transfer}.
\end{proof}

\begin{corollary}[Worst-case cost over the full box]\label{cor:box}
For every $1\le r\le L$ the
minimax cost of \eqref{eq:loss} over all models
\eqref{eq:model}--\eqref{eq:state} satisfies
\[
 n_r^{\rm box}(\gamma)\asymp\frac{r^3}{\lambda^4\gamma^2}.
\]
Pairs through separation four suffice at all distances by
Theorem~\ref{thm:short}. The direct linear procedure uses six-site
words, or five-site words for $r\le A_0\lambda^{-4}$ at fixed
$A_0>0$. For
$r\le A_0\lambda^{-2}$ four-site words suffice. At confidence
$1-\alpha$ the cost for either the single target or the prefix
is multiplied, up to constants, by $\log(1/\alpha)$. The lower
bound holds at every distance and allows collective measurements.
\end{corollary}

\begin{proof}
For the lower bound take $h_i=p_i=3/2$ and $q_s=1/2$. Then $u$ is
constant and $\nu=0$. Solving $G_0 y=\one$ gives
$y_i=(i+1)(r-i)/2$, so $S(0)=r(r+1)(r+2)/12$.
Theorem~\ref{thm:main} supplies a pair inside the full box.

For the general upper bound apply the pointwise part of
Theorem~\ref{thm:four} and $S_v\le Cr^3$ from \eqref{eq:cubes}.
For $r\le A_0\lambda^{-4}$ apply Proposition~\ref{prop:adaptive} with
$J=3$. On each interval in its hypothesis,
$\sum_{i\in I}|k_i^{(3)}|\le C$ and $\lambda^4 |I|\le A_0$.
Lemma~\ref{lem:transfer} therefore gives the product bound, and
$S_k\le C r^3$ by \eqref{eq:cubes}. In the shorter range, discard
the third equation by setting $R_i=k_i=0$ identically. The proof
of Proposition~\ref{prop:adaptive} then uses a single root block
with no pilot. All terms from \eqref{eq:statagg} are absent and
$S_k=S(0)$. The bound $|\log(-C_i)|\le C\lambda^2$ from
\eqref{eq:leading} gives \eqref{eq:statprod} on the whole prefix.
Only the offsets up to three used by \eqref{eq:rec} remain.
\end{proof}

This comparison concerns a single budget that must cover every
profile. It allows the estimator to spend the worst-case budget even
where the local cost in Theorem~\ref{thm:four} is much smaller.

\section{Constant fields and periodic bonds}\label{sec:periodic}

At a constant field the contrast $\nu$ vanishes for every choice of bonds.
We show that a varying bond profile can still reveal the change of scale
between adjacent sites. The first surviving term in a stationary equation
depends on the period. This gives two additional crossover lengths, even
though the fields at the reference point are identical.

\subsection{Local minimax rates}

Fix $r=L$ and a reference model with $h_i^\circ=h$ and
$p_i^\circ=2h u_i$, where $u$ is the restriction of a positive periodic
sequence on $\mathbb Z$ of fixed least period $P\ge 2$. Assume a fixed
positive margin from the endpoints of the parameter boxes for $h$ and all
the $p_i^\circ$. Let $U_i=u_i^2$. For $P=2$, assume that $|U_0-U_1|$
is bounded below by a positive constant. For $P\ge3$, assume that in
$\mathbb R^P$ the distance from $U$ to the subspace of cyclic sequences
satisfying $U_{i+2}=U_i$ is bounded below by a positive constant.
For a fixed profile the respective bound holds automatically.
Write
\begin{equation}\label{eq:per-scale}
 D=\begin{cases}
 4 & P=2,\\
 3 & P\ge3,
 \end{cases}
 \qquad S_* = L\min\{L^2,\lambda^{-2D}\}.
\end{equation}
The two reference polarizations can be any of the allowed values.
For $c_0>0$, take the class of all models in the physical box with flat
mode polarizations that satisfy
\begin{equation}\label{eq:per-neighborhood}
 \left(\sum_{s=0}^1\|M_s-M_s^\circ\|_F^2\right)^{1/2}
       \le c_0\lambda^2/\sqrt{S_*}.
\end{equation}
Only the center has a prescribed period. The fields and bonds in this
neighborhood can vary independently subject to the displayed constraint.

\begin{theorem}\label{thm:periodic}
Fix $c_0>0$ sufficiently small. For sufficiently small $\lambda>0$ and
$\gamma>0$, the minimax copy complexity of last-site prediction over
\eqref{eq:per-neighborhood} satisfies
\begin{equation}\label{eq:per-rate}
 n_L(\gamma)\asymp \frac{S_*}{\lambda^4\gamma^2}
  =\frac{1}{\gamma^2}\min\left\{
     \frac{L^3}{\lambda^4},\frac{L}{\lambda^{4+2D}}\right\}.
\end{equation}
The direct procedure uses words on at most six consecutive sites for
$P=2$ and five for $P\ge3$. Pairs through distance four work for
every $P$ by Theorem~\ref{thm:short}. The lower bound permits collective
measurements. The constants may depend on $P$, the margins above, $c_0$
and the prediction horizon, uniformly in $L,\lambda,\gamma$.
At confidence $1-\alpha$ the same comparison holds with an extra
factor $\log(1/\alpha)$, also for simultaneous single-site prediction
on the entire chain.
\end{theorem}

For $P\ge3$ the distance dependence becomes linear beyond a length of order
$\lambda^{-3}$, with a factor $\lambda^{-10}$ in the copy count.
For $P=2$ the corresponding orders are $\lambda^{-4}$ and $\lambda^{-12}$.
The radius in \eqref{eq:per-neighborhood} shrinks in the space of static
data. We construct two models in this ball whose prediction probabilities
differ by more than $2\gamma$.

\subsection{Residuals after elimination}

Use the reference model at setting $0$ throughout the coefficient
calculation, suppressing the superscript $\circ$. For any fixed $j\ge3$,
apply \eqref{eq:rec} to eliminate future variables from \eqref{eq:rows},
and write
\begin{equation}\label{eq:per-channel}
 \lambda^{j-2}F_{i,j}
       =R_i^{(j)}x_i+k_i^{(j)}x_{i+1}.
\end{equation}
Thus $k_i^{(3)}=k_i$ in \eqref{eq:k}. Missing rows are set to zero.
In particular $j=4$ uses entries of $M$ at offsets at most five. The
factor in \eqref{eq:per-channel} ensures that the raw residual is divided
by $\lambda^2$ in each of these equations.

Define
\[
 \Pi_{i,j}=\prod_{\ell=i}^{i+j-1}u_\ell,\qquad
 a_j=2^{-j}\binom{2j}{j},\qquad b_j=\frac{a_{j+1}}{j+2}.
\]
The empty product equals one. The formulas below for fixed $j$ in the
interior exclude a bounded number of rows at each end, independently of
$L$ and $\lambda$. All remainder estimates are uniform in the remaining
indices. Let $B$ be strictly lower bidiagonal with $B_{i+1,i}=u_i$.
Since $T/h=I-2\lambda B$, the polar factor has the convergent expansion
\[
 Q=(I-2\lambda B)\sum_{m\ge0} a_m
 \big[\lambda(B+B^{\mathsf T})-2\lambda^2 B^{\mathsf T}B\big]^m .
\]
Consequently
\begin{equation}\label{eq:per-bands}
 \begin{aligned}
 Q_{i,i+j}
  &=\lambda^j\Pi_{i,j}
     \left(a_j-\lambda^2 b_j\sum_{\ell=i-1}^{i+j}U_\ell
                     +O(\lambda^4)\right) &&(j\ge0),\\
 Q_{i+j,i}
  &=-\lambda^j\Pi_{i,j}\left(a_{j-1}/j+O(\lambda^2)\right) &&(j\ge1).
 \end{aligned}
\end{equation}
Indeed, in the series before multiplication by $I-2\lambda B$ the
coefficient two powers above the shortest path, divided by $\Pi_{i,j}$,
has two contributions. A single backward step gives
$a_{j+2}\sum_{\ell=i-1}^{i+j}U_\ell$, and one insertion of the diagonal
factor gives $-2a_{j+1}\sum_{\ell=i}^{i+j}U_\ell$. Left multiplication
adds $-2a_{j+1}U_{i-1}$. Now use $a_{j+2}-2a_{j+1}=-b_j$.
The leading lower entry follows from $a_j-2a_{j-1}=-a_{j-1}/j$.

For trial fields $x_i=h\zeta_i$ and trial normalized bonds $p_i'$, put
\[
 s_i=h^2(\zeta_{i+1}-\zeta_i),\qquad
 t_i=\lambda(p_i'-\zeta_i p_i),\qquad
 e_{i,j}=-\lambda^j F_{i,j}/q_0 .
\]
Here $F_{i,j}$ is evaluated on these trial parameters with the reference
data. Thus $e_{i,j}$ is the $(i,i+j)$ entry of
$(T')^{\mathsf T}Q-Q^{\mathsf T}T'$. Subtracting the constant multiple
$\zeta_i$ of the reference equation gives the exact identities
\begin{equation}\label{eq:per-residual}
 \begin{aligned}
 H_{i,j}&=h(Q_{i,i+j}-2\lambda u_i Q_{i+1,i+j}),\\
 e_{i,j}&=-\frac{H_{i,j}}{h^2}\sum_{\ell=i}^{i+j-1}s_\ell
             - Q_{i+1,i+j} t_i+ Q_{i+j+1,i} t_{i+j}.
 \end{aligned}
\end{equation}
Terms involving a missing bond vanish.

For the moment propagate an arbitrary pair $x_i,x_{i+1}$ by the
exact recurrence \eqref{eq:rec} on the suffix beginning at $i$, and use
the corresponding trial bonds. The reference solution gives
$C_i+D_i=1$ and $A_i+B_i=2u_i$. Hence
\[
 s_{i+1}=-C_i s_i,\qquad t_i=\lambda B_i s_i/h .
\]
The scalar $B_i$ here is the coefficient in \eqref{eq:rec}. Since
$-C_i=1+O(\lambda^2)$, the ratios of slopes over a fixed number of steps
are bounded for $s_i\ne0$. To find $t_i$ up to relative order $\lambda^2$,
use $e_{i,1}=0$ in \eqref{eq:per-residual} to obtain
\[
 t_i=-\frac{H_{i,1}s_i}{h^2Q_{i+1,i+1}}
           +\frac{Q_{i+2,i}}{Q_{i+1,i+1}}t_{i+1}.
\]
In the last term only the leading value $t_{i+1}=\lambda u_{i+1}s_i/h+
O(\lambda^3|s_i|)$ is needed. By \eqref{eq:per-bands} this yields
\begin{equation}\label{eq:per-t}
 t_i=\frac{\lambda u_i s_i}{h}
 \left[1+\frac{\lambda^2}2(U_{i-1}-U_{i+1})+O(\lambda^4)\right].
\end{equation}

\subsection{The first surviving coefficients}

Take $s_i\ne0$ and write $s_{i+\ell}/s_i=1+\lambda^2 z_\ell+
O(\lambda^4)$ for bounded $\ell$, with $z_0=0$. The even expansion of
$C_i$ justifies this notation. Set
\[
 \begin{aligned}
 \mathcal B_{i,j}={}&(j b_j-a_{j-1}/2)U_{i-1}
    +[j b_j-(2j-1)b_{j-1}]\sum_{\ell=i}^{i+j}U_\ell\\
 &+(a_{j-1}/2)U_{i+1}-b_{j-1}U_{i+j}.
 \end{aligned}
\]
For fixed $j\ge2$, substitution in \eqref{eq:per-residual} gives
\begin{equation}\label{eq:per-coefficient}
 \frac{h e_{i,j}}{s_i\lambda^{j+2}\Pi_{i,j}}
   =\mathcal B_{i,j}+\frac{a_{j-1}}j\sum_{\ell=0}^{j-1} z_\ell
        +O(\lambda^2).
\end{equation}
To see the cancellation, the constant term of
$H_{i,j}/(h\lambda^j\Pi_{i,j})$ is $-a_{j-1}/j$, and its quadratic
coefficient is
\[
 -b_j U_{i-1}+(2b_{j-1}-b_j)\sum_{\ell=i}^{i+j}U_\ell .
\]
In $h e_{i,j}/(s_i\lambda^j\Pi_{i,j})$, the term containing $t_i$
therefore cancels the constant $a_{j-1}$ from the first term of
\eqref{eq:per-residual}. Its own quadratic coefficient is
\[
 b_{j-1}\sum_{\ell=i}^{i+j}U_\ell
        -\frac{a_{j-1}}2(U_{i-1}-U_{i+1}).
\]
The term containing $t_{i+j}$ contributes $-b_{j-1}U_{i+j}$ at this
order. These three contributions give \eqref{eq:per-coefficient}.

In particular,
\[
 \mathcal B_{i,2}=(3U_{i-1}-U_i+U_{i+1}-3U_{i+2})/4 .
\]
The exact equation $e_{i+\ell,2}=0$ implies
$z_{\ell+1}-z_\ell=-2\mathcal B_{i+\ell,2}$. With
$\chi_i=(3U_{i-1}+2U_i+3U_{i+1})/2$, this also gives
\begin{equation}\label{eq:per-drift}
 -C_i=1+\lambda^2(\chi_{i+1}-\chi_i)+O(\lambda^4).
\end{equation}
Eliminating $z_\ell$ in \eqref{eq:per-coefficient} leaves the leading
coefficient
\[
 \mathcal B_{i,j}
   -\frac{2a_{j-1}}{j}\sum_{\ell=0}^{j-2}(j-1-\ell)\mathcal B_{i+\ell,2}.
\]
For $j=3,4$ its rows in the ordered coordinates
$(U_{i-1},\ldots,U_{i+j})$ are respectively
\begin{equation}\label{eq:per-polynomials}
 P_3=\tfrac18(3,-6,0,6,-3),\qquad
 P_4=\tfrac1{16}(19,-29,-14,26,11,-13).
\end{equation}
Taking $x_i=0$ and $x_{i+1}=1$ gives $s_i=h$. Thus, with $(P_j U)_i$
denoting the indicated row applied to its window,
\begin{equation}\label{eq:per-signal}
 k_i^{(j)}=-q_0\lambda^j\Pi_{i,j}
                   \big((P_j U)_i+O(\lambda^2)\big),\qquad j=3,4 .
\end{equation}
More generally, \eqref{eq:per-coefficient} gives $k_i^{(j)}=O(\lambda^j)$
for each fixed $j\ge3$ in the interior.

If $P=2$, then $(P_3 U)_i=0$ and $(P_4 U)_i=U_{i-1}-U_i$.
For $P=3$, $(P_3 U)_i=9(U_{i-1}-U_i)/8$.
For general $P$, let $E$ denote the cyclic forward shift. Acting from
index $i-1$, the third row is the polynomial
$3(1-E)^3(1+E)/8$. In the Fourier basis of the cyclic shift it vanishes
only at frequencies with eigenvalue $1$ or $-1$. Its kernel is exactly
the space of cyclic sequences of period dividing two. On the orthogonal
complement the smallest singular value is positive for each fixed $P$.
Consequently for $P\ge3$ each full interior period contains a site with
$|(P_3 U)_i|$ bounded below uniformly under the assumed separation.

\paragraph{Why the transfer bound needs signed logarithms.}
Even on intervals well below the threshold in \eqref{eq:cut},
the absolute one-step logarithms can have an arbitrarily large sum.
Let $\lambda=1/n$ for even $n$, take \emph{any} even $m\ge n^3$
and set $L=3m$, $I=\{m,\ldots,2m-1\}$. Choose
\[
 h_i=\tfrac32,\qquad
 U_i=\tfrac{13}{50}-\tfrac1{10}(-1)^i\varepsilon,\qquad
 \varepsilon=n^3/m,\qquad p_i=3\sqrt{U_i}.
\]
All bonds lie in $[6/5,9/5]$. This example tests
Lemma~\ref{lem:alltransfer} on the full box. We allow the contrast
to tend to zero and do not invoke Theorem~\ref{thm:periodic}.
We keep the contrast in the remainder estimates. Uniformly for $i\in I$,
\[
 \begin{aligned}
 \log(-C_i)&=2\lambda^2(U_i-U_{i+1})+O(\varepsilon\lambda^4),\\
 k_i^{(3)}&=O(\varepsilon\lambda^5),\\
 k_i^{(4)}&=-q_0\lambda^4\Pi_{i,4}(U_{i-1}-U_i)
                           +O(\varepsilon\lambda^6).
 \end{aligned}
\]
Indeed \eqref{eq:per-drift} and \eqref{eq:per-signal} give the
displayed leading terms. Each higher coefficient of degree $b$
whose window misses the ends vanishes at $\varepsilon=0$ by
Lemma~\ref{lem:freeze}, since then every offset satisfies the
symmetry equations. Its derivative in $\varepsilon$ is at most
$C^{b+1}$ by Section~\ref{sec:elimination} and Lemma~\ref{lem:jets},
absorbing the $O(b+1)$ sites in the constant. This also holds
for the logarithm by its convergent series near one. The mean value
theorem thus gives the factor $\varepsilon$ throughout the interior
series. Terms that can reach an end start at $b\ge c m$ and sum to
$O(e^{-c' m})=O(\varepsilon\lambda^6)$, since $m^{-2}\le1/(mn^3)=\varepsilon\lambda^6$.

Consequently, uniformly over these lengths,
\[
 m\sum_{i\in I}v_i^2\asymp n^{-2},\qquad
 \sum_{i\in I}|\log(-C_i)|=\tfrac25 n+O(n^{-1}),\qquad
 \left|\sum_{i\in I}\log(-C_i)\right|=O(n^{-1}).
\]
The leading terms in the signed sum cancel in pairs. In fact, for
fixed $D\ge D_0$ one has $\sum_{i\in I}K_i(D)\asymp_D n^{-1}$.
To see this, enlarge $I$ by $m/2$ at both ends. The same interior
argument still gives $v_i=O(\varepsilon\lambda^4)$ there and
$W_i=O(\varepsilon)$ directly from \eqref{eq:localscales}.
In \eqref{eq:highW} the complement contributes an exponentially
small tail on $I$. Hence $K_i(D)\le B_i(D)\le C_D\varepsilon\lambda^4$
on $I$, and the fourth offset gives the reverse bound for $K_i(D)$.
The extra endpoint $K_{2m}(D)$ in \eqref{eq:alltransfer} is
$O_D(\lambda^2)$ by the uniform row bound.
Thus the right side of \eqref{eq:alltransfer} tends to zero even as
the absolute sum diverges. This holds, for example, at $m=n^5$,
beyond the scale $\lambda^{-4}$.

\subsection{Deduction of the rate}

\begin{proof}[Proof of Theorem~\ref{thm:periodic}]
Take $J=4$, or take $J=3$ when $P\ge3$, and use the Euclidean
length of $k_i^\circ=(k_i^{(j)})_{3\le j\le J}$ at the reference
model. By \eqref{eq:per-signal}, outside a bounded number of
boundary rows,
\[
 |k_i^\circ|\le C\lambda^D,\qquad
 \max_{i\in I}|k_i^\circ|\ge c\lambda^D
\]
for every full interior period $I$. For $P=2$ the third coefficient
is $O(\lambda^5)$ in the interior. Every interval of length at least
$C\lambda^{-D}$ therefore meets the threshold in \eqref{eq:cut},
since its squared mass is at least $c|I|\lambda^{2D}$. Thus
$M_*(|k^\circ|)\le C\min(L,\lambda^{-D})$. By \eqref{eq:cubes},
$S(|k^\circ|)\le C S_*$. Conversely, a triangular test vector of
height one supported on the middle half of the chain gives
\[
 S(|k^\circ|)\ge\frac{cL^2}{L^{-1}+L\lambda^{2D}}\ge c' S_*
\]
for sufficiently large $L$. For bounded $L$ use \eqref{eq:cubes}.

For $J=4$ we can apply Theorem~\ref{thm:four}. Indeed
the ball in \eqref{eq:per-neighborhood} lies between two balls of
the form \eqref{eq:ball} with radii differing by a fixed factor.
Take $c_0$ small enough for the larger ball and then $\gamma$ small
enough for the lower bound in the smaller one.

For $P\ge3$ and $J=3$, \eqref{eq:fourdata} applies to the third
offset alone. The comparisons following \eqref{eq:l4} then give
$S_k\asymp S_*$ and $M_*(|k|)\le C\lambda^{-3}$ uniformly on the
ball. For any interval in Proposition~\ref{prop:adaptive}, use
\eqref{eq:weaklength} and $\sum_{i\in I}|k_i|\le C$ in
Lemma~\ref{lem:transfer}. This proves the product condition and gives
the asserted upper bound with five-site words.
\end{proof}

\section{Prediction using two-site expectations}
\label{sec:pairs}

The span of a measured word and the number of sites in its support can
be distinguished in this model. We can leave all intermediate sites out
of each correlator.

\begin{corollary}[Two-site data]\label{cor:pairs}
For the upper bounds in Proposition~\ref{prop:adaptive}, it suffices
to retain the following empirical expectations in each setting.
\[
 X_i,\qquad Y_iY_{i+d},\qquad Z_i Z_{i+d},
 \qquad 1\le d\le J+1.
\]
Three product bases suffice, measuring every site along the same
axis in each batch. The copy bounds change by at most constant factors.
In particular, the direct procedure for Theorems~\ref{thm:four}
and \ref{thm:periodic} uses pairs through distance five.
Section~\ref{sec:range} reduces this to four.
Conversely, for each fixed $L$ and $\lambda$ in the stated regime and every nonempty open subset of the interior parameter
space, even the exact one-site reduced states in both settings fail to
determine the prediction function at any fixed target.
\end{corollary}

\begin{proof}
Write $M=M_s$ and use increasing indices for the submatrices below.
First $\langle X_i\rangle=M_{ii}$. Wick's rule gives, for
$I=[i,i+d-1]$, $I'=I+1$,
\begin{equation}\label{eq:pair-det}
 \langle Y_iY_{i+d}\rangle=(-1)^d\det M_{I,I'},\qquad
 \langle Z_i Z_{i+d}\rangle=(-1)^d\det M_{I',I}.
\end{equation}
Indeed the Majorana bilinears with index pairs $(t,t+1)$ and
$(t+1,t)$ equal $-Y_t Y_{t+1}$ and $-Z_t Z_{t+1}$, respectively.
Multiply along the path. The Majoranas in each product are distinct
and contractions between two even or two odd indices vanish.
The remaining pairing signs give the determinant.

Starting at $d=1$, each determinant has just one new entry, at the
corner of separation $d$. The signed coefficient in \eqref{eq:pair-det}
is $-\det M_{[i+1,i+d-1],[i+1,i+d-1]}$, with empty determinant one.
For fixed $J$ its absolute value is bounded away from zero, since
$M=q_s(I+O(\lambda))$ in operator norm. Thus all needed entries are
smooth functions of the listed expectations on windows of bounded
size. Substituting bounded smooth extensions of the reciprocals and
the intermediate quantities gives uniformly bounded first and second
derivatives before the rescaling of Section~\ref{sec:statistics}.

To verify \eqref{eq:statraw} for the empirical expectations in the
statement, consider a single copy in one basis. Each word is an even
Majorana monomial of bounded degree supported on its spanning interval.
In the centered fourth moment, Wick expansion cancels every pairing
for which some word is paired entirely within itself. Indeed such a
word has even degree, so moving its internally paired factors across
other words gives no extra sign. This applies also to coincident words.
A contraction joining two words with left endpoints $i,j$ is bounded
by $C_J\rho^{|i-j|}$ for a fixed $\rho<1$, by the polar band bounds.
There are boundedly many word types at each endpoint. Replace the
absolute coefficients there by their sum $b_i$, so
$\|b\|_2\le C_J\|a\|_2$. Each surviving pairing graph has components
of sizes two and two, or one of size four. Keep a spanning tree per
component. At fixed displacements along its edges, the sum over a
common translation of a product of $k$ coefficients is at most
$\|b\|_k^k\le\|b\|_2^k$ by H\"older's inequality. Summing the
geometric weights over the displacements proves the fourth moment
bound. Independent copies and the three bases give \eqref{eq:statraw}.

After composition with the reconstruction above, the first derivative
in the original data carries at most $C_J\lambda^{-2}$ and the second
at most $C_J\lambda^{-4}$, with the same exponential locality as
\eqref{eq:statlocal}. This follows by the chain rule, since the extra
windows have bounded size. Consequently \eqref{eq:statcoeff} and
\eqref{eq:statjoint} hold with $Y$ now the vector of errors of the
empirical one- and two-site expectations. This distinction accounts
for the bias in reconstructing the matrix entries. For instance,
with the true central $M_{i+1,i+1}$ in the denominator, the unregularized
reconstruction at $d=2$ uses
$(\widehat\mu_{01}\widehat\mu_{12}-\widehat\mu_{02})/M_{i+1,i+1}$,
where $\widehat\mu_{ab}$ is the empirical $Y_{i+a}Y_{i+b}$ mean.
On the same $n$ copies, the product of the two adjacent outcomes
equals the distance-two outcome. Hence the expectation of this
reconstruction is exactly $(1-1/n)M_{i,i+2}$. Centering the raw
means before linearization handles this effect. The rest of the
proof of Proposition~\ref{prop:adaptive} applies unchanged.

For necessity, the global product of the $X_i$ commutes with the
stationary states, so all one-site $Y,Z$ expectations vanish.
The smooth map from $2L+3$ real parameters $(h,p,q_0,q_1)$ to
$2L+2$ one-site $X$ expectations has a positive-dimensional local
fiber in any open set. Indeed, at a point of maximal derivative rank
in that set the rank is locally constant, and the constant rank theorem
applies. Since $Q_{ii}$ is positive, fixed $H$ and fixed expectations
determine both polarizations. Thus there are distinct Hamiltonians
in this fiber. The argument concerns exact one-site marginals
and places no restriction on the correlations that could be extracted
from a joint record of local measurements.

Finally equality of the full prediction functions at $r$ would imply
equality of the Heisenberg evolutions of $X_r,Z_r$ by varying the
input state. With $V=H'-H$, differentiating gives
$[V,\operatorname{ad}_H^k X_r]=[V,\operatorname{ad}_H^k Z_r]=0$
for every $k\ge0$. At $k=0$ this fixes the field at $r$ and all
incident bonds. For each distance $d\ge1$ the first term reaching
$t=r\pm d$ in the commutators of $X_r$ occurs at $k=2d-1$ and
is a nonzero multiple of $Y_r(\prod_{\min(r,t)<j<\max(r,t)}X_j)Z_t$. Indeed each new site must be reached by the next bond,
and its $Z$ must be changed by its field before another bond can
extend the support. This leaves a unique shortest sequence, with
nonzero coefficient since all fields and bonds are positive. By
induction all closer fields and bonds entering distance $d$ already
agree. Commuting this term with $V$ forces equality of the fields
at distance $d$, separately on each existing side. At $k=2d$ the
only terms reaching $t$ with a factor not commuting with $Z_t$
use that same sequence followed by the field at $t$. Their
commutators with $V$ fix the next outward bonds, if present.
Induction gives $V=0$, a contradiction.
\end{proof}

\subsection{Exact recovery from adjacent pairs}

There is a shorter inverse when the input is exact. In fact we can
discard even one of the two nearest-neighbor correlations.

\begin{proposition}\label{prop:adjacent}
The exact expectations of $X_i$ and $Z_iZ_{i+1}$ in the two settings
determine the Hamiltonian and both polarizations throughout the box.
\end{proposition}
\begin{proof}
For each setting, the data fix $qQ$ on the diagonal and first lower
diagonal by \eqref{eq:pair-det}. Suppose two models agree there.
Over orthogonal $O$, $\Tr(T^{\mathsf T}O)$ has a positive maximum
attained uniquely at $Q$. This is the best approximation property
of the polar factor in Frobenius norm \cite{Higham}. Indeed the singular values are positive
and in singular vector coordinates equality forces every diagonal
entry of the orthogonal matrix to be one. Since $T$ is supported on
the two observed diagonals,
\[
 \Tr(T^{\mathsf T}Q')=(q/q')\Tr(T^{\mathsf T}Q).
\]
Thus $q\le q'$. Interchanging the models proves equality, hence
$Q=Q'$. Apply Proposition~\ref{prop:exact} to the resulting full
matrices in the two settings.
\end{proof}

\section{The separation needed for optimal precision}\label{sec:range}

The direct reconstruction of the fourth equation uses one entry
of offset five. We first remove that entry from the input. We then
give an obstruction to a further reduction for experiments reporting
local averages in batches.

\begin{theorem}[Separation four suffices]\label{thm:short}
All upper bounds of Theorem~\ref{thm:four}, including the sequential
and simultaneous guarantees, hold using just the expectations in
Corollary~\ref{cor:pairs} with $1\le d\le4$. The procedure needs
neither the reference nor its scale. At fixed confidence the
fixed-budget procedure uses a bounded number of batches independent
of chain length and accuracy.
\end{theorem}

\subsection{An equation depending on one initial ratio}

Use setting zero and write $t_i=h_{i+1}/h_i$. At a trial value $t$
start with $x_i=1,x_{i+1}=t$, propagate \eqref{eq:rec} in both
directions and compute the associated bonds. Form the bidiagonal
matrix of this continuation, smoothly truncating each field and bond
to $[1/4,4]$ by a function equal to the identity near $[1/2,2]$.
Write $Q_i(t)$ for its polar factor. Truncation is applied only
after propagation, and only to compute this polar factor.
In the vector of the two rows \eqref{eq:statbands} at $x_i=1,x_{i+1}=t$
replace the entry $M_{i+5,i}$ when present by
\begin{equation}\label{eq:completion}
 M_{ii}\,(Q_i(t))_{i+5,i}/(Q_i(t))_{ii}.
\end{equation}
Call the resulting vector $\Psi_i(t)$. Missing rows are zero.
All other inputs are from offsets at most four. At the true $t_i$
the continuation is the true matrix divided by $h_i$, so that
$\Psi_i(t_i)=0$ exactly. Put $w_i=\Psi_i'(t_i)$,
$k_i=(k_i^{(3)},k_i^{(4)})$, $v_i=|k_i|$ and $S_w=S(|w|)$.
Here $w_i$ is a vector of derivatives, unrelated to the scalar
weights in Section~\ref{sec:statistics}.

\begin{lemma}\label{lem:complete}
On $1/64\le t\le64$, the rows and their first two derivatives in
$t$ are uniformly bounded, with $|\Psi_i''(t)|\le C\lambda^4$.
The rows at fixed $t$ satisfy \eqref{eq:statlocal} in the rescaled
data and their first $t$-derivatives satisfy its first inequality.
These bounds hold on the smooth extensions used for empirical data.
At the true inputs, for a fixed sufficiently large $D$ and a
nonnegative exponentially decaying kernel $P$,
\begin{equation}\label{eq:shortslope}
 |w_i-k_i|\le C\lambda [P*B(D)]_i,\qquad S_w\asymp S_v .
\end{equation}
On every interval $I=[a,b]$ of length $m$ with
$(m-1)\sum_{i=a+1}^b |w_i|^2\le4$, the products in
\eqref{eq:statprod} are bounded above and below by fixed positive constants.
\end{lemma}

\begin{proof}
Use the extensions for the input entries and recurrence in
Section~\ref{sec:statistics}. The ordinary rows evaluated at $(1,t)$,
with the missing entry first set to zero, are affine in $t$.
The only extra term is \eqref{eq:completion} multiplied by
$-p_{i+4}(t)/\lambda$ with an affine, locally computed trial bond.
For the polar expansion on the truncated box use the contours of
Section~\ref{sec:elimination} enlarged to enclose its positive and
negative spectral intervals separately. A coefficient at degree $b$
costs at most $C^{b+1}$ also after two differentiations in the
local fields and bonds, by differentiating the resolvents.
The continued parameters within radius $b+6$ and their derivatives
of orders one and two in $t$ and the recurrence rows have bounds
$C_1^{b+1}$, by the one-step transfer and its inverse, using
$-C_i\ge c$. The same bounds apply after the smooth truncations.
For directions in the data, \eqref{eq:statlocal} on these rows
adds at most an exponential factor in $b$ times a sum with kernel
$\rho^{|j-i|}$ centered at $i$, using squared directions for the
second derivative. Products of first derivatives obey the latter
bound by weighted Cauchy--Schwarz. The numerator's offset-five
polar series starts at degree five, and the diagonal denominator
is uniformly near one. Summation for small $\lambda$ gives the
claimed bounds, including the factor $\lambda^4$ for the extra term.
Pass to pair means as in Corollary~\ref{cor:pairs}.

At $t_i$ the directional matrix $X'$ of the continuation has
untruncated jets since all entries lie in the identity region.
Write $X=T_0/h_i$, $Q=Q_0$, $H=Q^{\mathsf T}X$ and
$\Omega=Q^{\mathsf T}Q_i'(t_i)$. Differentiating the polar identity gives
\[
 H\Omega+\Omega H=-R,\qquad R=(X')^{\mathsf T}Q-Q^{\mathsf T}X'.
\]
The slopes of $X'$ are bounded by $C_0^{1+|\ell-i|}$ at edge $\ell$.
By \eqref{eq:allR} the first two bands of $R$ vanish, and on every
higher band
$|R_{\ell,\ell+j}|\le C\lambda^2 C_0^{|\ell-i|}|k_\ell^{(j)}|$.
For $A>C_0$ use the norm
\[
 \|Y\|_{(i)}=\sum_{\ell,m} A^{-|\ell-i|-|m-i|}|Y_{\ell m}|.
\]
Then $\|R\|_{(i)}\le C\lambda^2[P*B(D)]_i$.
Multiplying on either side by $H-\operatorname{diag}(X)$ or
$Q-I$ has norm $O_A(\lambda)$, since the absolute row and column
sums with weights $A^{|\ell-m|}$ are $O_A(\lambda)$.
The diagonal Sylvester operator has a bounded inverse in this norm.
Absorption and $Q_i'=Q\Omega$ give
$\|Q_i'\|_{(i)}\le C\|R\|_{(i)}$. In the derivative of the row, only
differentiation of \eqref{eq:completion} distinguishes $w_i$ from
$k_i$. This proves the first inequality of \eqref{eq:shortslope}.
By \eqref{eq:convolution} and Proposition~\ref{prop:allbands},
\[
 \|\,|w-k|y\|_2\le C\lambda(\|vy\|_2+\|\nabla y\|_2).
\]
Thus the square roots of the two energies differ by at most
$C\lambda\sqrt{\mathcal E_v(y)}$, proving the scale comparison.

Finally the interval bound in \eqref{eq:allbands} in its $\ell^1$
form, also valid after convolution by boundedness across each end,
gives
\[
 \sum_I B_i(D)\le C_D(1+\sum_I|w_i|)+C_D\lambda\sum_I B_i(D).
\]
Absorb the last term. On the indicated intervals the sum of $|w_i|$
is bounded by $|w_a|+2$. Apply Lemma~\ref{lem:alltransfer}.
\end{proof}

\subsection{Estimating the derivative on candidate intervals}

Use one independent pilot batch per basis and setting, of size $n$
each. Put $\tau=1/(\lambda^2\sqrt n)$ and use tildes for the pilot.
For a candidate interval $I=[a,b]$ of $m$ edges, start with $x_a=1$
and look for a solution of \eqref{eq:statfit} with the pilot
coefficients and $1/8\le x_j\le8$ for $a\le j\le b+1$. If feasible
take the smallest possible $x_{a+1}$ and set
$\widetilde w_{i,I}=\widetilde\Psi_i'(x_{i+1}/x_i)$.
Starting at $b=r-1$, grow $I$ to the left, recomputing the solution
at each step. Cut when $a=0$, feasibility fails, or
\begin{equation}\label{eq:shortcut}
                 m\sum_{i\in I}|\widetilde w_{i,I}|^2\ge1 .
\end{equation}
Continue at $a-1$. Mark each infeasible cut and include its
block in $\widehat S=\sum_I|I|^3$ at every stage. If a pilot
with a mark is selected for the fit, return the fixed fallback
for the whole fit.

\begin{lemma}\label{lem:window}
Fix a sufficiently small $\epsilon>0$. Except on an event of
probability at most $C_\epsilon\tau^4 S_w^2$, all cuts are feasible
and on every resulting block
\begin{equation}\label{eq:shortgood}
 \sqrt m\,\|\widetilde w_{\cdot,I}-w\|_{2,I}\le\epsilon,\quad
 (m-1)\sum_{i=a+1}^b |w_i|^2\le4,\quad
 m\sum_{i=a}^b |w_i|^2\ge1/4\quad(a>0),
\end{equation}
where only the last bound requires $a>0$. Hence $\widehat S\asymp S_w$.
For any deterministic window $J$ of length $l$ with
$l\sum_J |w_i|^2\le1$, feasibility and the first bound hold on
\emph{all} subintervals of $J$ with failure probability at most
$C_\epsilon\tau^4 l^6$.
\end{lemma}

\begin{proof}
First take a deterministic window of length $l$ with all transfer
products bounded above and below by fixed positive constants.
Normalize $g$ from its first edge. Form $f,l_i$ of
\eqref{eq:statdifference} from the pilot on its interior recurrence
rows, writing $f^0$ for the linear part. By Lemma~\ref{lem:complete}
there are errors $Z_i$ with
\[
 \sup_{1/64\le t\le64}|\widetilde\Psi_i'(t)-\Psi_i'(t)|
          \le Z_i,\qquad \|Z_i\|_{L^4}\le C\tau .
\]
One can take an exponential convolution of the absolute raw errors
divided by $\lambda^2$. Require
\begin{equation}\label{eq:shortevt}
 l\operatorname{pref}(f^0)+l\|f-f^0\|_1+\sum |l_i|
                      +\sqrt l\,\|Z\|_2\le c_* .
\end{equation}
The first term has $L^4$ norm $O(\tau l^{3/2})$ by
\eqref{eq:statprefix}, the second has $L^2$ norm $O(\tau^2 l^2)$,
and each remaining term has $L^4$ norm $O(\tau l)$.
Thus failure costs at most $C_{c_*}\tau^4 l^6$. On a subinterval,
renormalizing $g$ changes the bounds by fixed factors and prefix
sums become differences of two prefixes.

Use $y,d$ of \eqref{eq:statdifference} on such a subinterval of
length $m$, and put $D_m=m\|d\|_\infty$. Summation by parts as in
Section~\ref{sec:statistics} gives
\begin{equation}\label{eq:shortosc}
 m\max_i |d_i-d_a|\le C c_*(1+D_m).
\end{equation}
Choosing $d_a=0$ proves feasibility since $D_m\le C'c_*$
keeps $y$ close to one. For any feasible solution,
$\sum_I g_i d_i=y_{b+1}-1$ is bounded. Since $g_i\asymp1$,
\eqref{eq:shortosc} now implies $D_m\le C$ after absorption.
Thus $|x_{i+1}/x_i-t_i|\le C/m$. Lemma~\ref{lem:complete} gives
$\sqrt m\,\|\widetilde w_{\cdot,I}-w\|_{2,I}\le C(c_*+\lambda^4)$.
Choose $c_*$ and then $\lambda$ small. This proves the last assertion.

For one event covering all intervals with weak interior, use
$\mathcal B(|w|)$. A singleton needs no counting. For $m>1$ an interval satisfying the middle bound in
\eqref{eq:shortgood} meets at most eight blocks. Each whole block
in $[a+1,b]$ contributes at least $1/(m-1)$ of squared mass, with
only two partial blocks and the edge $a$ left to count. Thus some
intersecting block $J$ has length $l\ge m/8$.
For each $J$ adjoin up to $8l$ edges on either side, stopping
before the product from the first edge of $J$ leaves $[K^{-1},K]$,
using inverse products to the left. Take $K$ larger than the square
of the bound in Lemma~\ref{lem:complete}. Products from the anchor
to any edge of $I$ factor through a common edge of $I$ and $J$.
Thus this deterministic window contains $I$, and all its internal
products are bounded by $K^2$ in either direction.
Apply \eqref{eq:shortevt} on the enlarged windows. Total failure
costs $C\sum_J\tau^4 |J|^6\le C\tau^4 S_w^2$.

On this event every reached candidate has weak interior. This holds
for a singleton and follows inductively from the preceding failed
mass test and the derivative error bound. Hence all candidates are
feasible. At a nonroot cut the mass test implies the last bound in
\eqref{eq:shortgood}. The weighted mean and tent arguments of
Lemma~\ref{lem:blocks} use only these mass bounds, with constants
changed from one to $1/4$ and four. They give $\widehat S\asymp S_w$.
\end{proof}

\subsection{Fitting the nonlinear equation}

Condition on a good pilot. On fresh data use \eqref{eq:statfit} with
$x_a=1$ and the same root rule as before. On nonroot blocks put
$b_i^*=\widetilde w_{i,I}$, $W_*=\sum_I|b_i^*|^2$ and solve
\begin{equation}\label{eq:shortfit}
          \sum_{i\in I} x_i\langle b_i^*,\widehat\Psi_i(x_{i+1}/x_i)\rangle=0
\end{equation}
under the pilot box constraints. Take the least feasible initial
ratio solving the equation. Use fallback on failure, also if the
root solution leaves the box. These choices are measurable by
compactness and continuity on the constraint set.

The candidate ratio equals $t_i+t_i g_i d_i/y_i$.
Taylor expansion of \eqref{eq:shortfit} after multiplication by
$h_a/W_*$ gives
\[
 0=\sum_I\{(\omega_i+\Delta\omega_i)d_i+e_i y_i\}+\mathcal R,\qquad
 \begin{aligned}
 \omega_i&=h_{i+1}g_i\langle b_i^*,w_i\rangle/W_*,\\
 \Delta\omega_i&=h_{i+1}g_i
       \langle b_i^*,\widehat\Psi_i'(t_i)-w_i\rangle/W_*,\\
 e_i&=h_i\langle b_i^*,\widehat\Psi_i(t_i)\rangle/W_* .
 \end{aligned}
\]
We have $W_*\ge 1/m$, $\sum_I|\omega_i|\le C$ and
$\sum_I\omega_i\ge c>0$. For the last two estimates replace $w_i$
by $b_i^*$ at total cost $C\epsilon$ by \eqref{eq:shortgood}.
Since $\sum_I |b_i^*|/W_*\le m$, the curvature bound gives
\begin{equation}\label{eq:shortrema}
                         m|\mathcal R|\le C\lambda^4 D_m^2 .
\end{equation}
Define $U,V,B$ as in Section~\ref{sec:statistics} with $e_i$ in
place of $v_i$, its linear part obtained at the fixed true $t_i$,
and $B=\sum|l_i|+\sum|\Delta\omega_i|$, omitting the score terms at the root. Then
\[
 \|U\|_{L^4}+\|B\|_{L^4}\le C a_m,\qquad
 \|V\|_{L^2}\le C a_m^2,\qquad a_m=\tau m^{3/2}.
\]
Indeed $\|b^*/W_*\|_2\le\sqrt m$ in \eqref{eq:statprefix}.
The new derivative error costs at most $C\tau m$ in $L^4$,
and the row remainder costs at most $C\tau^2 m^2$ in $L^2$
after the outside factor $m$. Pilot coefficients are fixed here.

On $U+V+B\le c_*$, the recurrence alone gives
\[
 m\max_i|d_i-d_a|\le C\{(U+V)(1+D_m)+BD_m\}.
\]
For existence on a nonroot block vary $m d_a$ from $-c_1$ to $c_1$
for a small fixed $c_1>0$. The recurrence keeps $D_m\le 2c_1$
throughout for $c_*$ sufficiently small compared with $c_1$, so
the box constraints hold. The score multiplied by $m h_a/W_*$
equals
\[
            m d_a\sum_I\omega_i+
            O\big((U+V)(1+D_m)+BD_m+\lambda^4 D_m^2\big)
\]
by summation by parts. It has opposite signs at the endpoints.
Conversely every admissible solution has $D_m\le C$ by the same
telescoping argument as in \eqref{eq:shortosc}. Thus the curvature
error can be absorbed for small $\lambda$, giving
$D_m\le C(U+V)$ for every solution. The root estimate follows
directly from its initial condition.

For the linearized fit use $\sum_I\omega_i d_i^{(1)}=-\sum_I e_i^0$
on nonroot blocks. Subtraction as in \eqref{eq:statlog} gives
\[
 m\|d-d^{(1)}\|_\infty\le C\{V+(U+B)D_m+\lambda^4 D_m^2\}.
\]
The last term has $L^2$ norm $O(a_m^2)$ on the event.
The linear coefficient norm is still $O(m^{3/2})$, since the
normalized signed weights have bounded absolute sum. Thus
\eqref{eq:statlog} holds and the prefix argument from there through
\eqref{eq:fixedtail} applies with $S_w$. In particular the
deterministic coefficient arrays conditional on the pilot are
indexed by disjoint blocks of rows, even though the continuations
share data. Pilot failure itself costs $O(\tau^4 S_w^2)$.
This proves the fixed-budget assertion at constant confidence.

\subsection{Stopping with a random partition}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:short}]
Use the independent geometric stages of Section~\ref{sec:statistics}
with $H=2^j r$ and $n=\lceil A H/(\lambda^4\gamma^2)\rceil$.
Stop when $\widehat S\le H$, fitting with fresh data at that stage.
Since $\widehat S\le r^3$ the rule terminates. For $H\ge c S_w$
the good-pilot failure bounds sum to at most $C_c\gamma^4/A^2$.
A good pilot must stop when $H\ge C S_w$. Independence therefore
gives the same geometric tail argument as before for the expected
cost. On a good stopping history in this range $H\ge cS_w$, the
conditional fit fails with probability at most $C_c/A^2$.

We bound premature stopping when $H<cS_w$, choosing $c$ sufficiently
small. Put $\theta=(H/S_w)^{1/4}$ and
$R=\max(1,\lfloor(H\theta)^{1/3}\rfloor)$. Since $H\ge r$ and
$S_w\le Cr^3$, we have $R^3\asymp H\theta$.
Delete the leftmost edge of each block $J$ of $\mathcal B(|w|)$
and divide the remainder, when nonempty, into consecutive windows
of length at most $R$ as equal as possible, using the least number
of pieces. Each window $W$ satisfies $|W|\sum_W|w_i|^2\le1$.
Their total cubic mass $M$ satisfies
\[
 M\ge c'\sum_J \min\{|J|^3,|J|R^2\}-C r
   \ge c'' S_w^{1/3}(H\theta)^{2/3}-C r .
\]
Indeed $|J|\le C S_w^{1/3}$ and $\sum_J |J|^3\asymp S_w$.
The positive term divided by $H$ is a constant times
$(S_w/H)^{1/6}$, which can be made arbitrarily large.

Call a window good if the last assertion of Lemma~\ref{lem:window}
holds there. Every pilot block contained in a good window is a
nonroot feasible cut with true squared mass at least $1/(4m)$.
Thus at most four such blocks fit inside, and at most two further
blocks meet its ends. By convexity, summing the cubes of the
intersection lengths gives at least $|W|^3/36$ for that window.
Since the windows are disjoint, $\widehat S$ dominates the sum of
these contributions. Choose $c$ so that $M>72H$. Stopping requires
at least half of $M$ to be bad. By expectation and Markov's inequality
its probability is at most
\[
 C\tau^4 R^6\le C\gamma^4 \theta^2/A^2 .
\]
These bounds sum geometrically over all early stages. Taking $A$
large proves the claim at constant confidence. Independent repetitions
and coordinate medians give the full confidence statement.
\end{proof}

\subsection{The price of reducing the separation to three}

\begin{proposition}\label{prop:three}
Using only the expectations of Corollary~\ref{cor:pairs} through
distance three, a fixed budget
\[
       C S_v\log(1/\alpha)/(\lambda^8\gamma^2)
\]
suffices for simultaneous prediction on the prefix. The same bound
is attainable in expectation. As in Theorem~\ref{thm:short}, no
knowledge of the scale or reference is needed.
\end{proposition}

\begin{proof}
We explain how to recover the two entries of offset four needed
at row $i$ of the preceding procedure. Suppose $i+4\le L$.
Use the same continuation and let
$N(t)=M_{ii}Q_i(t)/(Q_i(t))_{ii}$. Set $y_j=M_{j,j+4}$ and
$\sigma_j(t)=N_{j,j+4}(t)+N_{j+4,j}(t)$. Use the two zero entries
at $(i,i+2)$ in $M^{\mathsf T}M$ and $MM^{\mathsf T}$. In both
sums over $\ell$, use measured entries for $i-1\le\ell\le i+3$,
omitting nonexistent sites. Use $N(t)$ for both factors when
$\ell<i-2$ or $\ell>i+4$. At $\ell=i-2,i+4$ keep the observed
second offsets, and write each fourth offset as $y_j$ above the
diagonal and $\sigma_j(t)-y_j$ below it. Put
\[
 a_j=M_{j,j+2}/\lambda^2,\qquad b_j=-M_{j+2,j}/\lambda^2 .
\]
The resulting system has coefficient matrix
\[
 \lambda^2
 \begin{pmatrix}a_{i-2}& b_{i+2}\\ b_{i-2}&a_{i+2}\end{pmatrix}
 \quad\text{on}\quad (y_{i-2},y_i)^{\mathsf T}.
\]
For $i<2$ omit the first column and use just the second equation.
By \eqref{eq:bands} both $b_j$ and $a_j-b_j$ are bounded below by
a positive constant. Thus the inverse costs at most $C\lambda^{-2}$.
Use the resulting $y_i(t)$ and $\sigma_i(t)-y_i(t)$ in the rows
for $i$, keeping \eqref{eq:completion} for offset five. This is exact
at $t_i$. In particular the imputed lower entry also enters the
right-bond term of the third equation. The first two recurrence
rows use no fourth offset. In the argument below $w$ is the
derivative of the modified pair of equations.

We verify the two estimates needed for this substitution. At truth
the weighted bound on $Q_i'$ in Lemma~\ref{lem:complete} gives
$\|N'(t_i)\|_{(i)}\le C\lambda^2 [P*B(D)]_i$. In the symmetric
part of $Q_i'=Q\Omega$ the skew matrix $\Omega$ cancels, leaving
a factor $O(\lambda)$ from $Q-I$. The derivative of the scalar
normalization multiplies a fourth offset of size $O(\lambda^4)$.
Consequently $|\sigma'_j(t_i)|\le C\lambda^3 [P*B(D)]_i$ for the
two relevant indices. In each distant product both offsets are at
least three. Differentiating and summing these products costs at
most $C\lambda^5[P*B(D)]_i$, since the undifferentiated factors
decay as $(C\lambda)^{|\ell-i|-2}$ on the right and
$(C\lambda)^{|\ell-i|}$ on the left, absorbing the weights of the
norm. Solving the system gives the same bound on $|y_i'(t_i)|$
as on $|\sigma_i'(t_i)|$. Even after division by $\lambda^2$ in
the fourth row, the derivative correction therefore satisfies
\eqref{eq:shortslope}.

For uniform smooth extensions use the raw error scale
$\tau_3=1/(\lambda^4\sqrt n)$. Keep the earlier entry cutoffs and
extend $a_j,b_j$ with bounded smooth cutoffs and reciprocal pivots.
The central sum over $i-1\le\ell\le i+3$ in each equation is
$O(\lambda^6)$ at truth by the two exact zero identities, since
each omitted product has total offset at least six. Truncate that
sum smoothly after division by $\lambda^4$, keeping the identity
near its true range. Its first two derivatives in inputs measured
in units of $\lambda^4$ are bounded, by applying the cutoff to
the sum of products of bounded unscaled entries, before any
separate small-scale truncation of those entries. In the normalized
output $y_i(t)/\lambda^2$ this truncated sum has a bounded multiplier.
The $\sigma_j$ terms cost $O(\lambda^4)$ before division by
$\lambda^2$, and the distant sums cost $O(\lambda^8)$ before
division by $\lambda^4$. These last two estimates include derivatives
through order two in $t$ and the data with the spatial bounds of
\eqref{eq:statlocal}, by the same series proof as for
\eqref{eq:completion}. In particular the modified row curvature is
$O(\lambda^2)$, still small enough for both absorptions.
The proof from Lemma~\ref{lem:window} onward applies with $\tau_3$
and $\lambda^2$ in place of the row curvature factor $\lambda^4$.
In the budgets replace $\lambda^4$ by $\lambda^8$.
\end{proof}

\subsection{Information in batches of local expectations}\label{sec:batch}

Fix a nonnegative integer diameter $d$. Before each batch the
procedure chooses a setting, an integer size $m\ge1$ and a product
basis with arbitrary single-site axes. These choices may use
previous reports and independent randomization. The same basis
is used on $m$ fresh copies. For a string of outcomes
$x\in\{-1,1\}^{L+1}$ put
\[
 F(x)=\left(\prod_{i\in A}x_i\right)_{
       \varnothing\ne A\subseteq\{0,\ldots,L\},\ \max A-\min A\le d}.
\]
The only observation from this batch is the sum of $F$ over its
$m$ strings. This vector is equivalent to all empirical marginals
on intervals of length at most $d+1$, by expansion in sign
monomials. We count the vector as one report, irrespective of
its bit length. At $m=1$ its one-site coordinates reveal the
entire string.

\begin{lemma}[Relative entropy of a batch]\label{lem:batch}
Let $P,P'$ be the laws of one outcome string for two models at the
same setting in the same product basis. Suppose their polarizations
at this setting coincide. Write $M,M'$ for the two data matrices,
$\Delta=M-M'$, and $\Pi_d$ for restriction to $|i-j|\le d$.
Let $P^{(m)},P'^{(m)}$ denote the laws of the report from $m$
copies. For each fixed $d$, sufficiently small $\lambda$ and
$\|\Delta\|_F\le c_d$,
\begin{equation}\label{eq:batch-kl}
 D(P^{(m)}\Vert P'^{(m)})\le C_d
    \left(m\|\Pi_d\Delta\|_F^2+\|\Delta\|_F^2\right).
\end{equation}
The constants are independent of $m$, the axes and the chain length.
\end{lemma}

Only the local term in \eqref{eq:batch-kl} grows with the number
of copies in a batch. The other term allows the covariance of the
reported averages to carry information. In Appendix~\ref{app:batch}
we project the one-copy likelihood ratio onto the span of the
recorded monomials and the constant. For the orthogonal remainder
we construct a weighted exchange of two suffixes that preserves
the report. This replaces each such remainder, when a spare copy
is available, by a pair kernel centered in both arguments.
Averaging over pairs then removes the growth with batch size.

\paragraph{Why the batch count enters.}
For a simple illustration, let two signs have probabilities
$(1+txy)/4$ at $(x,y)\in\{-1,1\}^2$ and retain only their
individual sums $S_x,S_y$ in a batch of size $m$. Both means
are constant in $t$. At zero the complete score is
$\sum_{\ell=1}^m x_\ell y_\ell$, of variance $m$.
Conditional on the two sums the sign sequences are independent
and exchangeable, so the report score is $S_xS_y/m$ and its
variance is one. Thus a report can carry information invisible
in the expectations, even when the information per copy vanishes
as the batch grows.

\subsection{A sharp loss for local averages}\label{sec:threshold}

\begin{theorem}[Distance and batch count for alternating bonds]\label{thm:threshold}
Set $r=L$ and take the neighborhood \eqref{eq:per-neighborhood}
of any constant-field, period-two bond reference as in
Theorem~\ref{thm:periodic}. Use the same margins and a fixed
sufficiently small $c_0>0$. Only the reference is required to be
periodic. Define
\begin{equation}\label{eq:two-costs}
 \mathcal N_4=\frac{L\min\{L^2,\lambda^{-8}\}}{\lambda^4\gamma^2}
                  \log(1/\alpha),\qquad
 \mathcal N_3=\frac{L\min\{L^2,\lambda^{-12}\}}{\lambda^4\gamma^2}
                  \log(1/\alpha).
\end{equation}
In the experiment of Section~\ref{sec:batch} with diameter three,
let $N$ count copies and $B_{\rm rep}$ count nonempty batch reports.
There exists a single request fixed before training such that
every procedure succeeding on it with probability at least
$1-\alpha$ throughout the neighborhood satisfies, at the reference,
\begin{equation}\label{eq:threelower}
 \frac{\mathbb E_\circ N}{\mathcal N_3}
       +\frac{\mathbb E_\circ B_{\rm rep}}{\mathcal N_4}\ge c .
\end{equation}
This holds for all $L\ge2$, all sufficiently small $\lambda,\gamma>0$
and all $0<\alpha\le1/3$, with uniform constants.

For each diameter $j\in\{3,4\}$ there is a fixed-budget procedure
for simultaneous prediction using at most $C\mathcal N_j$ copies
and $C_{\rm rep}\log(1/\alpha)$ reports. It uses only the one-site
and pair means of Corollary~\ref{cor:pairs} through distance $j$.
Consequently, for a report budget in the range
\[
 C_{\rm rep}\log(1/\alpha)\le B_{\max}\le c\mathcal N_4/2 ,
\]
the minimax copy orders are $\mathcal N_3$ and $\mathcal N_4$,
respectively, for either fixed or expected costs. The conclusion
also holds if the report budget bounds the expected count uniformly
over the class. With singleton batches, $O(\mathcal N_4)$ copies and
reports suffice even at diameter three.
\end{theorem}

The cost ratio in the regime of few reports is therefore
\[
 \frac{\mathcal N_3}{\mathcal N_4}=
 \begin{cases}
 1 & L\le\lambda^{-4},\\
 L^2\lambda^8 & \lambda^{-4}\le L\le\lambda^{-6},\\
 \lambda^{-4} & L\ge\lambda^{-6}.
 \end{cases}
\]
This example attains the worst relative order allowed by
Proposition~\ref{prop:three} and Theorem~\ref{thm:four}. In particular, for $L\ge\lambda^{-6}$ a
procedure with expected cost $O(\mathcal N_4)$ at diameter three
must use order $\mathcal N_4$ reports in expectation as $\lambda$
tends to zero.

\begin{proof}
Use the request in Lemma~\ref{lem:testing}. Prepare the $+1$
eigenstate of $Y_L$ at the last site and of $Z$ elsewhere, then
measure $(I+Z_L)/2$ at a fixed sufficiently small positive time.
The initial probability derivative reads out $h_L$. We construct
a direction changing $h_L$ in which the leading response of the
third offset cancels against that of the fourth. We then show
that the small response persists over a finite perturbation.
All derivatives below are at the reference unless indicated.

\paragraph{Alternating transfer.}
In an interior row write $a=u_i$, $b=u_{i+1}$, $\Delta=a^2-b^2$,
so the two letters interchange at the next row. We need
\begin{equation}\label{eq:altcoeff}
 \begin{aligned}
 -C_i&=1+2\Delta\lambda^2-4b^2\Delta\lambda^4+O(\lambda^6),\\
 k_i^{(3)}&=-q_0 a^2 b^3\Delta\lambda^5+O(\lambda^7),\\
 k_i^{(4)}&= q_0 a^2 b^2\Delta\lambda^4+O(\lambda^6).
 \end{aligned}
\end{equation}
Here are details of the coefficient calculation. In
\eqref{eq:per-residual} use $s_i=1$, $s_{i+j}=\prod_{\ell=i}^{i+j-1}(-C_\ell)$
and $t_{i+j}=\lambda B_{i+j}s_{i+j}/h$. To evaluate the polar
entries let $V_1=B+B^{\mathsf T}$ and $V_2=-2B^{\mathsf T}B$ with
the matrix $B$ of Section~\ref{sec:periodic}. Set $A_{0,0}=I$,
all inadmissible indices to zero and
$A_{m,k}=V_1 A_{m-1,k-1}+V_2 A_{m-1,k-2}$ for $m>0$.
Then
\[
 [\lambda^k]Q=\sum_{m=0}^k a_m(A_{m,k}-2B A_{m,k-1}).
\]
For clarity the following table gives the coefficients of
$h e_{i,j}/\lambda^j$. In the first two rows the current unknown
is set to zero, with previous coefficients inserted in increasing
degree and the first equation solved before the second.
\[
\begin{array}{c|c|rrr}
 j&\text{current unknown}&0&2&4\\ \hline
 1&[\lambda^k]B_i&a&0&0\\
 2&[\lambda^k](-C_i)&-ab/2&-ab\Delta&2ab^3\Delta\\
 3&\text{none}&0&0&a^2 b^3\Delta\\
 4&\text{none}&0&-a^2 b^2\Delta&\text{unused}
\end{array}
\]
The multipliers of the unknowns in the first two rows are $-1$
and $ab/2$, respectively, directly from \eqref{eq:per-residual}.
Thus the first row gives $B_i=a+O(\lambda^6)$ and the second gives
the asserted transfer. The last rows give \eqref{eq:altcoeff}
by \eqref{eq:allR}. These finite products use only a bounded
neighborhood. Uniform remainders follow from the convergent
expansions of Section~\ref{sec:elimination}.

Multiplication at the two phases gives
$(-C_i)(-C_{i+1})=1+O(\lambda^6)$ in the interior.

\paragraph{Upper bounds and the short-chain regime.}
Theorem~\ref{thm:short} gives the cost $\mathcal N_4$ since
$S_v\asymp L\min\{L^2,\lambda^{-8}\}$ throughout the neighborhood.
One can simulate these reports from complete individual strings
when singleton batches are allowed. For $L\ge\lambda^{-6}$,
Proposition~\ref{prop:three} gives the cost $\mathcal N_3$.
For $L\le\lambda^{-6}$, the two-step product above bounds every
transfer product and its inverse at the reference, including the
bounded number of end rows by \eqref{eq:leading}. Throughout the
neighborhood the change in any log product is bounded by
$C\sqrt L\,c_0/\sqrt{S_*}\le C'$ by \eqref{eq:fourdata}.
Use the entire chain as one root block with the first two equations
of \eqref{eq:rows}, which require only offsets through three.
The root case of \eqref{eq:statdifference}--\eqref{eq:statlog}
then applies directly, with $m=L$, no mass assumption and no pilot.
It gives a constant-confidence error bound $C\tau L^{3/2}$ in
\eqref{eq:statparameters}. Use the same coordinate medians for
higher confidence. In each of these upper bounds choose the
fixed-budget version. One repetition uses at most six pilot
batches and six independent fitting batches, one per basis and
setting in each stage. The single root block needs no pilot.
Thus $O(\log(1/\alpha))$ reports suffice.
When $L\le\lambda^{-4}$ the two costs agree, so the reference
lower bound in Theorem~\ref{thm:four}, applied to the smaller
ball in the proof of Theorem~\ref{thm:periodic}, suffices.

\paragraph{A direction on an arbitrarily long chain.}
Assume $L\ge\lambda^{-4}$. For brevity set
\[
       A_*=\lambda^6/\sqrt L,\qquad
       E_*=\lambda^2(L^{-1}+\lambda^6)/\sqrt L .
\]
Then $E_*\ge\lambda^2 A_*$ and $E_*\le2 A_*$.
A long product of two-step transfers is unnecessary. Set $g_i=1$
on even edges and $g_i=-C_{i-1}$ on odd edges. On the middle
half of the chain $g_i\asymp1$, $|g_{i+1}-g_i|\le C\lambda^2$
and $|g_{i+1}+C_i g_i|\le C\lambda^6$, since the defect vanishes
on even edges and is a two-step product error on odd edges.
Let $w$ be a triangular tent of height one on that half, zero
elsewhere, with $|\nabla w|\le C/L$. Take $d_i=c_L g_i w_i$
with $c_L\asymp L^{-1}$ chosen by \eqref{eq:low-slope}. The identity
\[
 \mathfrak d_i=c_L\big[g_{i+1}(w_{i+1}-w_i)
                    +(g_{i+1}+C_i g_i)w_i\big]
\]
then gives
\[
 \|d\|_\infty\le C/L,\qquad \|d\|_2\le C/\sqrt L,\qquad
 \|\mathfrak d\|_2\le C E_*/\lambda^2,\qquad
 \|\nabla d\|_2\le C\lambda^2/\sqrt L .
\]
Use the path \eqref{eq:fourtrial} with $t$ in place of $\delta$.
Its velocities are uniformly bounded. Write
$R_s=\dot T_s^{\mathsf T}Q_s-Q_s^{\mathsf T}\dot T_s$ and $R=R_0$.

\paragraph{Cancellation in the observed entries.}
Write $R^{[j]}$ for the vector of upper entries at offset $j$ and
$F_i=a^2b^2\Delta d_i/h$ with the phase at $i$.
The continuation error and the change of setting in the proof of
\eqref{eq:common} each cost $O(\lambda^2\|\mathfrak d\|_2)=O(E_*)$
in Frobenius norm. Hence
\[
 \begin{aligned}
 R^{[3]}_i&=\lambda^7 u_{i+1}F_i+O_2(E_*),\\
 R^{[4]}_i&=-\lambda^6 F_i+O_2(E_*),\qquad
 \|R\|_F\le C A_* ,
 \end{aligned}
\]
where $O_2$ bounds the vector norm. For the last bound the
continuation terms at offsets five through seven use
$k_i^{(j)}=O(\lambda^j)$ in the interior from
Section~\ref{sec:periodic}. For $j\ge8$ sum the geometric
bound $C^j\lambda^{j-2}$. The first two offsets consist solely of
continuation errors. Also $F_{i-1}=-F_i+O_2(\lambda^2/\sqrt L)$.

Put $K=B^{\mathsf T}-B$ and $V=B+B^{\mathsf T}$. Then
$Q=I+\lambda K+O_{\op}(\lambda^2)$ and
$Q^{\mathsf T}T_0=h(I-\lambda V)+O_{\op}(\lambda^2)$.
The differentiated polar equation of Lemma~\ref{lem:complete}
therefore gives
\begin{equation}\label{eq:altdiff}
 -4h\dot Q=2R+\lambda\{(2K+V)R+RV\}
                          +O_F(\lambda^2\|R\|_F).
\end{equation}
At $(i,i+3)$ the three leading terms on the right, in units
of $\lambda^7 u_{i+1} F_i$, have coefficients $2,-1,-1$.
Indeed the fourth offsets enter at $(i-1,i+3)$ and $(i,i+4)$.
At $(i+3,i)$ the coefficients are $-2,3,-1$. Both sums vanish.
At offsets zero through two a fourth offset cannot enter with
one shift. A third offset reaches the second only with a factor
$\lambda$, at cost $O(\lambda^8/\sqrt L+\lambda E_*)$.
Thus all entries through separation three together have Frobenius
norm $O(E_*)$, since $\lambda^2 A_*\le E_*$.

For setting one, $R_1-R$ already has this bound. In the differentiated
polar equation the changes in $Q$ and $Q^{\mathsf T}T$ have entries
bounded by $C(C\lambda)^{i+j}$ at $(i,j)$ by the root path expansion
of Section~\ref{sec:common}. To make the localization explicit,
expand the inverse Sylvester map at the diagonal of $T_s$ through
first order in $\lambda$. Its zeroth term divides entrywise by
$a_i+a_j$, and its first term uses just one nearest-neighbor shift
with the same divisions. Multiplication by $Q_s$ also moves at most
one step at this order. These operators coincide in the two settings
on entries supported away from the root by at least three sites,
since the first-order polar coefficients depend only on incident
fields and bonds. The remainders have Frobenius operator norm
$O(\lambda^2)$ by a Neumann series. In the first three rows or
columns the continuation part of $R$ vanishes by \eqref{eq:allR}
and the support of $d$. This proves
\begin{equation}\label{eq:altderivative}
         \max_s\|\Pi_3\dot M_s(0)\|_F\le C E_* .
\end{equation}

\paragraph{Finite changes with uniform constants.}
We show that on the path, uniformly for $0\le t\le c$,
\begin{equation}\label{eq:finitechange}
 \|M_s(t)-M_s(0)\|_F\le Ct A_*,\qquad
 \|\Pi_3(M_s(t)-M_s(0))\|_F\le Ct E_* .
\end{equation}
The first bound follows from \eqref{eq:low-polar} and
$\|R_s\|_F\le C A_*$. A generic quadratic remainder in $t$ with
coefficient $A_*$ would be too large for the second bound.

Fix either setting, suppress $s$ and put
$P=Q^{\mathsf T}T$, $F_*=\operatorname{diag}(f_i)$,
$D_t=I+tF_*$ and $\Omega=Q^{\mathsf T}\dot Q$.
The bond formula in \eqref{eq:fourtrial} gives
\[
 H_t=Q^{\mathsf T}T(t)=P D_t+tZ,\qquad \|Z\|_{\op}\le C\lambda/L .
\]
Indeed $\dot T-T F_*$ has zero diagonal since $f_0=0$, and its
subdiagonal is $-\lambda B_i h_{i+1}(f_{i+1}-f_i)$.
Geometric decay of $P$ and $|f_i-f_j|\le C|i-j|/L$ give
$\|[F_*,P]\|_{\op}\le C\lambda/L$. Also
$\|[F_*,R_s]\|_F\le C E_*$. For offsets at most seven this costs
$C A_*/L$. On offset $j\ge8$ use the bound $(C\lambda)^j$
for each residual entry from the bounded velocities and polar
decay. Multiplication by $Cj/L$ and summation of the band norms
cost at most
\[
 \frac C{\sqrt L}\sum_{j\ge8}j(C\lambda)^j
 \le C'\lambda^8/\sqrt L\le C'E_* .
\]
Commuting $F_*$ through $P\Omega+\Omega P=-R_s$ thus gives
$\|[F_*,\Omega]\|_F\le C E_*$ since $\|\Omega\|_F\le C A_*$
and the Sylvester inverse is uniformly bounded.

Set $U=Q^{\mathsf T}Q(t)-I$. Polar symmetry and
$U+U^{\mathsf T}=-U^{\mathsf T}U$ give the exact equation
\[
 H_t^{\mathsf T} U+U H_t=-tR_s-U^{\mathsf T}U H_t .
\]
The last term costs $Ct^2 A_*^2\le Ct^2 E_*$ by the first estimate
in \eqref{eq:finitechange}. Inserting $W=t\Omega D_t^{-1}$ into
the linear part gives
\[
 H_t^{\mathsf T}W+W H_t+tR_s=
 t[D_t,P\Omega]D_t^{-1}+t\Omega D_t^{-1}[P,D_t]+t(Z^{\mathsf T} W+W Z).
\]
The right side is $O_F(t^2 E_*)$. Indeed
$\|[F_*,P\Omega]\|_F\le C(E_*+\lambda A_*/L)$, and the other
terms cost $O_F(t^2\lambda A_*/L)$. Here $A_*/L\le E_*$.
The inverse of the linear part is uniformly bounded by a Neumann
series around the Sylvester map for $P$, since
$H_t=P+O_{\op}(t)$ and $P$ is uniformly positive.
Hence
\[
       Q(t)-Q=t\dot Q D_t^{-1}+O_F(t^2 E_*).
\]
Right multiplication by a bounded diagonal preserves the short-band
estimate \eqref{eq:altderivative}. This proves \eqref{eq:finitechange}.

\paragraph{Testing with adaptive reports.}
Choose $t=C_T\gamma$ as in Lemma~\ref{lem:testing}. The first
estimate in \eqref{eq:finitechange} keeps the alternative inside
\eqref{eq:per-neighborhood} for uniformly small $\gamma$, since
$A_*=\lambda^2/\sqrt{S_*}$ here. The specified probabilities
differ by more than $2\gamma$. For any design of a batch of size
$m$, Lemma~\ref{lem:batch} bounds the relative entropy of its
report, from the reference to the alternative, by
$C\gamma^2(m E_*^2+A_*^2)$.

For finite $\mathbb E_\circ N$, truncate before the first batch
that would exceed $\lfloor12\mathbb E_\circ N\rfloor$ total copies
and declare the alternative on timeout. The binary testing bound
in the proof of Lemma~\ref{lem:testing} still applies. The
probability of declaring the reference is at least
$1-\alpha-1/12$ there and at most $\alpha$ under the alternative.
Conditional on a history the rule for selecting the next design
is the same under both models, so the relative entropy chain
rule gives
\[
 c\log(1/\alpha)\le C\gamma^2
   \big(E_*^2\mathbb E_\circ N+A_*^2\mathbb E_\circ B_{\rm rep}\big).
\]
Here one may include the random seed and pad a stopped transcript
with deterministic empty reports. The truncated counts are bounded
by the original ones. Since
$\mathcal N_3\asymp\log(1/\alpha)/(\gamma^2 E_*^2)$ and
$\mathcal N_4=\log(1/\alpha)/(\gamma^2 A_*^2)$, this proves
\eqref{eq:threelower}. The case of infinite expected cost is immediate.
\end{proof}

\begin{example}[Three spins]\label{ex:threespins}
Already for $r=L=2$, diameter one can cost a factor $\lambda^{-2}$
relative to diameter two. Take $h_i=p_i=3/2$ and $q_s=1/2$ at
the reference, and the neighborhood \eqref{eq:ball}. With a budget
of $O(\log(1/\alpha))$ reports with a sufficiently large constant,
the optimal copy orders for diameters one and two are respectively
\[
 \frac{\log(1/\alpha)}{\lambda^6\gamma^2}
 \qquad\text{and}\qquad
 \frac{\log(1/\alpha)}{\lambda^4\gamma^2}.
\]
Indeed vary $h_2$ by $t$ and take $p_1(t)=u_1(h_1+h_2+t)$,
leaving everything else fixed. All bond ratios in both settings
are unchanged. By \eqref{eq:bands} and uniform differentiation
of the fixed-size series on a small interval in $t$,
$\|\Pi_1(M_s(t)-M_s(0))\|_F\le Ct\lambda^3$ and
$\|M_s(t)-M_s(0)\|_F\le Ct\lambda^2$. Taking $t=C_T\gamma$
as above gives an alternative in the ball. The same batch
testing argument yields
\[
 \gamma^2(\lambda^6\mathbb E_\circ N+
            \lambda^4\mathbb E_\circ B_{\rm rep})\ge c\log(1/\alpha).
\]
For the indicated budget this gives the first lower bound.
For the matching upper bound, in each setting fill the two missing
entries by orthogonality,
\[
 M_{02}=-\frac{M_{00}M_{10}+M_{01}M_{11}}{M_{12}},\qquad
 M_{20}=-\frac{M_{00}M_{01}+M_{10}M_{11}}{M_{21}}.
\]
Both denominators have size comparable to $\lambda$. At input
error $\epsilon\le c\lambda$ the completed error is $O(\epsilon/\lambda)$,
by subtracting the true identities. The fixed-length sweep and
root solve cost at most $C\lambda^{-2}$ more in error amplification
near the true rescaled entries. Thus $\epsilon=c_T\lambda^3\gamma$
suffices, by Section~\ref{sec:statistics}. Bounded observations in
a fixed number of groups achieve this precision with the stated
cost by independent repetitions and medians. At diameter two the
full matrix is available by Corollary~\ref{cor:pairs}, and
Theorem~\ref{thm:four} applies with $S_v\asymp1$.
\end{example}

\section{Finite checks and discussion}\label{sec:discussion}

\subsection{Checks on the inverse and the lower bound}

The supplementary script \texttt{RD04\_Verification\_v7.py} implements
finite tests of the formulas. All random examples use simulated data.
The checks are independent of the asymptotic proofs above.

\paragraph{Recurrences.}
For chains of up to $1024$ bonds we computed both polar factors by
singular value decomposition. In the noiseless examples the largest
absolute discrepancy in the bond, field and third-offset equations
was below $5.1\cdot10^{-11}$. The maximum absolute parameter error
after fitting the block ratios was below $2.7\cdot10^{-8}$. For the
coefficient in \eqref{eq:transfer2}, the script eliminates the two
unknown higher-order coefficients by symbolic orthogonality and also
solves the uneliminated two-band linear system separately on each
suffix. For three profiles of $29$ sites, including a field sequence
with $\beta_i=1$, the maximum of
$|\lambda^{-2}\log(-C_i)-H_i|$ over interior rows was below $5.8\cdot10^{-5}$ at $\lambda=0.01$. For successive halvings
from $0.08$ to $0.01$ the ratios of these maximum errors ranged from
$0.2499$ to $0.2508$.

\paragraph{Checks for arbitrary-distance estimates.}
The same script uses exact rational arithmetic to differentiate the
shortest-path rows and to check the fifth-difference identity in
\eqref{eq:fifth}. On a 15-site example it forms the two blocks
of \eqref{eq:jet-block} directly, compares them with the
right-hand expression, and solves the restricted linear system
\eqref{eq:jet-high}. It also tests the positive real recurrence
\eqref{eq:alldifference} on intervals starting at and away from the
root, including the left-end correction. An independent dense
suffix solve checks the recurrence on $2{,}499$ intervals of chains
with two to eight bonds. The additional scripts in the source archive
check the moment cancellations, the polar expansion and the alternating
example up to $746{,}496$ bonds. For the latter, the degree-$60$
binomial truncation uses repeated interior columns up to a shift by
two sites. We treat the open ends separately and run the backward
elimination along the full chain. The analytical bounds give
uniformity in length.

\paragraph{Two-spin inversion.}
We formed the full $64\times64$ density matrices of a six-spin
example with $\lambda=0.092$, $q_0=0.43$ and $q_1=0.58$.
Using the spin operators in these states, we computed only the means
in Corollary~\ref{cor:pairs}. Recursive determinant inversion
recovered all entries of both matrices $M_s$ with maximum absolute
error below $2\cdot10^{-15}$ in the reference run. This test uses
exact expectations up to floating-point rounding.

\paragraph{Full residuals.}
For the trial in \eqref{eq:fourtrial} use the block weights $m^2$ on
$\phi^I$ before normalization. These weights have the same order as
$b_I/e_I$ for $m\ge2$, since $b_I\asymp m$ and $e_I\asymp1/m$.
Table~\ref{tab:trial} reports the residuals of the complete matrices,
with $\delta=0.005$, $\lambda=0.08$ and $q_0=q_1=1/2$.
The first two profiles have independently drawn fields and bonds in
$[1.11,1.89]$. The third has fields alternating between $1.95$ and
$1.05$ and bonds drawn in $[1.7,1.93]$. In the last two cases the
target is strictly inside the chain. Thus the test includes the
residuals crossing the target and the rows to its right.

\begin{table}[htbp]
\centering
\caption{Full residuals $B_s=\sqrt{S_v}\,\|\mathcal R_s(T'_s)\|_F/
(\delta\lambda^2)$ for the two settings. Block lengths are listed
from the root to the target.}\label{tab:trial}
\begin{tabular}{rrlrr}
\toprule
$L$ & $r$ & Block lengths & $B_0$ & $B_1$\\
\midrule
29  & 29  & 29        & 0.307 & 0.293\\
71  & 45  & 45        & 0.355 & 0.353\\
820 & 740 & 78, 328, 334 & 2.544 & 2.544\\
\bottomrule
\end{tabular}
\end{table}

\subsection{A finite-sample diagnostic}

We also simulated joint Pauli outcomes on a chain of $18$ bonds at
$\lambda=0.08$, $q_s=1/2$, with $u_i=0.48$ and fields $1.64$ on
$\{3,4,9,14\}$ and $1.31$ elsewhere. Consider a group of $m$ disjoint
words $\mathrm i c_{2a_j}c_{2b_j+1}$, and define
$G_{jk}=(M_s)_{a_j b_k}$. Wick's rule gives the product moment on any
subset $A$ as the principal minor $\det G_{A,A}$. Expanding the joint
spectral projection therefore gives the sign distribution
\[
 \Pr(Z=z)=2^{-m}\det(I+\operatorname{diag}(z)G),
 \qquad z\in\{-1,1\}^m.
\]
We drew multinomial counts for each pattern and used independent data
for the pilot and the fit. For $J=3$ the eight signed offsets
from $-4$ to $3$ and the five starting residues give $40$ pattern
batches per setting in each stage. The pilot uses setting zero
and the fit uses both settings. Thus $n$ in Table~\ref{tab:pauli}
is the number per pattern batch. The $40$ pilot and $80$ fitting
batches use $120n$ copies in total.

\begin{table}[htbp]
\centering
\caption{Endpoint log-field errors over 160 independent trials per
budget. The root mean square includes fallback estimates.}
\label{tab:pauli}
\begin{tabular}{rrr}
\toprule
Copies per group $n$ & RMS of $\log(\widehat h_L/h_L)$ & Fallbacks\\
\midrule
$10^{11}$ & 0.3003 & 47\\
$10^{13}$ & 0.1518 & 0\\
$4\cdot10^{13}$ & 0.0882 & 0\\
\bottomrule
\end{tabular}
\end{table}

This simulation uses the direct strings of Section~\ref{sec:statistics}.
The diagnostic uses the unregularized local equations, clips the
estimated fields to $[1,2]$ and returns $1.5$ if a block ratio is
nonpositive. It tests sensitivity to sampling error and correlations
within a measurement pattern. It omits the global smooth extensions
and stopping rule, and measures field error only. The large sample
sizes illustrate why asymptotic orders alone cannot certify a useful
experimental budget.

\paragraph{Additional tests of the statistical arguments.}
The source archive includes separate checks of the pilot comparison,
stopping on synthetic pilot distributions, and the block fits and
their derivatives. In small physical instances we also construct
the entire spin density matrices in both settings and compare
their relative entropy with \eqref{eq:low-entropy}. These diagnostics
test different steps of the proof. None gives a numerical value for
the universal sample-size constant.

\paragraph{Checks on the separation threshold.}
The supplementary script \texttt{period\_drift.py} verifies
\eqref{eq:altcoeff} by exact polynomial arithmetic and separately
differentiates the polar series at the alternating profile. Both
orientations through offset three vanish through degree seven for
the interior test direction. In \texttt{range\_four.py} and
\texttt{range\_three.py} all entries beyond the allowed offsets
are masked during reconstruction. The first compares 138 completed
entries against their full-matrix values and 246 row derivatives
against finite differences. The second checks 243 rows, including
both boundary cases.

The script \texttt{upper\_stress.py} recomputes candidate intervals,
stops on the estimated sum of cubes and solves the nonlinear
equation on fresh synthetic data. It uses Gaussian perturbations
of the pair means, checks pivots and brackets a root. This is a
diagnostic for the fitting procedure. It does not sample the full
spin law or certify that the root is the least one.
The script \texttt{score\_stress.py} enumerates correlated reports
on short chains, checks the two-copy representation and compares
the exact relative entropy with the two terms of the bound.
For five spins in two settings, \texttt{sparse\_histories.py}
checks the Taylor coefficients in Step~2 of Appendix~\ref{app:batch}
for every pair of partial histories with fixed mixed axes.
In a separate three-sign example with conditional dependence,
\texttt{batch\_projection.py} uses exact rational arithmetic to
check the likelihood expansion in Appendix~\ref{app:batch} on
every report value for batch sizes one through eight.
Finally \texttt{chain\_stress.py} uses quadrature with tridiagonal
solves to check both the derivative and a finite perturbation on
open chains, including the controlled end. The finite tests do
not determine uniform constants in the theorems.

\subsection{Scope and open questions}

Exact identification and statistical precision use different features of
the data. The control, the diagonal and one adjacent band
identify the parameters throughout the box. Further offsets can improve the precision of
transporting this calibration to a remote target. The cost depends on
the locations at which the relative field scale is constrained.
Even with constant fields, periodic bonds can supply such constraints.
The local minimax comparisons allow the alternatives to leave the
periodic family. A known parametric form of the entire chain would
change the estimation problem.

The separation threshold depends on how records are stored.
Theorem~\ref{thm:threshold} shows that on long alternating chains
one must either pay for the decreased sensitivity of the short
marginals or retain many reports. In particular a batch of size
one gives the full string of individual outcomes. The theorem
gives the orders of the two endpoint strategies. It leaves open
the optimal constants when the report budget is a fixed fraction
of the full-information copy count. The worst relative costs at
diameters one and two over the entire family of neighborhoods are
also open.

A further question concerns the source. Unknown mode-dependent
polarizations can change the conditioning of the stationary equations.
The common value in each setting is used both in the polar-factor
identity and in the relative-entropy calculation. Extending the distance
law to more general stationary states requires an analysis of these
additional parameters. The present results also presume known physical
sites and a calibrated local field. Combining uncertainty in the sites
with uncertainty in the calibration is a separate prediction problem.

\paragraph{Parameter recovery on the prefix.}
With the same model and neighborhood as in Theorem~\ref{thm:four},
the cost in \eqref{eq:confidence} also suffices to estimate all
$h_i$ for $i\le r$ and $p_i$ for $i<r$ simultaneously to maximum
absolute error $\gamma$, by \eqref{eq:fixedtail} and the coordinate
medians. This order is necessary even for $h_r$ alone. In the same
two-model construction take $\delta=3\gamma$ and decide by which
of the two fields is nearer. The testing argument for
\eqref{eq:low-testing} then applies verbatim. In particular $r=L$
gives recovery of the entire parameter vector $(h,p)$.

\paragraph{Author contributions and use of AI.}
Yangcheng Li formulated the research question within the
\emph{Relational Dynamics} project and directed the investigation.
OpenAI ChatGPT assisted with literature searches and comparisons,
the development and checking of proofs and examples, the writing
and execution of verification code, and the drafting and revision
of the manuscript.

\appendix
\section{Sharp stability of the pilot statistic}\label{app:sharp}

For the energy with both endpoint penalties the optimal constant
in \eqref{eq:pilotlip}, over arbitrary arrays and all lengths, is
$6^{-3/4}$. We first prove the sharp discrete interpolation inequality
\begin{equation}\label{eq:sharpGN}
 \|d\|_4^4\le\tfrac12\|\nabla d\|_2^2\|d\|_1^2
\end{equation}
for zero-extended finite sequences. A single occupied site gives
equality. By taking absolute values and normalizing we may assume
$d\ge0$, $\sum d_i=1$. Write $E=\|\nabla d\|_2^2$ and $M=\max_i d_i$.

If $M\ge2/3$, put $t=1-M$. In
$E/2=\sum d_i^2-\sum d_i d_{i+1}$, deleting one maximal site
leaves a nonnegative quadratic form on the other sites. Its two
incident products sum to at most $Mt$, so $E/2\ge M^2-Mt$.
Also $\sum d_i^4\le M^4+t^4$ and
\[
 M^2-Mt-M^4-t^4=t\big((1-2t)^2-2t^3\big)\ge0
 \qquad(0\le t\le1/3).
\]

Suppose $M\le2/3$. Let $f$ interpolate the sequence linearly on unit
intervals. Then $\int f=1$ and $\int |f'|^2=E$. Change variables to
$y=\int_{-\infty}^x f$ and set $g(y)=f(x)^{3/2}$. Intervals on which
$f=0$ collapse to points at which $g=0$. On the finitely many positive
pieces the change of variables gives
\[
 \int_0^1 g^2\,dy=\int_{\mathbb R} f^4\,dx,\qquad
 \int_0^1 |g'|^2\,dy=\tfrac94 E .
\]
The pieces join continuously with square-integrable derivative, so
$g\in H^1_0(0,1)$. The Dirichlet Poincar\'e inequality gives
$\int f^4\le9E/(4\pi^2)$. For an edge with endpoint values $a,b$,
\[
 \tfrac12(a^4+b^4)-\int_0^1((1-s)a+sb)^4\,ds
 =(a-b)^2(3a^2+4ab+3b^2)/10 .
\]
The last quadratic is at most $23/9$ before division by ten, by
convexity on $0\le a,b\le2/3$, $a+b\le1$ (the maximum is at
$(2/3,1/3)$ or its reverse). Summing gives
$\sum d_i^4\le(9/(4\pi^2)+23/90)E<E/2$. This proves \eqref{eq:sharpGN}.

\paragraph{Optimal constant.}
Repeat the derivative argument in Section~\ref{sec:geometry} with
$\|d\|_1=1$, $X=\|\nabla d\|_2^2$ and $Y=\|wd\|_2^2$. By
\eqref{eq:sharpGN} the coefficient of $\|z\|_4$ is at most
\[
 2^{-5/4}\frac{X^{1/4}Y^{1/2}}{(X+Y)^{3/4}}\le6^{-3/4}.
\]
The maximum occurs at $Y=2X$. For $r=1$ the derivative of
$(2+v^2)^{1/4}$ at $v=2$ attains this value.

\paragraph{The exponent on physical profiles.}
The one-site extremizer above is for unrestricted potentials.
The failure of a uniform $\ell^p$ bound for $p>4$, however,
already occurs for the two measured offsets. Fix a sufficiently
small $\lambda$, put $L=r+2$ and compare fields
$h_i=h_*+(-1)^ia$ and $h_i=h_*$, both with $p_i=h_*=3/2$
and $q_s=1/2$. Denote their potentials by $v(a)$ and $v(0)$.
Both have $u_i=1/2$ and obey \eqref{eq:assumption}. The middle half
of the homogeneous prefix has $v_i(0)\le C e^{-cr}$ by
\eqref{eq:freeze} and \eqref{eq:low-frozen}. A tent there gives
$S(v(0))\ge c r^3$.

Take $a=M_0/(\lambda r)$ with $M_0$ fixed and $r$ large enough to
stay in the interior. Here $|\nu_i|=2h_*a/(h_*^2-a^2)$ throughout
the prefix. Keeping only the third offset and applying
\eqref{eq:compare} gives $S(v(a))\le C r^3/M_0^2$.
For large fixed $M_0$ the two inverse fourth roots therefore differ
by at least $c' r^{-3/4}$. On the other hand, the uniform polar
series and \eqref{eq:statlocal} give
$\|v(a)-v(0)\|_p\le C_\lambda a r^{1/p}$, since each raw entry
changes by $O(a)$. This is $o(r^{-3/4})$ for every $p>4$.
Thus the exponent in \eqref{eq:pilotlip} is sharp even in this
physical family. We make no claim about the optimal constant on
that restricted set.

\section{Information in a single batch}\label{app:batch}

We prove Lemma~\ref{lem:batch} for the observation rule in
Section~\ref{sec:batch}. The two single-copy laws have the same
polarization at the chosen setting. The argument applies separately
in either setting, even if the polarizations of the two settings differ.

\begin{proof}
\textbf{Step 1. Two one-copy estimates.}
Write $p=P'$ for the reference law in this proof. All norms of
functions below use $p$ or its indicated product. Decompose
\[
             \frac{P}{p}-1=g+h,\qquad
 g\in\mathcal V,\quad h\perp\mathcal V,\quad
 \mathcal V=\operatorname{span}\{1,F_A\}.
\]
Both functions have mean zero. We claim
\begin{equation}\label{eq:projchi}
 \|g\|_2\le C_d\|\Pi_d\Delta\|_F,\qquad
 \|g\|_2^2+\|h\|_2^2=\chi^2(P\Vert p)\le C\|\Delta\|_F^2 .
\end{equation}
Here $\chi^2(P\Vert p)=\sum_x P(x)^2/p(x)-1$.
For the second inequality put $l=L+1$. Use the auxiliary family
$\rho_u(Q)$ in \eqref{eq:state} at any $|u|<1$ with polar
factor $Q$. For $|u|,|v|<1$ we have
\[
 \Tr(\rho_u(Q)\rho_v(Q'))=2^{-l}\det(I+uvQ^{\mathsf T}Q').
\]
Indeed rotate the odd Majoranas alone, writing the product factors
as $(I+u\,\mathrm i c_{2i}\sum_j Q_{ij}c_{2j+1})/2$.
The normalized exponential of $\operatorname{arctanh}(u)\sum_i D_i$
is unchanged by this representation because the sum of the bilinears
is unchanged. The coefficients of ordered
Majorana products with $k$ indices of each parity are signed
minors times $2^{-l}u^k$, with phases independent of $Q$.
Trace orthogonality and Cauchy--Binet give the formula.
For the common $q$, the square of the first state is
$((1+q^2)/2)^l\rho_{2q/(1+q^2)}(Q)$ and the inverse of the
second is $(4/(1-q^2))^l\rho_{-q}(Q')$.
Writing $a=2q^2/(1-q^2)$ and $O=Q^{\mathsf T}Q'$ gives
\[
 1+\chi^2(P\Vert p)\le\Tr(\rho^2(\rho')^{-1})
 =\det(I+a(I-O))\le
 \exp\big(a(1+a)\|I-O\|_F^2/2\big).
\]
For the first bound use Hilbert--Schmidt Cauchy--Schwarz on each
effect $E_x$ to get $P(x)^2\le p(x)\Tr(E_x\rho(\rho')^{-1}\rho)$.
For the last, square the determinant using its transpose. The
product matrix is $I+a(1+a)(I-O)^{\mathsf T}(I-O)$. Since
$q\|I-O\|_F=\|\Delta\|_F$, we obtain
\[
 \chi^2(P\Vert p)\le
 \exp\left(\frac{1+q^2}{(1-q^2)^2}\|\Delta\|_F^2\right)-1
 \le C\|\Delta\|_F^2
\]
uniformly for $0.4\le q\le0.6$ and $\|\Delta\|_F\le c_d$.

For the local estimate put $\Sigma=\operatorname{Cov}_p(F)$ and
$\delta\mu=\mathbb E_P F-\mathbb E_p F$. The distinct sign
monomials including $1$ are linearly independent on the full
cube, and $p$ has full support. Thus $\Sigma$ is invertible.
The normal equations for the projection onto centered monomials
give $\|g\|_2^2=\delta\mu^{\mathsf T}\Sigma^{-1}\delta\mu$.
Uniformly over the axes,
\begin{equation}\label{eq:batch-cov}
      \Sigma\succeq c_d I,\qquad
      \|\delta\mu\|_2\le C_d\|\Pi_d\Delta\|_F.
\end{equation}
Expand the measured products in Pauli words. Odd numbers of $Y,Z$
factors give zero mean by parity. For an even word the Majorana
representation stays inside its interval. Wick's rule gives zero
or a signed minor of $M$ there. Bounded overlap and subtraction of
the determinants give the second bound. At zero coupling, products
of centered signs are orthogonal with variances bounded below in
terms of $d$. The change of basis from centered local monomials
to products of centered signs and its inverse have bounded absolute
row and column sums, since only subsets and supersets of diameter
at most $d$ occur. Thus $\Sigma$ is uniformly positive at zero.
The continuity estimate below shows that its perturbation has
absolute row sums $O_d(\lambda)$.

\paragraph{Step 2. Conditional probabilities for arbitrary product axes.}
An observation at a site specifies one of its signs or leaves it
unobserved. Conditional on any observations strictly before $j$,
both signs at $j$ have probability at least a fixed $c>0$.
Moreover, if two such histories coincide on the last $s-1$ sites,
including which sites they observe, their conditional probabilities
of a given sign at $j$ differ by at most
\begin{equation}\label{eq:memory}
                        C\lambda \rho_0^{s-1},\qquad
                 s\ge1,\quad 0<\rho_0<1 .
\end{equation}
We include the proof because an absolute bound for correlations
would give little control after conditioning on rare histories.

Replace the bond parameters $\lambda p_i$ by independent complex
variables $z_i$. On a sufficiently small fixed polydisc the
resolvent expansion of Section~\ref{sec:elimination} still holds
with transpose in the analytic continuation. Its paths give
uniformly bounded absolute row sums of $Q$. For a pattern of
observations divide its joint probability by that at zero bonds
and denote the resulting analytic function by $Z$. If an edge is
set to zero the two sides factor, since $Q$ splits into blocks
and each Majorana bilinear within a block acts on that block alone.
On an interval of $l'$ sites, $|Z|\le C^{l'}$ on the polydisc.
Indeed the rotated product formula in Step 1 has bounded operator
norm per factor, the trace costs at most $2^{l'}$, and the
denominator is at least $(0.2)^{l'}$.

Group the Taylor series by the exact support of its edge powers.
The components of a support give disjoint site intervals $[a,b]$,
$b>a$, and their contributions multiply by the preceding
factorization. The weight $w_{ab}$ of one interval sums all
monomials using each of its $b-a$ edges at least once.
Take a fixed radius $R$ inside the polydisc. Cauchy's coefficient
bound on $k+1$ sites and a geometric sum for each of the $k=b-a$
edges give, for $z_*=\max_i|z_i|$ sufficiently small,
\[
 |w_{ab}|\le C^{k+1}
      \left(\frac{z_*}{R-z_*}\right)^k\le(C' z_*)^k .
\]
Increase $C$ to absorb $C'$.
Thus $Z$ is the sum of products of weights over all disjoint
interval families, including the empty family.

For a subinterval $[a,b]$ use $Z_{a,b}$ for the same sum there,
with empty intervals assigned one. The recursion
\[
 Z_{a,b}=Z_{a,b-1}+\sum_{t=a}^{b-1} Z_{a,t-1} w_{tb}
\]
gives $|Z_{a,b}/Z_{a,b-1}-1|\le 1/2$ by induction, since the
sum of the absolute ratios is at most
$\sum_{j\ge1}(2Cz_*)^j$. The reverse ratios obtained by removing
the left end obey the same estimate. Divide the full sum by
$Z_{0,j-1}Z_{j+1,L}$. The result is $1+O(z_*)$, since an interval
containing $j$ of edge length $k$ costs at most $(2Cz_*)^k$
and there are at most $k+1$ choices. This denominator is unchanged
by marking $j$. Hence the logarithm of the ratio of the two
normalized sums, with and without that mark, is uniformly analytic
and bounded near zero. For a history $A$ and a mark $e$ at $j$,
the conditional probability is the zero-bond probability of $e$
times $Z(A\cup\{e\})/Z(A)$. The former is at least $1/5$.
The latter is $1+O(z_*)$, uniformly even when $A$ is rare.

In the formal expansion of $\log Z$ only connected edge supports
can occur, by setting all other variables to zero and factoring.
For the log ratio only intervals containing $j$ survive. After
$z_i=\lambda p_i$ the coefficients of degrees below $s$ therefore
agree for the two histories. Indeed an interval reaching a
disagreement must cross at least $s$ edges, including unobserved
sites along the way. Since $p_i\le2$, the log ratios are bounded
on a common scalar disc $|\lambda|\le r_0$. Cauchy's estimate for
their difference gives a bound $C(\lambda/r_0)^s$ for
$0<\lambda\le r_0/2$. Exponentiating proves \eqref{eq:memory}
with $\rho_0=1/2$.

For overlapping windows of bounded size, moments differ from their
zero-coupling values by $O_d(\lambda)$. For disjoint windows separated by $g'$
intervening sites, expose the second window successively with and
without the first one observed. By \eqref{eq:memory} their covariance
for bounded monomials is $O_d(\lambda\rho_0^{g'})$. Summing over
windows completes \eqref{eq:batch-cov}.

\paragraph{Step 3. A two-copy representation with bounded norm.}
For independent strings $X,Y$ with law $p$, we claim that every
$h\perp\mathcal V$ admits a symmetric kernel $K$ with
\begin{equation}\label{eq:kernel}
 \mathbb E[K\mid F(X)+F(Y)]=0,\qquad
 \mathbb E[K\mid X]=h(X),\qquad \|K\|_2\le C_d\|h\|_2 .
\end{equation}
The primitive swap of suffixes at a common separator is a familiar
move for tables with fixed marginals \cite{Dobra}. Here we need a
norm bound uniform in the number of separators, for a law that
need not be Markov.

Let $\mathcal F_j$ be the prefix through $j$, starting with the
trivial $\mathcal F_{-1}$. Decompose $h=\sum_j u_j$ into its
martingale differences. Write a string as $(a,b,e,z)$, with $e$
at $j$, $b$ the preceding $\min(d,j)$ signs, $a$ the earlier
prefix and $z$ the remaining suffix. Put
$\ell_j=\mathbb E[u_j\mid b,e]$. It has mean zero given $b$.
Since $\ell_j\in\mathcal V$ and $h\perp\mathcal V$,
\[
  \|\ell_j\|_2^2=-\sum_{i<j}\mathbb E[u_i\ell_j].
\]
The sup norm of $\ell_j$ is at most $C_d\|\ell_j\|_2$, since each
configuration of $(b,e)$ has probability bounded below. Given
$\mathcal F_i$ and $b$, the distribution of $e$ differs from that
given just $b$ by at most $C\lambda\rho_0^{j-i-1}$ per sign,
by \eqref{eq:memory}. In fact the two patterns agree at all
sites strictly between $i$ and $j$, including any unobserved
sites. Since $\mathbb E[\ell_j\mid b]=0$, conditioning each
summand on $(\mathcal F_i,b)$ and then summing gives
\begin{equation}\label{eq:localerror}
 \|\ell_j\|_2\le C_d\lambda\sum_{i<j}\rho_0^{j-i-1}\|u_i\|_2,\qquad
 \sum_j\|\ell_j\|_2^2\le C_d\lambda^2\|h\|_2^2 .
\end{equation}

For fixed $b$ define
\[
 \phi_j(a,b,e)=\frac{p(e\mid a,b)}{p(e\mid b)}u_j(a,b,e)-\ell_j(b,e).
\]
This is centered separately under $p(a\mid b)$ and $p(e\mid b)$,
by the definitions of $\ell_j$ and $u_j$. Define the ratio
\[
 R_{j,k}(X)=
 \frac{p(X_{j:k}\mid b)}{p(X_{j:k}\mid a,b)},\qquad j\le k\le L .
\]
It is the conditional expectation of $R_{j,L}$ given $\mathcal F_k$.
At each site $t\ge j$ the log of the single-sign ratio is bounded
in absolute value by $C\lambda\rho_0^{t-j}$, by \eqref{eq:memory}
and the positive lower bound on both probabilities. Hence
$|\log R_{j,k}|\le C\lambda/(1-\rho_0)$, and
\[
             |R_{j,k}-R_{j,k-1}|\le C\lambda\rho_0^{k-j}
                          \qquad(k>j).
\]
Here the two histories coincide from $j$ through $k-1$ and also on $b$.

Use primes for the coordinates of $Y$. Set $K_j=0$ if $b\ne b'$.
Otherwise put
\[
 \begin{aligned}
 K_j=\frac{R_{j,L}(X)R_{j,L}(Y)}{p(b)}
 \big(&\phi_j(a,b,e)+\phi_j(a',b,e')\\
      &-\phi_j(a,b,e')-\phi_j(a',b,e)\big).
 \end{aligned}
\]
On a match, multiplying $p(X)p(Y)$ by the prefactor gives exactly
\[
 p(b)\,p(a\mid b)p(a'\mid b)\,p(e,z\mid b)p(e',z'\mid b).
\]
The suffixes now have the same law independently of the earlier
prefixes conditional on $b$.
Exchanging them reverses the sign in parentheses and preserves
$F(X)+F(Y)$, since no recorded monomial touches both $a$ and the
suffix. This proves the first identity in \eqref{eq:kernel} for
each $K_j$. Separate centering gives
\[
                 \mathbb E[K_j\mid X]=R_{j,L}(X)\phi_j(a,b,e).
\]
For the norm estimate fix $b$ and let $\mu_b$ be the joint law
of $(a,e)$ given $b$ and $\nu_b$ the product of its marginals.
Their density ratio $t_b=p(e\mid a,b)/p(e\mid b)$ lies in
$[c,c^{-1}]$. Under $\nu_b$, $\ell_j$ is the projection of
$t_b u_j$ onto functions of $e$. Consequently
\[
 \|\phi_j\|_{L^2(\nu_b)}^2
 \le \|t_b u_j\|_{L^2(\nu_b)}^2
 \le c^{-1}\|u_j\|_{L^2(\mu_b)}^2 .
\]
The uncrossed terms have law $\mu_b$, the crossed terms $\nu_b$.
The probability $p(b)^2$ of a given match cancels the denominator
in the squared prefactor. Summing over $b$ costs at most a factor
$c^{-d}$ relative to averaging, since $p(b)\ge c^d$.

Let $\mathcal H_k$ be the joint prefix through $k$ of $X,Y$ and
$D_k$ its martingale difference operator. Conditional on
$\mathcal H_{j-1}$ the two tilted suffixes have the same law,
so the conditional mean of $K_j$ is zero. For $k\ge j$, replace
both $R_{j,L}$ by $R_{j,k}$ to obtain
$\mathbb E[K_j\mid\mathcal H_k]$. The preceding norm estimate
and the increment bound for $R$ give
\[
 \left\|D_k\sum_j K_j\right\|_2
 \le C_d\left(\|u_k\|_2+
          \lambda\sum_{j<k}\rho_0^{k-j}\|u_j\|_2\right).
\]
By orthogonality across $k$ and the $\ell^1*\ell^2$ convolution
inequality, $\|\sum_j K_j\|_2\le C_d\|h\|_2$.

Let $\mathcal A h=\mathbb E[\sum_jK_j\mid X]$.
The zero conditional mean given the report and symmetry imply
$\mathcal A h\perp\mathcal V$, by testing against
$f(X)+f(Y)$ for $f\in\mathcal V$.
At prefix $j$ the contribution from $K_j$ equals
$R_{j,j}\phi_j=u_j-R_{j,j}\ell_j$. In particular
$\mathbb E[R_{j,j}\ell_j\mid a,b]=
\sum_e p(e\mid b)\ell_j(b,e)=0$. Thus the $k$th martingale
difference of $(\mathcal A-I)h$ for the single prefix is
\[
 -R_{k,k}\ell_k+
   \sum_{j<k}(R_{j,k}-R_{j,k-1})\phi_j .
\]
Equation~\eqref{eq:localerror} bounds the first term in squared
sum. The same convolution estimate handles the second. Hence
$\|(\mathcal A-I)h\|_2\le C_d\lambda\|h\|_2$.
For $C_d\lambda\le1/2$ the inverse of $\mathcal A$ on
$\mathcal V^\perp$ has norm at most two by the Neumann series.
Applying the construction to $\mathcal A^{-1}h$ gives the sum
$K$ with all three properties in \eqref{eq:kernel}.

\paragraph{Step 4. Projection of the likelihood ratio.}
Write $K(X,Y)=h(X)+h(Y)+r(X,Y)$. The remainder is centered
conditional on either argument and has norm at most $C_d\|h\|_2$.
The likelihood ratio for the report is the conditional expectation,
given $S_m=\sum_i F(X_i)$, of
\[
                   \prod_{i=1}^m (1+g(X_i)+h(X_i))
\]
under $p^{\otimes m}$. A term with $j$ factors $g$ and $k$ factors
$h$ has multiplicity $m!/(j!k!(m-j-k)!)$ after symmetrization.
Suppose $l=j+2k\le m$. Pair each $h$ with an unused observation.
Let $a,b$ be such a pair of indices. Conditional on $S_m$ and
all other observations, only $F(X_a)+F(X_b)$ is specified for
this pair. Exchangeability and \eqref{eq:kernel} imply, for any
factor $Z$ depending on those other observations,
\[
 \mathbb E[Z h(X_a)\mid S_m]
 =\tfrac12\mathbb E[Z(h(X_a)+h(X_b))\mid S_m]
 =-\tfrac12\mathbb E[Zr(X_a,X_b)\mid S_m].
\]
Each substituted pair is disjoint from the next, so this applies
successively even with the earlier replacements included in $Z$.

Symmetrize once more over all positions before conditioning.
The resulting kernel on $l$ positions has zero mean on integrating
out any one argument. Before projection onto the report, kernels on
different $l$-subsets are orthogonal by integration over an unshared
position, the degeneracy argument for $U$-statistics \cite{Hoeffding}.
Averaging over all $\binom ml$ subsets therefore reduces the norm
by at least $\sqrt{\binom ml}$. Projection then contracts the norm.
The contribution for $(j,k)$ is thus bounded by
\[
 \frac{m!}{j!k!(m-j-k)!\sqrt{\binom ml}}\,
      \|g\|_2^j(\|r\|_2/2)^k
 \le C_d^{j+k}\frac{(\sqrt m\,\|g\|_2)^j}{\sqrt{j!}}\|h\|_2^k .
\]
To check the coefficient, put $n=m-j$. Squaring the numerical
factor including $2^{-k}$ and dividing by $m^j/j!$ gives
\[
 \frac{m!}{(m-j)!m^j}
 \frac{(j+2k)!}{j!k!^2}
 \frac{n!(n-2k)!}{4^k(n-k)!^2}\le 3^{j+2k}.
\]
The last factor has ratio $1-k^2/(n+1-k)^2$ on increasing $n$
by one and is at most one at $n=2k$. The middle factor is a
multinomial coefficient. If $l>m$, skip all replacements.
The same $L^2$ bound follows
from the original multiplicity $\le3^m\le9^{j+k}$ and
$m^{j/2}/\sqrt{j!}\ge1$.

Let $\mathcal L_m$ be the report likelihood ratio. Put
$u=C_d\sqrt m\,\|g\|_2$ and $z=C_d\|h\|_2$ using the constant
in the contribution bound. By \eqref{eq:projchi} we can take
$c_d$ small enough that $z\le1/2$. Summing without the constant
term and applying Cauchy--Schwarz with $\sum_{j\ge1}2^{-j}=1$ gives
\[
 \|\mathcal L_m-1\|_2
 \le\frac{z+\sum_{j\ge1}u^j/\sqrt{j!}}{1-z}
 \le\frac{z+\sqrt{\exp(2u^2)-1}}{1-z}.
\]
Since $\mathbb E\mathcal L_m=1$ under the reference,
\[
 \mathbb E\mathcal L_m^2
 \le 1+8\big(z^2+\exp(2u^2)-1\big)
 \le \exp(8z^2+16u^2).
\]
Here $1+8(e^v-1)\le e^{8v}$ for $v\ge0$. Jensen's inequality
under $P^{(m)}$ bounds the relative entropy by
$\log\mathbb E_{P'^{(m)}}\mathcal L_m^2$.
Applying \eqref{eq:projchi} proves \eqref{eq:batch-kl} for every $m$.
\end{proof}
\begingroup
\fontsize{9}{10.8}\selectfont

\endgroup
\end{document}